\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{fourier}
\DeclareMathAlphabet{\mathcal}{U}{eus}{m}{n}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}

\usepackage{array}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{float}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{microtype}
\definecolor{linkink}{HTML}{16426B}
\definecolor{citeink}{HTML}{1B5E63}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=citeink,urlcolor=linkink,bookmarksdepth=2]{hyperref}

\makeatletter
\def\@settitle{\begin{center}%
  \vspace*{-36pt}%
  \baselineskip17\p@\relax
  \bfseries\Large
  \@title
\end{center}}
\def\@setauthors{%
  \begingroup
  \def\thanks{\protect\thanks@warning}%
  \trivlist
  \centering\footnotesize \@topsep18\p@\relax
  \advance\@topsep by -\baselineskip
  \item\relax
  \author@andify\authors
  \def\\{\protect\linebreak}%
  {\large\scshape\authors}\\[5pt]
  \ifx\@empty\contribs
  \else
    ,\penalty-3 \space \@setcontribs
    \@closetoccontribs
  \fi
  {\color{black!28}\rule{0.28\textwidth}{0.45pt}}%
  \endtrivlist
  \endgroup
}
\def\@secnumfont{\bfseries}
\def\section{\@startsection{section}{1}%
  \z@{.85\linespacing\@plus\linespacing}{.45\linespacing}%
  {\normalfont\large\bfseries}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{.65\linespacing\@plus.5\linespacing}{.3\linespacing}%
  {\normalfont\normalsize\bfseries}}
\makeatother

\makeatletter
\newcounter{canonitem}[subsection]
\@addtoreset{canonitem}{section}

\makeatother
\theoremstyle{plain}
\newtheorem{theorem}[canonitem]{Theorem}
\newtheorem{proposition}[canonitem]{Proposition}

\newtheorem{conjecture}[canonitem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[canonitem]{Definition}
\newtheorem{example}[canonitem]{Example}
\newtheorem{remark}[canonitem]{Remark}
\numberwithin{equation}{subsection}
\makeatletter
\AddToHook{env/theorem/begin}{\@beginparpenalty=10000}
\AddToHook{env/proposition/begin}{\@beginparpenalty=10000}
\AddToHook{env/lemma/begin}{\@beginparpenalty=10000}
\AddToHook{env/corollary/begin}{\@beginparpenalty=10000}
\AddToHook{env/definition/begin}{\@beginparpenalty=10000}
\AddToHook{env/conjecture/begin}{\@beginparpenalty=10000}
\AddToHook{env/example/begin}{\@beginparpenalty=10000}
\makeatother

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\fs}{\mathfrak{s}}
\newcommand{\Epa}{\mathcal{E}_{+}}
\newcommand{\Cpa}{\mathcal{C}_{+}}
\newcommand{\Spa}{\mathcal{S}_{+}}
\newcommand{\Tdisj}{\mathcal{T}_{+}^{\mathrm{disj}}}
\newcommand{\Tzar}{\mathcal{T}_{+}^{\mathrm{Zar}}}
\newcommand{\CRing}{\mathrm{CRing}}
\newcommand{\Ocal}{\mathcal{O}}
\newcommand{\Xcal}{\mathcal{X}}
\newcommand{\Finp}{\mathrm{Fin}_*}
\newcommand{\ProFin}{\mathrm{ProFin}_\kappa}
\newcommand{\Cond}{\mathrm{Cond}}
\newcommand{\Set}{\mathrm{Set}}
\newcommand{\Spc}{\mathrm{Spc}}
\newcommand{\Ab}{\mathrm{Ab}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\CAlg}{\mathrm{CAlg}}
\newcommand{\Aff}{\mathrm{Aff}}
\newcommand{\Sh}{\mathrm{Sh}}
\newcommand{\Fun}{\mathrm{Fun}}
\newcommand{\Liq}{\mathrm{Liq}}

\newcommand{\Tol}{\mathrm{Tol}}
\newcommand{\sSet}{\mathrm{sSet}}
\newcommand{\VR}{\mathrm{VR}}
\newcommand{\Sch}{\mathcal{S}}
\newcommand{\Mellin}{\mathcal{M}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\iHom}{\underline{\operatorname{Hom}}}
\newcommand{\RHom}{\underline{\operatorname{RHom}}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Pichat}{\widehat{\operatorname{Pic}}}
\newcommand{\deghat}{\widehat{\deg}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\sat}[1]{\overline{#1}}
\newcommand{\bra}[1]{\langle #1\rangle}

\title[Condensed Partially Additive Geometry and Weil's Explicit Formula]{Condensed Partially Additive Geometry:\\{\large\mdseries Compactified Arithmetic Curves and the Local Bridge to Weil's Explicit Formula}}
\author{Aata Hokoridani}
\date{December 2026}

\begin{document}

\begin{abstract}
For a number field $K$, we construct a condensed compactified arithmetic curve
$\Xcal_K^{\mathrm{cond}}$ over $\F_1$ inside a model-independent Grothendieck topos
$\Tdisj$ of condensed partially additive spaces (presented via condensed $\Gamma$-sets),
gluing the spectra of $K$ and the adelic integral subring $\Ocal_{\A_K}$ (finite integer rings and archimedean unit balls) along $\A_K$.
The underlying category $\Cpa$ is closed symmetric monoidal with exact Pontryagin and
multi-level polar dualities; $\Xcal_K^{\mathrm{cond}}$ has global sections $\F_1[\mu_K]$,
Picard group
$H^1(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m) \cong \Pichat(\overline{\Spec\Ocal_K})$, and
a decreasing filtration of liquid $r$-ball $\Gamma$-rings ($0 < r \le 1$) whose
unit sphere splits off additively for $r < 1$ and whose $r \searrow 0$ intersection limit
acquires an $\R_{>0}$-Frobenius group. For Arakelov bundles we prove a representability
dichotomy for persistent
tolerance cohomology, an interleaved Serre spectral sequence, and Banaszczyk reciprocity;
over $\Pichat$ we obtain an unconditional Connes--Meyer scaling cohomology
$H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})$. One local tolerance volume ratio yields
$\Tor_1$ at finite primes and Jordan angles at archimedean places, recovering all
local Weil distributions and isolating the arithmetic Hodge index conjecture.
\end{abstract}


\maketitle
\vspace{-20pt}
\section{Introduction}
\label{sec:intro}

For a number field $K$ with ring of integers $\Ocal_K$, finite places $M_K^{\mathrm{fin}}$,
and archimedean places $M_K^\infty$, the obstacle to treating Arakelov's compactification
$\overline{\Spec\Ocal_K}$ \cite{Arakelov1974,Soule1992} uniformly across all places is
that the archimedean unit ball $B_1^{K_v} = \{x \in K_v : |x|_v \le 1\}$ ($K_v \in \{\R, \C\}$)
is not closed under addition. Partially additive sets ($\Gamma$-sets $\Epa$ with
injective Segal maps, building on Segal \cite{Segal1974},
Durov \cite{Durov2007}, To\"en--Vaqui\'e \cite{ToenVaquie2009}, and Connes--Consani
\cite{ConnesConsani2016}) record summable $n$-tuples at each pointed finite set
$\bra n = \{*, 1, \dots, n\}$: an abelian group $A$ gives $hA$ with $hA\bra n = A^n$,
while $B_1^{K_v}$ gives $hB_1^{K_v}$ with $(hB_1^{K_v})\bra n = \{x \in K_v^n : \sum |x_i|_v \le 1\}$.
Lifting $\Epa$ to condensed sets \cite{ClausenScholze2019} yields $\Cpa := \Cond(\Epa)$, placing
$h\Ocal_{K,\mathfrak{p}}$ and $hB_1^{K_v}$ inside
$h\Ocal_{\A_K} := \prod_{\mathfrak{p}} h\Ocal_{K,\mathfrak{p}} \times \prod_{v\mid\infty} hB_1^{K_v} \subset h\A_K$.
Over the monoidal unit $\fs$ (``$h\F_1$''), gluing in $\Tdisj$ yields
$\Xcal_K^{\mathrm{cond}} := \Spec(hK) \sqcup_{\Spec(h\A_K)} \Spec(h\Ocal_{\A_K}) \to \Spec(\fs)$,
with global sections $\fs[\mu_K]$.

\begin{figure}[H]
\vspace{-4pt}
\centering
\begin{tikzpicture}[
  thinink/.style={black!65, line width=0.5pt, line cap=round},
  arr/.style={-{Straight Barb[length=3.5pt,width=3.5pt,round]}, black!85, line width=0.65pt},
  font=\scriptsize
]
  \node[anchor=south west, inner sep=0] (img) at (0,0)
    {\includegraphics[width=0.60\textwidth]{fig1_condensed_curve.png}};
  \begin{scope}[x={(img.south east)}, y={(img.north west)}]
    \node[font=\scriptsize\bfseries] at (0.25, 1.07)
      {The condensed curve $\Xcal_K^{\mathrm{cond}}$};
    \node[below, font=\tiny] at (0.095, 0.24) {$\mathfrak{p}_1$};
    \node[below, font=\tiny] at (0.168, 0.28) {$\mathfrak{p}_2$};
    \node[below, font=\tiny] at (0.245, 0.29) {$\mathfrak{p}_3$};
    \node[below, font=\tiny] at (0.318, 0.28) {$\mathfrak{p}_4$};
    \node[below, font=\tiny] at (0.392, 0.22) {$v \mid \infty$};

    \node[font=\tiny, fill=white, inner sep=1pt] at (0.155, 0.90)
      {profinite local rings $h\Ocal_{K,\mathfrak{p}}$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.438, 0.87)
      {compact ball $hB_1^{K_v}$};

    \node[font=\scriptsize\bfseries] at (0.76, 1.07)
      {Dual chart-ring cospan};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.630, 0.93)
      {discrete $hK$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.865, 0.77)
      {$h\A_K$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.915, 0.01)
      {compact $h\Ocal_{\A_K}$};
    \draw[thinink] (0.835, 0.73) -- (0.765, 0.56);
    \draw[thinink] (0.830, 0.05) -- (0.785, 0.14);
  \end{scope}
\end{tikzpicture}
\vspace{-4pt}
\caption{Left: the non-affine curve $\Xcal_K^{\mathrm{cond}} = \Spec(hK) \sqcup_{\Spec(h\A_K)} \Spec(h\Ocal_{\A_K})$,
uniting finite rings $h\Ocal_{K,\mathfrak{p}}$ and archimedean balls $hB_1^{K_v}$.
Right: the dual cospan $hK \hookrightarrow h\A_K \hookleftarrow h\Ocal_{\A_K}$, whose ring
intersection gives only global sections $\Gamma = \fs[\mu_K]$.}
\label{fig:condensed-curve}
\end{figure}

This monograph develops four interconnected themes:
\begin{enumerate}
\item \emph{Condensed $\Gamma$-geometry and the compactified curve}
(Sections~\ref{sec:cond-epa}--\ref{sec:curve-and-liquid}): $\Cpa$ is closed
symmetric monoidal with exact Pontryagin and multi-level polar dualities
(Theorems~\ref{thm:cond-closed} and~\ref{thm:cond-dualities}). The pushout
$\Xcal_K^{\mathrm{cond}}$ (Figure~\ref{fig:condensed-curve}) recovers
$\Gamma(\Xcal_K^{\mathrm{cond}}, \Ocal) = \F_1[\mu_K]$ (the monoid $\Gamma$-ring on the
roots of unity $\mu_K$)
and the continuous Arakelov Picard group
$H^1(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m) \cong \Pichat(\overline{\Spec\Ocal_K})$,
and sits at $r = 1$ in a one-parameter family of curves $\Xcal_{K,r}^{\mathrm{cond}}$
built from liquid $r$-ball $\Gamma$-rings $h_r B_1^{K_v}$
($0 < r \le 1$) interpolating from the $\ell^1$-ball ($r = 1$) to the purely
multiplicative topological wedge at $r \searrow 0$
(Theorem~\ref{thm:liquid-p-balls}; see also \cite{Hokoridani2026LiquidMod} for their
residue retracts, non-Euclidean modules, and spherical $K$-theory). Two structural
obstructions (Propositions~\ref{prop:solid-liquid-collapse} and~\ref{prop:aut-rigidity})
show that finite-rank adelic gluing in $\Cond(\Ab)$ with liquid archimedean fibers forgets
the archimedean norms and that $\Aut(h_r B_1^{\R}) = \{\mathrm{id}\}$, while
Theorem~\ref{thm:unit-sphere-frob} establishes additive wedge splitting of the unit sphere
for $0 < r < 1$ and the emergence on the $r \searrow 0$ intersection limit of an
$\R_{>0}$-Frobenius group of automorphisms together with a nontrivial two-dimensional
tensor square.
\item \emph{Persistent tolerance cohomology for Arakelov bundles}
(Section~\ref{sec:tolerance-coh}): Fixed-scale tolerance cohomology fails pushout excision
on the category $\Tol$ of tolerance spaces (witnessed by identifying endpoints of $4$- and
$5$-vertex paths and by a $60^\circ$ metric rhombus), whereas in condensed persistence
spaces it is representable levelwise by right Kan extensions of Eilenberg--MacLane objects,
admits a $\sqrt{2}$-interleaved Serre spectral sequence below one quarter of the shortest
vector length of the base lattice, and obeys Banaszczyk shortest-vector/covering-radius reciprocity
(Theorems~\ref{thm:rep-dichotomy} and~\ref{thm:persistence-serre}).
\item \emph{Unconditional scaling cohomology over $\Pichat$}
(Section~\ref{sec:scaling-coh}): On the dual side of nuclear condensed functions over
$\Pichat = C_K/\Ocal_{\A_K}^\times$ (where $C_K := \A_K^\times / K^\times$ is the idele
class group), the Connes--Meyer summation morphism produces an unconditional scaling
cohomology $H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})$ carrying the nontrivial zeros
of $\zeta_K(s)$, a continuous scaling generator $\Theta$, a Poisson involution $J$
($s \leftrightarrow 1-\bar{s}$), and an explicit self-dual relation over $\Q$ realizing
$\frac{s(s-1)}{2\pi}\xi(s)$ alongside exact van der Geer--Schoof Riemann--Roch
(Theorem~\ref{thm:cond-scaling} and Proposition~\ref{prop:explicit-f0}).
\item \emph{Unified tolerance intersection and the local Weil bridge}
(Sections~\ref{sec:unified-inter}--\ref{sec:positivity-programme}): A single local
tolerance volume ratio yields $\Tor_1$ at finite primes and Jordan principal angles at
archimedean places on Arakelov subbundles (Theorem~\ref{thm:unified-tol-inter})
\emph{and}, when applied to multiplicative scaling correspondences against the diagonal,
recovers every local distribution $W_v$ of Weil's explicit formula across finite, real,
and complex places simultaneously (Theorem~\ref{thm:local-correspondence-weil}).
As a logically independent test of the theory (omissible on a first reading of
Sections~\ref{sec:intro}--\ref{sec:unified-inter}), Section~\ref{sec:positivity-programme}
then probes what separates this local bridge from a global Hodge-index proof of the Riemann
Hypothesis: we
compute condensed cyclic bar homology of the archimedean monoid $\R_{\ge 0}^{\mathrm{cond}}$
and construct a trace-class Fej\'er tolerance bridge with an exact $O(\eta^2)$ Dirichlet
defect (Theorems~\ref{thm:condensed-cyclic-thh} and~\ref{thm:fejer-dirichlet-bridge}),
assemble a three-term condensed Weil cohomology recovering every local Euler factor via
zeta-regularized determinants (Theorem~\ref{thm:weil-kunneth-det}), prove a nonlocal
adelic Dirichlet-energy decomposition with unconditional positivity for $L \le \log 2$
(Theorem~\ref{thm:nonlocal-dirichlet}), and interpret the Toeplitz Weil pairing via
boundary Hodge angles and a hyperbolic Krein--de~Branges geodesic
(Theorem~\ref{thm:toeplitz-hodge-geodesic}).
\end{enumerate}

\subsection{Why condensed sets and tolerances?}
\label{subsec:pedagogical-examples}

Before developing the general theory, we illustrate in two elementary examples why passing
to condensed sets and retaining finite-scale tolerances are essential.

\begin{example}[Why condensed sets replace plain topological spaces]
\label{ex:why-condensed}
In the category of ordinary topological abelian groups, quotients by dense or non-closed
subgroups collapse topologically, and cokernels fail to form an abelian category. For
instance, in the continuous Picard complex $K^\times \oplus \Ocal_{\A_K}^\times \to \A_K^\times$
of Section~\ref{sec:curve-and-liquid}, checking exactness requires lifting continuous maps
from compact profinite probes $S$ across quotient maps with local sections;
in $\Cond(\Ab)$, the category is Grothendieck abelian with compact projective extremally
disconnected generators \cite{ClausenScholze2019}. Likewise, on a real Banach space $V$,
the internal hom $\iHom_{\Cpa}(B_1^V, hB_1^{\R})\bra 1$ automatically
recovers the weak-* compact dual unit ball $(B_1^{V^*}, w^*)$
(Theorem~\ref{thm:cond-dualities}(ii)), uniting Banach--Alaoglu compactness with
partially additive algebra.
\end{example}

\begin{example}[Why tolerances unify finite and archimedean geometry]
\label{ex:why-tolerances}
Fix a scale $\varepsilon > 0$ and declare $x \sim_\varepsilon y$ when the local metric
distance satisfies $d_v(x, y) \le \varepsilon$. At a finite prime $\mathfrak{p}$ with
$\varepsilon = (N\mathfrak{p})^{-t}$ ($t \in \Z_{\ge 0}$), the ultrametric inequality makes $\sim_\varepsilon$ an \emph{equivalence relation} whose quotient is
$\Ocal_{K,\mathfrak{p}}/\mathfrak{p}^t$, collapsing tolerance homology directly onto
$\Tor_0/\Tor_1$. At an archimedean place, $\sim_\varepsilon$ is \emph{non-transitive}:
for a full lattice $\Lambda$ in an archimedean vector space $V_\infty$, a chain of
$\varepsilon$-steps traverses the entire quotient torus $T_\Lambda = V_\infty/\Lambda$,
so transitive closure loses all metric data, whereas the tolerance nerve
$N_\varepsilon(T_\Lambda)$ retains both the Minkowski successive minima $\lambda_i$ and
the covering radius $\mu$.
\end{example}

\subsection{Notation and conventions}
\label{subsec:notation}

Throughout, $K$ denotes a number field with ring of integers $\Ocal_K$, roots of unity
$\mu_K$, absolute discriminant $d_K$, finite places $M_K^{\mathrm{fin}}$, archimedean
places $M_K^\infty$ ($r_1$ real, $r_2$ complex), adele ring $\A_K$, finite adeles
$\A_{K,f} := \prod'_{\mathfrak{p}} K_{\mathfrak{p}}$, and idele class group
$C_K := \A_K^\times / K^\times$. The letter $p$ is reserved strictly for rational primes,
$\mathfrak{p} \in M_K^{\mathrm{fin}}$ for finite places,
$v \in M_K := M_K^{\mathrm{fin}} \cup M_K^\infty$ for arbitrary places, and $r \in (0, 1]$
for Clausen--Scholze's liquid exponent. We write $\Finp$ for pointed finite sets
$\bra n = \{*, 1, \dots, n\}$, $\Epa \subset \Gamma\text{-}\Set_*$ for taut $\Gamma$-sets
(equivalently, \emph{partially additive sets}, whose elements at level $\bra n$ are called
\emph{summable $n$-tuples}), $h \colon \Ab \to \Epa$ for the embedding $hA\bra n = A^n$
(and by Remark~\ref{rem:max-subring}, $hB_1^{K_v} \subset hK_v$ and $h\Ocal_{\A_K} \subset h\A_K$
for the unique maximal condensed sub-$\Gamma$-rings supported on $B_1^{K_v}$ and
$\Ocal_{\A_K}$, with $r$-liquid refinements $h_r B_1^{K_v}$ and $h_r\Ocal_{\A_K}$ satisfying
$h_1 = h$), $\Cpa := \Cond(\Epa)$ for condensed partially additive sets,
$\Tdisj := \Sh(\Aff_{\Cpa}^{\mathrm{split}}, J_{\mathrm{disj}})$ for the
ambient topos of condensed partially additive spaces (Definition~\ref{def:cond-spaces}),
$\fs := \Finp(\bra 1, -)$ (with $\fs\bra n = \bra n$) for the monoidal unit of
$\Cpa$, serving as the $\Gamma$-ring realization of $\F_1$ (informally ``$h\F_1$'';
we write $\Spec(\F_1) := \Spec(\fs)$ and $\F_1[M] := \fs[M]$ in geometric contexts,
reserving $\mathbb{S}$ for the sphere spectrum), and $\fs[M]$ for the monoid $\Gamma$-ring
of a commutative monoid $M$ ($\fs[M]\bra n = \bigvee_{i=1}^n M_+$). Fixing an
uncountable strong limit cardinal $\kappa$, $\Cond(\mathcal{C})$ denotes hypercomplete
sheaves on $\kappa$-small profinite sets $\ProFin$; via Theorem~\ref{thm:cond-closed}(iii),
we identify discrete and $\kappa$-compactly generated weakly Hausdorff topological objects
with their condensed sheaves, retaining $(-)^{\mathrm{cond}}$ only when the condensation
functor itself is emphasized. We write $\Spc$ and $\Sp$ for the $\infty$-categories of
spaces and spectra (with $\Sp^{\mathrm{cn}}$ for connective spectra), $\sSet$ for
simplicial sets, $\Tol$ for tolerance spaces, $\Liq_r(K_v)$ for Clausen--Scholze's
category of $r$-liquid $K_v$-vector spaces, and $\T := \R/\Z$.

\section{Condensed Partially Additive Sets and Exact Dualities}
\label{sec:cond-epa}

We begin by establishing the categorical foundations of condensed partially additive sets.
Subsection~\ref{subsec:cond-epa-monoidal} constructs the closed symmetric monoidal
category $\Cpa$ together with its $\infty$-categorical enrichment $\Cond(\Spa)$,
and Subsection~\ref{subsec:dualities} proves that $\Cpa$ simultaneously supports
exact Pontryagin duality for locally compact abelian groups and multi-level polar duality
for compact symmetric convex bodies and Banach unit balls.

\subsection{The closed symmetric monoidal category \texorpdfstring{$\Cpa = \Cond(\Epa)$}{C\_+ = Cond(E\_+)}}
\label{subsec:cond-epa-monoidal}

To place profinite finite-prime rings $\Ocal_{K,\mathfrak{p}}$ and compact convex
archimedean unit balls $B_1^{K_v}$ inside a single algebraic category without losing
their topologies, we lift Segal's $\Gamma$-sets into Clausen--Scholze's condensed sets.
Intuitively, probing topological spaces by compact profinite sets preserves topological
data inside a Grothendieck topos (with extremally disconnected spaces serving as
projective covers), while evaluating on pointed finite sets $\bra n$ records precisely
which $n$-tuples admit a sum.

Fix an uncountable strong limit cardinal $\kappa$ and the coherent site $\ProFin$ of
$\kappa$-small profinite sets with finite jointly surjective coverings
\cite{ClausenScholze2019}; let $\mathrm{ExDisc}_\kappa \subset \ProFin$ be the full
subcategory of $\kappa$-small extremally disconnected compact Hausdorff spaces (those in
which the closure of every open set is open). For any
complete $\infty$-category $\mathcal{C}$, write
$\Cond(\mathcal{C}) := \Sh_{\mathrm{hyp}}(\ProFin, \mathcal{C}) \simeq \Fun^\times(\mathrm{ExDisc}_\kappa^{\mathrm{op}}, \mathcal{C})$
for hypercomplete sheaves on $\ProFin$ (coinciding with ordinary sheaves
$\Sh(\ProFin, \mathcal{C})$ whenever $\mathcal{C}$ is a $1$-category).

Let $\Finp$ be the
category of pointed finite sets $\bra n = \{*, 1, \dots, n\}$ (with smash product
$\bra n \wedge \bra m = \bra{nm}$), and for each $n \ge 1$ let
$p_i \colon \bra n \to \bra 1$ ($1 \le i \le n$) be the $i$-th inert Segal projection
sending $i \mapsto 1$ and $j \mapsto *$ ($j \ne i$), and $\nabla_n \colon \bra n \to \bra 1$
the fold map sending $i \mapsto 1$ for all $1 \le i \le n$. Following
\cite{Segal1974,ConnesConsani2016}, a reduced $\Gamma$-set (forming the category
$\Gamma\text{-}\Set_* := \Fun_*(\Finp, \Set_*)$) is
a functor $X \colon \Finp \to \Set_*$ with $X\bra 0 = \{*\}$; we call it \emph{taut} (a
partially additive set, forming the full subcategory $\Epa \subset \Gamma\text{-}\Set_*$)
if every Segal map
$\sigma_n := (X(p_1), \dots, X(p_n)) \colon X\bra n \to X\bra 1^n$ is injective.
Conceptually, tautness asserts that summability is a \emph{property} of an $n$-tuple in
$X\bra 1^n$ rather than additional structure, so the sum $X(\nabla_n)(x) \in X\bra 1$ of a
summable $n$-tuple $x \in X\bra n$ is uniquely determined by its entries. Every abelian group $A \in \Ab$
defines a taut $\Gamma$-set $hA$ via $hA\bra n := A^n$ with fold map given by addition,
lifting levelwise to $h \colon \Cond(\Ab) \to \Cpa$ (and sending commutative rings
to commutative $\Gamma$-rings); every commutative monoid
$M$ defines the monoid $\Gamma$-ring $\fs[M]$ with $\fs[M]\bra n := \bigvee_{i=1}^n M_+$
($n$-tuples having at most one nonzero entry in $M$, where $M_+$ adjoins a disjoint
basepoint $0$). The category
$\Cond(\Gamma\text{-}\Set_*)$ carries Day convolution $\wedge_{\mathrm{cond}}$
\cite{Day1970,Lydakis1999} with unit
$\fs$ ($\fs = \Finp(\bra 1, -)$) and internal hom
\begin{equation}
\label{eq:cond-ihom-def}
  \iHom(Y, Z)\bra n(S)
  \;:=\;
  \Hom_{\Cond(\Gamma\text{-}\Set_*)}\bigl(S_+^{\mathrm{cond}} \wedge Y,\; Z(\bra n \wedge -)\bigr),
\end{equation}
where $S_+^{\mathrm{cond}} \wedge Y$ is the levelwise smash product with the
disjoint-basepoint representable $S_+^{\mathrm{cond}}$.

\begin{definition}[Condensed taut $\Gamma$-sets and topological partially additive sets]
\label{def:cond-epa}
The category of \emph{condensed taut $\Gamma$-sets} (or \emph{condensed partially additive
sets}) is $\Cpa := \Cond(\Epa) := \Sh(\ProFin, \Epa)$.
A \emph{topological partially additive set} is a functor $A \colon \Finp \to \mathrm{Top}_*$
with $A\bra 0 = \{*\}$ such that every $\sigma_n \colon A\bra n \to A\bra 1^n$ is a
topological embedding; its condensation is the condensed sheaf
$A^{\mathrm{cond}}\bra n(S) := \mathrm{Cont}(S, A\bra n)$.
\end{definition}

Denote by $(-)^\ddagger_{\mathrm{cond}} \colon \Cond(\Gamma\text{-}\Set_*) \to \Cpa$
the \emph{taut reflection} (left adjoint constructed below), and set
$X \otimes_{\mathrm{cond}} Y := (X \wedge_{\mathrm{cond}} Y)^\ddagger_{\mathrm{cond}}$.

\begin{theorem}[Closed symmetric monoidal structure on $\Cpa$]
\label{thm:cond-closed}
With the notation above:
\begin{enumerate}
\item $\Cpa$ identifies canonically with the full subcategory of functors
$X \colon \Finp \to \Cond(\Set_*)$ such that $X\bra 0 = *$ and every Segal map
$\sigma_n \colon X\bra n \to X\bra 1^n$ is a monomorphism in $\Cond(\Set)$.
\item $\Cpa$ is a reflective localization of $\Cond(\Gamma\text{-}\Set_*)$ with
left adjoint $(-)^\ddagger_{\mathrm{cond}}$, and forms an exponential ideal: whenever
$Z \in \Cpa$ and $Y \in \Cond(\Gamma\text{-}\Set_*)$, the internal hom
$\iHom(Y, Z)$ lies in $\Cpa$.
\item Equipped with $\otimes_{\mathrm{cond}}$ and unit $\fs$,
$(\Cpa, \otimes_{\mathrm{cond}}, \fs)$ is locally presentable and closed
symmetric monoidal. Both discrete $\Epa$ and the category of topological partially
additive sets whose levels $A\bra n$ ($n \ge 0$) are all $\kappa$-compactly generated
weakly Hausdorff embed fully faithfully into $\Cpa$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), because limits in $\Gamma\text{-}\Set_*$ are computed levelwise and limits in
$\Set_*$ preserve monomorphisms, $\Epa$ is closed under limits in $\Gamma\text{-}\Set_*$
(so limits in $\Epa$ are computed levelwise in $\Set_*$). Thus a presheaf
$X \colon \ProFin^{\mathrm{op}} \to \Epa$
is a sheaf precisely when each level $X\bra n$ is a condensed pointed set and every map
$\sigma_n(S) \colon X\bra n(S) \to X\bra 1(S)^n$ is injective for all $S \in \ProFin$.

For~(ii), because $\ProFin$ is essentially small with finite coverings, both
$\Cond(\Set)$ and $\Cond(\Gamma\text{-}\Set_*)$ are locally presentable. For each $n \ge 1$, let
$F_n := \Finp(\bra n, -)$ and $G_n := \bigvee_{i=1}^n \Finp(\bra 1, -)$ in
$\Gamma\text{-}\Set_*$, with the canonical map $u_n \colon G_n \to F_n$ induced by the
Segal projections $p_i \colon \bra n \to \bra 1$. For any $X \in \Cond(\Gamma\text{-}\Set_*)$
and any $S$ in a small skeleton $\mathcal{S}_\kappa$ of $\ProFin$, the Segal map
$\sigma_n(S) \colon X\bra n(S) \to X\bra 1(S)^n$ is injective precisely when $X$ is
orthogonal to the codiagonal morphism
$S_+^{\mathrm{cond}} \wedge (F_n \sqcup_{G_n} F_n) \to S_+^{\mathrm{cond}} \wedge F_n$
in $\Cond(\Gamma\text{-}\Set_*)$. Thus $\Cpa$ is a small-orthogonality class
indexed by $n \ge 1$ and $S \in \mathcal{S}_\kappa$, so it is locally presentable and
reflective in $\Cond(\Gamma\text{-}\Set_*)$ unconditionally in $\mathrm{ZFC}$
\cite[Theorem~1.39]{AdamekRosicky1994}. For the
exponential ideal property, let $Z \in \Cpa$ and $Y \in \Cond(\Gamma\text{-}\Set_*)$.
At $n = 0$, $Z(\bra 0 \wedge -) = *$. For $n \ge 1$ and $m \ge 0$, the composite
$Z\bra{nm}(S) \xrightarrow{\tau_{n,m}} Z\bra m(S)^n \xrightarrow{\sigma_m(S)^n} Z\bra 1(S)^{nm}$
equals the injective map $\sigma_{nm}(S)$, so $\tau_{n,m}$ is injective for all $m, S$ and
$Z(\bra n \wedge -) \to Z(\bra 1 \wedge -)^n$ is a monomorphism. Applying the left-exact
functor $\Hom(S_+^{\mathrm{cond}} \wedge Y, -)$ shows that the map
$\iHom(Y, Z)\bra n(S) \to \allowbreak \iHom(Y, Z)\bra 1(S)^n$
is injective for every $S$, so $\iHom(Y, Z) \in \Cpa$.

Part~(iii) follows from~(ii) by Day's reflection theorem \cite{Day1972}: the monoidal
unit $\fs = \Finp(\bra 1, -)$ already lies in $\Cpa$ because
$\sigma_n \colon \fs\bra n = \{*, 1, \dots, n\} \hookrightarrow \{*, 1\}^n$ sends each $i$
to the $i$-th standard basis tuple and is injective, so $\fs^\ddagger_{\mathrm{cond}} = \fs$.
Full faithfulness
of discrete $\Epa$ and of $\kappa$-compactly generated weakly Hausdorff topological
partially additive sets follows levelwise from \cite[Proposition~1.7]{ClausenScholze2019}.
\end{proof}

\begin{remark}[The role and scope of tautness]
\label{rem:si-tradeoff}
Imposing Segal-injectivity (tautness) is a deliberate trade-off rather than a loss of
generality. Inside $\Cpa$, partial addition is an unambiguous property of tuples,
Pontryagin and polar dualities are exact (Theorem~\ref{thm:cond-dualities}), and the
localized tensor product recovers the classical tensor product $h(M \otimes_{\Z} N)$ on
abelian groups. On the other hand, the raw Day smash product $X \wedge_{\mathrm{cond}} Y$
of taut objects need not remain taut (for example, $h\Z \wedge h\Z$ fails Segal-injectivity
at level $\bra 2$; Section~\ref{subsec:three-routes}). Because $\Cpa$ sits inside
$\Cond(\Gamma\text{-}\Set_*)$ as a reflective exponential ideal, one may always pass freely
to unrestricted $\Gamma$-sets or to $\Cond(\Spa)$ whenever non-taut homotopy-theoretic
smash products or stabilization are needed, recovering $\Cpa$ via $(-)^\ddagger_{\mathrm{cond}}$.
\end{remark}

By Theorem~\ref{thm:cond-closed}(iii), we henceforth omit the superscript $(-)^{\mathrm{cond}}$
and identify every discrete or $\kappa$-compactly generated weakly Hausdorff topological
object with its condensed sheaf (retaining $A^{\mathrm{cond}}$ only when the condensation
functor itself is being emphasized).

Let $\Spa$ denote the presentably symmetric monoidal $\infty$-category of \emph{derived
partially additive spaces} (with localized Day tensor product $\otimes_{\Spa}$), obtained
as the accessible reflective localization of reduced $\Gamma$-spaces $\Fun_*(\Finp, \Spc)$
(equipped with Day convolution \cite{Lydakis1999,LurieHA}) at the small set of codiagonals
$F_n \sqcup_{G_n} F_n \to F_n$ ($n \ge 1$, where $G_n \hookrightarrow F_n$ is a levelwise
monomorphism so the homotopy pushout agrees with the $1$-categorical pushout). Write
$L_{\Spa} \colon \Fun_*(\Finp, \Spc) \to \Spa$ for the localization left adjoint. By the
diagonal characterization of $(-1)$-truncated morphisms \cite[Lemma~5.5.6.15]{LurieHTT},
these local objects are precisely the reduced $\Gamma$-spaces whose Segal maps
$\sigma_n \colon X\bra n \to X\bra 1^n$ are $(-1)$-truncated (monomorphisms in $\Spc$).
For any $Z \in \Spa$, since $\sigma_m^n$ is $(-1)$-truncated, the homotopy fiber of
$\tau_{n,m} \colon Z\bra{nm} \to Z\bra m^n$ at any point $y$ identifies with the homotopy
fiber of $\sigma_{nm} = \sigma_m^n \circ \tau_{n,m}$ at $\sigma_m^n(y)$ (hence is empty
or contractible), and left-exactness of $\Map(Y, -)$ preserves $(-1)$-truncated morphisms
\cite[Proposition~5.5.6.16]{LurieHTT}; thus $\Spa$ is an exponential ideal in
$\Fun_*(\Finp, \Spc)$, endowing $\Spa$ with the localized presentably symmetric monoidal
tensor product $\otimes_{\Spa}$ \cite[Proposition~2.2.1.9]{LurieHA}.

Moreover, the right adjoint $U \colon \Sp^{\mathrm{cn}} \to \Fun_*(\Finp, \Spc)$ to Segal
delooping \cite{Segal1974,BousfieldFriedlander1978,Lydakis1999}, given by
$U(E)\bra m := \Omega^\infty(E^{\oplus m})$, lands in special $\Gamma$-spaces (whose Segal
maps are equivalences, hence $(-1)$-truncated) and therefore factors through $\Spa$.
Segal delooping thus descends to a colimit-preserving symmetric monoidal stabilization
functor $\Sigma^\infty_{\Spa} \colon \Spa \to \Sp^{\mathrm{cn}}$
\cite[Proposition~4.1.7.4]{LurieHA}, forming the chain of adjunctions
\[
  \Fun_*(\Finp, \Spc)
  \;\underset{\mathrm{incl}}{\overset{L_{\Spa}}{\rightleftarrows}}\;
  \Spa
  \;\underset{U}{\overset{\Sigma^\infty_{\Spa}}{\rightleftarrows}}\;
  \Sp^{\mathrm{cn}},
\]
with $\Sigma^\infty_{\Spa}(\fs[M]) \simeq \Sigma^\infty_+(M)$ and
$\Sigma^\infty_{\Spa}(hA) \simeq HA$. Passing to hypercomplete sheaves yields the
presentably symmetric monoidal $\infty$-category
$\Cond(\Spa) = \Sh_{\mathrm{hyp}}(\ProFin, \Spa)$, whose full subcategory
$\tau_{\le 0}\Cond(\Spa)$ of $0$-truncated objects identifies canonically with $\Cpa = \Cond(\Epa)$.

\begin{remark}[Scope of $\infty$-categorical versus classical and model-categorical methods]
\label{rem:infty-vs-model}
To make clear where higher-categorical machinery enters essentially and where it is purely
organizational, the results of this monograph fall into three tiers:
\begin{enumerate}
\item \emph{Strictly $1$-categorical and analytic (no $\infty$-categories required):}
The closed symmetric monoidal category $\Cpa$ and its exact Pontryagin and polar
dualities (Section~\ref{sec:cond-epa}), the two-chart curve $\Xcal_K^{\mathrm{cond}}$ and
its comparison with $\Xcal_K^{\mathrm{Zar}}$ (Section~\ref{subsec:adelic-curve}), the
liquid $r$-ball family, automorphism rigidity, discrete unit-sphere detachment, and
$\R_{>0}$-Frobenius automorphisms (Section~\ref{subsec:liquid-balls}), the interleaved
Serre spectral sequence and Banaszczyk bound (Section~\ref{subsec:serre-banaszczyk}), the
condensed cyclic bar homology $H_0, H_1$ and discrete stalk $K(\R^{\mathrm{disc}}, 1)$
(Theorem~\ref{thm:condensed-cyclic-thh}(i)--(ii)), and all analytic results of
Sections~\ref{sec:scaling-coh}, \ref{sec:unified-inter}, \ref{subsec:weil-comparison},
\ref{subsec:cyclic-fejer} (Theorem~\ref{thm:fejer-dirichlet-bridge}),
\ref{subsec:weil-kunneth-dirichlet}, and~\ref{subsec:toeplitz-hodge-geodesic}.
\item \emph{Classical derived or model-categorical (written in $\infty$-categorical
language for uniformity):} In Section~\ref{subsec:pic-hat}, $R\Gamma(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m)$
immediately collapses to a two-term Mayer--Vietoris complex in the Grothendieck abelian
category $\Cond(\Ab)$; in Section~\ref{subsec:rep-dichotomy}, the adjunction
$\mathrm{ev}_\varepsilon \dashv \mathrm{Ran}_\varepsilon$ in $\mathcal{P}_{\mathrm{pers}}$
is equally a Quillen adjunction for the injective model structure on
$\Fun((\R_{>0}, \le), \sSet)$ (with $K(\Z, n)$ already fibrant); in
Theorem~\ref{thm:persistence-serre}(ii), $\RHom_{\Cond(\Ab)}(T_\Lambda, \Z)$ lives in the
ordinary derived category $\mathcal{D}(\Cond(\Ab))$; in
Proposition~\ref{prop:solid-liquid-collapse}(i), $0$-truncation of the homotopy pullback
holds in any right proper simplicial model category by the homotopy-pullback long exact
sequence; and in Theorems~\ref{thm:unit-sphere-frob}(i) and~\ref{thm:condensed-cyclic-thh}(iii),
Segal delooping is applied only to discrete $\Gamma$-sets, agreeing with classical
Bousfield--Friedlander / Lydakis delooping \cite{BousfieldFriedlander1978,Lydakis1999}.
\item \emph{Nontrivial $\infty$-categorical coherence:} Presentable symmetric monoidal
$\infty$-categories \cite{LurieHTT,LurieHA} are used in an essential way only to endow
the localization $\Spa \subset \Fun_*(\Finp, \Spc)$ with its compatible tensor product
$\otimes_{\Spa}$ and symmetric monoidal stabilization $\Sigma^\infty_{\Spa}$ (invoked in
Section~\ref{subsec:three-routes} for $\Sigma^\infty_{\Spa}(h\Z \otimes_{\Spa} h\Z) \simeq H\Z \wedge_{\mathbb{S}} H\Z$,
bypassing delicate pushout-product verifications for left Bousfield localizations of
Lydakis's model structure), together with hypercomplete sheaves $\Cond(\Spa)$ and the
contextual $S^1$-Tate / $\mathrm{TP}$ comparison of Remark~\ref{rem:tate-tp}.
\end{enumerate}
\end{remark}

\subsection{Exact Pontryagin duality and level-\texorpdfstring{$\bra m$}{<m>} polar duality}
\label{subsec:dualities}

A first payoff of the closed structure on $\Cpa$ is that its single internal hom
$\iHom_{\Cpa}(-, -)$ simultaneously captures two classical dualities needed for
the arithmetic curve: Pontryagin duality on locally compact abelian groups (including
Tate's self-duality of $\A_K$) and convex polarity (together with weak-* Banach--Alaoglu
compactness) on archimedean unit balls. At higher $\Gamma$-levels $m \ge 2$, the
partially additive structure naturally singles out the injective $\ell^1$-norm rather
than the projective hull norm.

For a locally compact Hausdorff abelian group $G$, let
$\widehat{G} := \Hom_{\mathrm{cont}}(G, \T)$ be its Pontryagin dual with the
compact-open topology \cite{Pontryagin1934}. For a compact symmetric convex body $B \subset \R^n$ with $0 \in \operatorname{int}(B)$
and Minkowski gauge $\nu_B$, write $B^\circ := \{\varphi \in (\R^n)^* : \sup_{x \in B} |\varphi(x)| \le 1\}$
for its polar body, view $B$ as a compact Hausdorff topological partially additive set via
$B\bra k := \{(x_1, \dots, x_k) \in (\R^n)^k : \sum_{j=1}^k \nu_B(x_j) \le 1\}$ (and
similarly $B_1^V\bra k := \{(x_1, \dots, x_k) \in V^k : \sum_{j=1}^k \|x_j\|_V \le 1\}$
for any real Banach space $V$). Because $(hB_1^{\R})(\bra m \wedge \bra 1)$ is the $\ell^1$-unit
ball in $\R^m$, a level-$\bra m$ morphism $B \to hB_1^{\R}(\bra m \wedge -)$ is a linear
contraction $(\R^n, \nu_B) \to (\R^m, \|\cdot\|_1)$, whose operator norm is the injective
$\ell^1$-norm $\sup_{x \in B} \sum_{i=1}^m |\varphi_i(x)|$ (strictly weaker than the
projective sum $\sum_{i=1}^m \|\varphi_i\|_{B^\circ}$ for $n, m \ge 2$). Accordingly, we
define the \emph{injective $\ell^1$-polar} $B^{\circ,\mathrm{inj}}$ by
\begin{equation}
\label{eq:polar-inj}
  B^{\circ,\mathrm{inj}}\bra m
  \;:=\;
  \Bigl\{ (\varphi_1, \dots, \varphi_m) \in \bigl((\R^n)^*\bigr)^m
    \;:\; \sup_{x \in B} \sum_{i=1}^m |\varphi_i(x)| \;\le\; 1 \Bigr\}
  \qquad (m \ge 1).
\end{equation}

\begin{theorem}[Condensed Pontryagin and level-$\bra m$ polar dualities]
\label{thm:cond-dualities}
Let $\iHom_{\Cpa}(-, -)$ be the internal hom of Theorem~\ref{thm:cond-closed}.
\begin{enumerate}
\item For every $\kappa$-small locally compact Hausdorff abelian group $G$ with Pontryagin
dual $\widehat{G} = \Hom_{\mathrm{cont}}(G, \T)$ (compact-open topology),
$\iHom_{\Cpa}(hG, h\T) \cong h\widehat{G}$. In particular, for any
number field $K$, $\iHom_{\Cpa}(h\A_K, h\T) \cong h\A_K$.
\item For every compact symmetric convex body $B \subset \R^n$ with $0 \in \operatorname{int}(B)$,
$\iHom_{\Cpa}(B, hB_1^{\R}) \cong B^{\circ,\mathrm{inj}}$,
whose level $\bra 1$ is the polar body $B^\circ$, with exact rank-$1$ self-duality
$\iHom_{\Cpa}(hB_1^{\R}, hB_1^{\R}) \cong hB_1^{\R}$ at every level.
For any real Banach space $V$ with $|B_1^V|, |B_1^{V^*}| < \kappa$,
the level-$\bra 1$ internal hom $\iHom_{\Cpa}(B_1^V, hB_1^{\R})\bra 1$ is
isomorphic to $(B_1^{V^*}, w^*)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), $h \colon \Cond(\Ab) \to \Cpa$ is fully faithful and preserves
internal homs of totally additive objects: a section in $\iHom(hG, h\T)\bra m(S)$
is a continuous map $S \times G \to \T^m$ that is a group homomorphism in $G$, which by
the exponential law for locally compact $G$ and compact Hausdorff $S$ corresponds
bijectively to $\mathrm{Cont}(S, \widehat{G}^m) = h\widehat{G}\bra m(S)$. Tate's
self-duality $\widehat{\A_K} \cong \A_K$ \cite{Tate1950} gives the adelic statement.

For~(ii), fix $S \in \ProFin$ and $m \ge 1$. Because $S \times B$ is compact Hausdorff,
a morphism $S_+^{\mathrm{cond}} \wedge B \to hB_1^{\R}(\bra m \wedge -)$ corresponds to a
continuous map $(\varphi_1, \dots, \varphi_m) \colon S \times B \to (hB_1^{\R})\bra m$
satisfying partial additivity and $\sum_{i=1}^m \sum_{j=1}^k |\varphi_{i,s}(x_j)| \le 1$
whenever $\sum_{j=1}^k \nu_B(x_j) \le 1$. Rational scaling and continuity extend each
$\varphi_{i,s}$ to $(\R^n)^*$, and the multi-level condition is equivalent to
$\sup_{x \in B} \sum_{i=1}^m |\varphi_{i,s}(x)| \le 1$ (scaling each $x_j$ by $\nu_B(x_j)^{-1}$
and summing over $j$). For a general Banach space $V$, every level $B_1^V\bra k$ is a metric space (hence
compactly generated) and $S \in \ProFin$ is compact Hausdorff, so $S \times B_1^V\bra k$
is $\kappa$-compactly generated weakly Hausdorff; by full faithfulness
\cite[Proposition~1.7]{ClausenScholze2019}, a level-$\bra 1$ morphism
$S_+^{\mathrm{cond}} \wedge B_1^V \to hB_1^{\R}$ in $\Cpa$ corresponds bijectively
to a continuous partially additive map
$\Phi \colon S \times (B_1^V, \|\cdot\|_V) \to [-1, 1]$ (giving linear contractions
$\varphi_s \in B_1^{V^*}$ for each $s \in S$). For any convergent net
$(s_\alpha, x_\alpha) \to (s, x)$, the equicontinuity estimate
$|\varphi_{s_\alpha}(x_\alpha) - \varphi_s(x)| \le \|x_\alpha - x\|_V + |(\varphi_{s_\alpha} - \varphi_s)(x)| \to 0$
identifies joint continuity on $S \times B_1^V$ with weak-* continuity $S \to (B_1^{V^*}, w^*)$.
\end{proof}

\begin{example}[Strict separation of injective and projective $\ell^1$-norms]
\label{ex:inj-vs-proj}
For the $\ell^1$-diamond $B = \{(x,y) \in \R^2 : |x| + |y| \le 1\}$ with polar cube
$B^\circ = [-1, 1]^2$, the coordinate functionals $\varphi_1(x,y) = x$ and
$\varphi_2(x,y) = y$ satisfy $\sup_{(x,y) \in B}(|\varphi_1| + |\varphi_2|) = 1$, so
$(\varphi_1, \varphi_2) \in \iHom_{\Cpa}(B, hB_1^{\R})\bra 2$, whereas
the projective $\ell^1$-hull norm is $\|\varphi_1\|_{B^\circ} + \|\varphi_2\|_{B^\circ} = 2 > 1$.
\end{example}

\section{The Compactified Curve, Continuous \texorpdfstring{$\Pichat$}{Pic-hat}, and Liquid \texorpdfstring{$r$}{r}-Balls}
\label{sec:curve-and-liquid}

We now construct the condensed compactified arithmetic curve $\Xcal_K^{\mathrm{cond}}$ and
analyze its continuous Picard group and liquid archimedean deformations.
Subsection~\ref{subsec:adelic-curve} introduces the ambient topos $\Tdisj$ and compares the
two-chart adelic pushout with Durov's Zariski pro-model, Subsection~\ref{subsec:pic-hat}
recovers $\Pichat(\overline{\Spec\Ocal_K})$ as condensed $\mathbb{G}_m$-cohomology, and
Subsection~\ref{subsec:liquid-balls} develops the liquid $r$-ball filtration $h_r B_1^{K_v}$
($0 < r \le 1$), its structural obstructions, unit-sphere detachment, and the $r \searrow 0$
Frobenius boundary limit.

\subsection{Two-chart adelic gluing and comparison with the Zariski Durov-disc limit}
\label{subsec:adelic-curve}

In the discrete algebraic models of Arakelov's compactification
$\overline{\Spec\Ocal_K}$ due to Durov~\cite{Durov2007} and
Connes--Consani~\cite{ConnesConsani2016}, no single Zariski open separates the
archimedean places from the finite primes: one must either pass to an infinite directed
system of finite-complement Zariski charts\footnote{Here ``Zariski'' refers to the
cofinite topology on the arithmetic analogue of the $1$-dimensional Zariski--Riemann space
of places of $K$ (uncompleted local rings $\Ocal_{K,(\mathfrak{p})}$ and $K \cap B_1^{K_v}$),
contrasting with the completed adelic charts of $\Xcal_K^{\mathrm{cond}}$.} (a pro-scheme indexed by finite prime sets
$F \subset M_K^{\mathrm{fin}}$) or work with discrete colimit stalks such as
$\Z_\infty = \Q \cap [-1, 1]$, which forget the local topologies and yield only a discrete
Picard group (for instance $\Q_{>0}$ over $\Q$). Working in $\Cpa$ removes the
need for any infinite gluing diagram at the geometric level: because condensed
$\Gamma$-rings natively carry profinite, compact Hausdorff, and locally compact
topologies, all finite completions $h\Ocal_{K,\mathfrak{p}}$ and all archimedean unit
balls $hB_1^{K_v}$ assemble into a single compact affine chart $\Spec(h\Ocal_{\A_K})$, while
$h\A_K$ retains the full restricted-product topology. The compactified curve
$\Xcal_K^{\mathrm{cond}}$ is then constructed directly as a single two-chart adelic
pushout (the condensed arithmetic analogue of formal adelic gluing), which maps
canonically to the Zariski pro-model (Proposition~\ref{prop:curve-comparison}) while
recovering the full continuous Arakelov Picard group
$\Pichat(\overline{\Spec\Ocal_K})$ (Theorem~\ref{thm:pic-hat}).

Let $K$ be a number field with ring of integers $\Ocal_K$, $r_1$ real places, $r_2$
complex places, and adele ring $\A_K = \prod'_{\mathfrak{p}} K_{\mathfrak{p}} \times \prod_{v\mid\infty} K_v$.
Fix standard absolute values $|\pi_{\mathfrak{p}}|_{\mathfrak{p}} = (N\mathfrak{p})^{-1}$
(for a uniformizer $\pi_{\mathfrak{p}}$ of $\Ocal_{K,\mathfrak{p}}$)
at finite primes and the Euclidean modulus $|z|_v := \sqrt{z\bar{z}}$ at archimedean
places $v \in M_K^\infty$, with local degree $n_v := [K_v : \R] \in \{1, 2\}$, so that
$\prod_{\mathfrak{p}} |x|_{\mathfrak{p}} \prod_{v\mid\infty} |x|_v^{n_v} = 1$ for all
$x \in K^\times$.

\begin{definition}[Condensed partially additive spaces and the $\Spec$ functor]
\label{def:cond-spaces}
Fix a regular cardinal cutoff $\lambda > 2^\kappa$ exceeding the presentability ranks of the
condensed adelic rings $hK$, $h\A_K$, and $h_r\Ocal_{\A_K}$ below (note that while
$|\A_K| = 2^{\aleph_0} < \kappa$, evaluating a condensed sheaf across $\ProFin$ involves up to
$2^\kappa$-sized collections of sections), and write
$\Aff_{\Cpa} := (\CAlg(\Cpa)_\lambda)^{\mathrm{op}}$ for the full category of
$\lambda$-presentable affine condensed partially additive objects. For $R \in \CAlg(\Cpa)$
and any $f \in R\bra 1(*)$, the principal localization $R[f^{-1}]$ is the levelwise
filtered colimit of $R \xrightarrow{\cdot f} R \xrightarrow{\cdot f} \cdots$; in the
special case of an idempotent $e \in R\bra 1(*)$ ($e^2 = e$), multiplication by $e$
projects onto the retract $eR$ ($(eR)\bra n(S) := e \cdot R\bra n(S)$ with multiplicative
unit $e$), so the colimit stabilizes immediately to $R[e^{-1}] \cong eR$.

Unlike ordinary commutative rings, a general partially additive ring $R$ receiving a
morphism $\fs \times \fs \to R$ (sending the orthogonal idempotents
$(1, 0), (0, 1) \in (\fs \times \fs)\bra 1$ to $e_1, e_2 \in R\bra 1(*)$) need not admit
sums of arbitrary pairs $(e_1 a, e_2 b)$---for example, the sub-$\Gamma$-ring
$R \subset h\Z \times h\Z$ whose summable tuples lie wholly on one coordinate axis or are
diagonal splittings $((a, 0), (0, a))$ (up to zeros) receives $\fs \times \fs \to R$ and
contains $(2, 0)$ and $(0, 3)$ but not $(2, 3)$---so $R \to R[e_1^{-1}] \times R[e_2^{-1}]$ can fail to be an
isomorphism, and finite disjoint-union covers $\Spec(A) \sqcup \Spec(B) \to \Spec(A \times B)$
are not pullback-stable on all of $\Aff_{\Cpa}$. We call $R$ \emph{idempotent-splitting}
if every morphism $\fs \times \fs \to R$ induces an isomorphism
$R \xrightarrow{\sim} R[e_1^{-1}] \times R[e_2^{-1}]$ (which holds automatically for every
ordinary ring $hA$ and every adelic product ring below), and pass to the full subcategory
\[
  \Aff_{\Cpa}^{\mathrm{split}}
  \;:=\;
  \bigl(\CAlg(\Cpa)^{\mathrm{split}}_{\lambda}\bigr)^{\mathrm{op}}
  \;\subset\;
  \Aff_{\Cpa}.
\]
Because every pair $((a, 0), (0, b)) \in (A \times B)\bra 2(S)$ has fold sum $(a, b)$, any
morphism $A \times B \to D$ in $\CAlg(\Cpa)^{\mathrm{split}}_{\lambda}$ satisfies
$D \otimes_{A \times B} A \cong D[e_1^{-1}]$, $D \otimes_{A \times B} B \cong D[e_2^{-1}]$,
and $A \otimes_{A \times B} B = 0$; hence finite coproducts in
$\Aff_{\Cpa}^{\mathrm{split}}$ are disjoint and pullback-stable, making
$\Aff_{\Cpa}^{\mathrm{split}}$ an extensive category.
Equip $\Aff_{\Cpa}^{\mathrm{split}}$ with its subcanonical finite disjoint-union
(extensive) Grothendieck topology $J_{\mathrm{disj}}$, whose sheaves are the presheaves
inverting $\Spec(A) \sqcup \Spec(B) \to \Spec(A \times B)$ and $\varnothing \to \Spec(0)$.
The ambient category of \emph{condensed partially additive spaces} is the topos
$\Tdisj := \Sh(\Aff_{\Cpa}^{\mathrm{split}}, J_{\mathrm{disj}})$, equipped with the
fully faithful spectrum functor
\[
  \Spec \colon \bigl(\CAlg(\Cpa)^{\mathrm{split}}_{\lambda}\bigr)^{\mathrm{op}}
  \;\hookrightarrow\;
  \Tdisj,
  \qquad
  \Spec(R) \;:=\; \Hom_{\CAlg(\Cpa)}(R, -),
\]
and the adjoint global-sections functor
$\Gamma(-, \Ocal) \colon (\Tdisj)^{\mathrm{op}} \to \CAlg(\Cpa)$,
$\Gamma(X, \Ocal) := \lim_{\Spec(R) \to X} R$
(well-defined since $\Spec(R) \mapsto R$ is a $J_{\mathrm{disj}}$-sheaf of
condensed taut $\Gamma$-rings, sending any colimit $\varinjlim_i \Spec(R_i)$ in $\Tdisj$
to the limit $\varprojlim_i R_i$).
\end{definition}

Definition~\ref{def:cond-spaces} follows To\"en--Vaqui\'e's relative algebraic geometry over
the closed symmetric monoidal category $(\Cpa, \otimes_{\mathrm{cond}}, \fs)$
\cite{ToenVaquie2009}, using the coarser extensive topology $J_{\mathrm{disj}}$
\cite{CarboniLackWalters1993} rather than a finer Zariski topology: every $J_{\mathrm{disj}}$-cover
is a flat-epimorphic splitting, and $J_{\mathrm{disj}}$ is already fine enough both to split
$h\Ocal_{\A_K}$ across places and to compute $H^1(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m)$,
leaving a general scheme theory with closed subobjects (via $\Gamma$-ring congruences),
finer Zariski or Nisnevich covers, and blow-ups to a separate study.

\begin{remark}[Model independence of $\Cpa$ and $\Tdisj$]
\label{rem:model-independence}
Although $\Cpa$ and $\Tdisj$ are presented here via condensed Segal $\Gamma$-sets, neither
category depends on the combinatorics of $\Finp$. By Segal injectivity, a taut $\Gamma$-set $X \in \Epa$ is
strictly isomorphic to a \emph{multi-ary partial commutative monoid}: a pointed set
$(M, 0)$ equipped with subsets $\Sigma_n \subseteq M^n$ of summable $n$-tuples and sum
maps $\oplus_n \colon \Sigma_n \to M$ closed under zero-insertion, permutations, and
disjoint block-folding (strictly finer than binary partial addition, since
$(\tfrac{1}{2}, -\tfrac{1}{2}, \tfrac{1}{2})$ fails $\ell^1$-summability in $hB_1^{\R}$
even though $\tfrac{1}{2} + (-\tfrac{1}{2}) = 0$ and $0 + \tfrac{1}{2} = \tfrac{1}{2}$
are pairwise summable). Likewise, $\CAlg(\Cpa)$ is canonically equivalent to the category
of internal models in $\Cond(\Set) \simeq \Sh(\mathrm{ExDisc}_\kappa, J_{\mathrm{disj}})$
of the finite-limit theory $\mathsf{T}_+^{\mathrm{ring}}$ of commutative monoids with a
distributive multi-ary partial addition. Consequently, constructing
$\Tdisj \simeq \Fun^\times(\CAlg(\Cpa)_\lambda^{\mathrm{split}}, \Set)$ (the free
cocompletion of $\Aff_{\Cpa}^{\mathrm{split}}$ preserving finite coproducts) from
condensed multi-ary partial rings, from internal $\mathsf{T}_+^{\mathrm{ring}}$-models
(in condensed or pyknotic sets \cite{BarwickHaine2019}), or from condensed taut
$\Gamma$-rings yields the exact same Grothendieck topos; Segal $\Gamma$-sets simply supply
a compact functorial presentation whose simplicial enrichment $\Cond(\Spa)$ connects
directly to Segal delooping and $\mathrm{THH}$. By contrast, Durov's generalized rings
\cite{Durov2007}, Lorscheid's blueprints \cite{Lorscheid2012}, and Clausen--Scholze's
analytic rings \cite{ClausenScholze2020} define genuinely distinct ambient categories,
linked to $\Tdisj$ by comparison functors agreeing on the core arithmetic charts.
\end{remark}

\begin{remark}[Comparison with additive algebraic geometry and the big Zariski topos]
\label{rem:topos-comparison}
To relate $\Tdisj$ to the standard topoi of additive algebraic geometry \cite{SGA4}, set
$\Aff_{\Z} := (\CRing_\lambda)^{\mathrm{op}}$ and
$\Aff_{\Z}^{\mathrm{cond}} := (\Cond(\CRing)_\lambda)^{\mathrm{op}}$, and equip each
with both $J_{\mathrm{disj}}$ and Grothendieck's Zariski topology $J_{\mathrm{Zar}}$
(generated by finite principal covers $\{A \to A[f_m^{-1}]\}$ with $\sum a_m f_m = 1$ in
$A(*)$). On $\Aff_{\Cpa}$, define $J_{\mathrm{Zar}}$ to be the Grothendieck topology
generated by finite orthogonal idempotent splittings together with pullbacks along
morphisms $hA \to R$ ($A \in \Cond(\CRing)_\lambda$) of finite principal Zariski covers of
$A$, and set $\Tzar := \Sh(\Aff_{\Cpa}, J_{\mathrm{Zar}})$ (note that $hB_1^{K_v}$
receives no map from $h\Z$, so its archimedean chart is left intact). Because every
condensed commutative ring is automatically idempotent-splitting and
$h(A \otimes_C B) \cong hA \otimes_{hC} hB$ in $\CAlg(\Cpa)$ (verified pointwise on
extremally disconnected test sets $S \in \mathrm{ExDisc}_\kappa$), the full site
inclusions $\Aff_{\Z} \xhookrightarrow{j} \Aff_{\Z}^{\mathrm{cond}} \xhookrightarrow{i} \Aff_{\Cpa}^{\mathrm{split}} \xhookrightarrow{u} \Aff_{\Cpa}$
are continuous and (for $j, i$) cocontinuous \cite[Expos\'e~III, \S 1--2]{SGA4}, yielding
the commutative diagram of Grothendieck topoi
\[
\begin{tikzpicture}[
  baseline=(current bounding box.center),
  arr/.style={-{Straight Barb[length=3.5pt,width=3.5pt,round]}, black!85, line width=0.6pt},
  hookarr/.style={{Hooks[right]}-{Straight Barb[length=3.5pt,width=3.5pt,round]}, black!85, line width=0.6pt},
  uphook/.style={{Hooks[left]}-{Straight Barb[length=3.5pt,width=3.5pt,round]}, black!85, line width=0.6pt},
  lbl/.style={font=\scriptsize, black!88},
  hdr/.style={font=\scriptsize\itshape, black!60}
]
  \node[hdr] at (0, 3.35) {discrete additive};
  \node[hdr] at (4.5, 3.35) {condensed additive};
  \node[hdr] at (9.0, 3.35) {condensed partially additive};

  \node[hdr, align=right, anchor=east] at (-1.05, 2.55) {extensive\\[-1.5pt]($J_{\mathrm{disj}}$)};
  \node[hdr, align=right, anchor=east] at (-1.05, 0) {Zariski\\[-1.5pt]($J_{\mathrm{Zar}}$)};

  \node (Tzd)  at (0, 2.55) {$\mathcal{T}_{\Z}^{\mathrm{disj}}$};
  \node (Tzcd) at (4.5, 2.55) {$\mathcal{T}_{\Z}^{\mathrm{cond},\mathrm{disj}}$};
  \node (Tpd)  at (9.0, 2.55) {$\Tdisj$};

  \node (Tzz)  at (0, 0) {$\mathcal{T}_{\Z}^{\mathrm{Zar}}$};
  \node (Tzcz) at (4.5, 0) {$\mathcal{T}_{\Z}^{\mathrm{cond},\mathrm{Zar}}$};
  \node (Tpz)  at (9.0, 0) {$\Tzar$};

  \node[hdr] at (0, -0.58) {(big Zariski topos)};
  \node[hdr] at (9.0, -0.58) {(condensed $\Gamma$-schemes)};

  \draw[hookarr, transform canvas={yshift=7.5pt}, shorten <=5pt, shorten >=5pt]
    (Tzd.east) -- node[lbl, above=0.5pt] {$j_!$} (Tzcd.west);
  \draw[arr, shorten <=5pt, shorten >=5pt]
    (Tzcd.west) -- node[lbl, fill=white, inner sep=1pt] {$j^*$} (Tzd.east);
  \draw[hookarr, transform canvas={yshift=-7.5pt}, shorten <=5pt, shorten >=5pt]
    (Tzd.east) -- node[lbl, below=0.5pt] {$j_*$} (Tzcd.west);

  \draw[hookarr, transform canvas={yshift=7.5pt}, shorten <=5pt, shorten >=5pt]
    (Tzcd.east) -- node[lbl, above=0.5pt] {$i_!$} (Tpd.west);
  \draw[arr, shorten <=5pt, shorten >=5pt]
    (Tpd.west) -- node[lbl, fill=white, inner sep=1pt] {$i^*$} (Tzcd.east);
  \draw[hookarr, transform canvas={yshift=-7.5pt}, shorten <=5pt, shorten >=5pt]
    (Tzcd.east) -- node[lbl, below=0.5pt] {$i_*$} (Tpd.west);

  \draw[hookarr, transform canvas={yshift=7.5pt}, shorten <=5pt, shorten >=5pt]
    (Tzz.east) -- node[lbl, above=0.5pt] {$j_!$} (Tzcz.west);
  \draw[arr, shorten <=5pt, shorten >=5pt]
    (Tzcz.west) -- node[lbl, fill=white, inner sep=1pt] {$j^*$} (Tzz.east);
  \draw[hookarr, transform canvas={yshift=-7.5pt}, shorten <=5pt, shorten >=5pt]
    (Tzz.east) -- node[lbl, below=0.5pt] {$j_*$} (Tzcz.west);

  \draw[hookarr, transform canvas={yshift=7.5pt}, shorten <=5pt, shorten >=5pt]
    (Tzcz.east) -- node[lbl, above=0.5pt] {$i_!$} (Tpz.west);
  \draw[arr, shorten <=5pt, shorten >=5pt]
    (Tpz.west) -- node[lbl, fill=white, inner sep=1pt] {$i^*$} (Tzcz.east);
  \draw[hookarr, transform canvas={yshift=-7.5pt}, shorten <=5pt, shorten >=5pt]
    (Tzcz.east) -- node[lbl, below=0.5pt] {$i_*$} (Tpz.west);

  \draw[arr, transform canvas={xshift=-7pt}, shorten <=4pt, shorten >=4pt]
    (Tzd.south) -- node[lbl, left=1.5pt] {$a_{\mathrm{Zar}}$} (Tzz.north);
  \draw[uphook, transform canvas={xshift=7pt}, shorten <=4pt, shorten >=4pt]
    (Tzz.north) -- node[lbl, right=1.5pt] {$\iota_{\mathrm{Zar}}$} (Tzd.south);
  \node[font=\tiny, black!70] at (0, 1.275) {$\dashv$};

  \draw[arr, transform canvas={xshift=-7pt}, shorten <=4pt, shorten >=4pt]
    (Tzcd.south) -- node[lbl, left=1.5pt] {$a_{\mathrm{Zar}}$} (Tzcz.north);
  \draw[uphook, transform canvas={xshift=7pt}, shorten <=4pt, shorten >=4pt]
    (Tzcz.north) -- node[lbl, right=1.5pt] {$\iota_{\mathrm{Zar}}$} (Tzcd.south);
  \node[font=\tiny, black!70] at (4.5, 1.275) {$\dashv$};

  \draw[arr, transform canvas={xshift=-7pt}, shorten <=4pt, shorten >=4pt]
    (Tpd.south) -- node[lbl, left=1.5pt] {$u_!$} (Tpz.north);
  \draw[arr, transform canvas={xshift=7pt}, shorten <=4pt, shorten >=4pt]
    (Tpz.north) -- node[lbl, right=1.5pt] {$u^*$} (Tpd.south);
  \node[font=\tiny, black!70] at (9.0, 1.275) {$\dashv$};
\end{tikzpicture}
\]
in which every horizontal step is an essential geometric embedding
($j_! \dashv j^* \dashv j_*$ and $i_! \dashv i^* \dashv i_*$, with $j_!, j_*, i_!, i_*$
fully faithful, writing $i$ also for the composite $u \circ i$ on the bottom row), the
left and middle vertical steps are subtopos inclusions ($a_{\mathrm{Zar}} \dashv \iota_{\mathrm{Zar}}$),
and the right adjoints commute strictly ($i^* u^* = \iota_{\mathrm{Zar}} i^*$,
$j^* \iota_{\mathrm{Zar}} = \iota_{\mathrm{Zar}} j^*$, hence $u_! i_! \cong i_! a_{\mathrm{Zar}}$
and $a_{\mathrm{Zar}} j_! \cong j_! a_{\mathrm{Zar}}$).
Three geometric consequences clarify the exact role of $\Tdisj$:
\begin{enumerate}
\item Classical schemes embed fully faithfully via
$\mathrm{Sch}_\lambda \hookrightarrow \mathcal{T}_{\Z}^{\mathrm{Zar}} \xrightarrow{i_! j_!} \Tzar$,
preserving Zariski gluings and all fiber products; even after slicing over $\Spec(h\Z)$,
the embedding $\mathcal{T}_{\Z}^{\mathrm{cond},\mathrm{disj}} \subsetneq \Tdisj / \Spec(h\Z)$
remains strict (witnessed by $h\Z \otimes_{\fs} \fs[M]$ for any nontrivial monoid $M$, where
distinct monomials are not summable).
\item Restricting $\Xcal_K^{\mathrm{cond}}$ along $i^* \colon \Tdisj \to \mathcal{T}_{\Z}^{\mathrm{cond},\mathrm{disj}}$
\emph{un-compactifies} the curve: every morphism $hB_1^{K_v} \to hA$ ($A \in \Cond(\CRing)$)
inverts each $N \ge 1$ (as $\tfrac{1}{N} + \cdots + \tfrac{1}{N} = 1$ in
$(hB_1^{K_v})\bra N(*)$) and extends uniquely to $hK_v \to hA$, giving
$i^*\Spec(hK_v) \xrightarrow{\sim} i^*\Spec(hB_1^{K_v})$ and cancelling every archimedean
chart from \eqref{eq:curve-pushout} to leave
\[
  i^*\bigl(\Xcal_K^{\mathrm{cond}}\bigr)
  \;\cong\;
  \Spec(K) \;\sqcup_{\Spec(\A_{K,f})}\; \Spec(\widehat{\Ocal}_K)
\]
(with global sections $\Ocal_K$).
\item Restricting further to discrete rings via $k^* := j^* i^*$ annihilates both the
archimedean charts ($k^*\Spec(hB_1^{K_v}) = \varnothing$, as $B_1^{K_v}$ is connected) and
the finite-adelic overlap ($k^*\Spec(h\A_{K,f}) = \varnothing$, as $\A_{K,f}$ has no proper
open ideals), illustrating why both partial additivity and condensed topology are essential.
\end{enumerate}
\end{remark}

Inside $h\A_K$, form the compact Hausdorff
adelic integral $\Gamma$-subring
\begin{equation}
\label{eq:adelic-int}
  h\Ocal_{\A_K}
  \;:=\;
  \prod_{\mathfrak{p} \in M_K^{\mathrm{fin}}} h\Ocal_{K,\mathfrak{p}}
  \;\times\;
  \prod_{v \in M_K^\infty} hB_1^{K_v}
  \;\subset\; h\A_K.
\end{equation}
Notice that $hK$, $h\A_K$, and $h\Ocal_{\A_K}$ all lie in $\Aff_{\Cpa}^{\mathrm{split}}$:
each idempotent in $h\A_K\bra 1(*) = \A_K$ is an indicator $\mathbf{1}_U$ ($U \subseteq M_K$)
whose retracts split the restricted product topology as $\A_{K,U} \times \A_{K, M_K \setminus U}$
(and similarly for the product $h\Ocal_{\A_K}$).
We define the \emph{compactified arithmetic curve} over $\Spec(\F_1) := \Spec(\fs)$ as the pushout in
$\Tdisj$ (Figure~\ref{fig:condensed-curve}),
\begin{equation}
\label{eq:curve-pushout}
  \Xcal_K^{\mathrm{cond}}
  \;:=\;
  \Spec(hK) \;\sqcup_{\Spec(h\A_K)}\; \Spec(h\Ocal_{\A_K})
  \;\longrightarrow\;
  \Spec(\F_1),
\end{equation}
where the canonical morphism to $\Spec(\F_1)$ reflects the initiality of $\fs$ in
$\CAlg(\Cpa)$ (cf.\ \cite{ToenVaquie2009,ConnesConsani2016}). In complete analogy with the
projective line $\mathbb{P}^1_k = \Spec(k[t]) \sqcup_{\Spec(k[t, t^{-1}])} \Spec(k[t^{-1}])$,
the pushout $\Xcal_K^{\mathrm{cond}}$ is \emph{not} affine: the dual ring intersection
$hK \times_{h\A_K} h\Ocal_{\A_K} = \fs[\mu_K]$ computes only its global sections
$\Gamma(\Xcal_K^{\mathrm{cond}}, \Ocal)$ (Proposition~\ref{prop:curve-comparison}(i)),
whereas $H^1(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m) \cong \Pichat(\overline{\Spec\Ocal_K}) \ne 0$
(Theorem~\ref{thm:pic-hat}) proves $\Xcal_K^{\mathrm{cond}} \not\cong \Spec(\fs[\mu_K])$.

In the discrete Zariski model following Durov \cite{Durov2007}, compactification
is formulated via the pro-scheme $\Xcal_K^{\mathrm{Zar}} := \{X_F\}_F$ indexed by finite
prime sets $F \subset M_K^{\mathrm{fin}}$. Writing $K_\infty := \prod_{v\mid\infty} K_v$,
finiteness of the class group $\mathrm{Cl}(K)$ supplies an element $s_F \in \Ocal_K \setminus \{0\}$
whose prime ideal divisors are precisely the primes in $F$ (for example, a generator of
$(\prod_{\mathfrak{p} \in F} \mathfrak{p})^{|\mathrm{Cl}(K)|}$, taking $s_\varnothing := 1$
for $F = \varnothing$); setting
$\Ocal_K[s_F^{-1}]_{(\infty)} := h\Ocal_K[s_F^{-1}] \times_{hK_\infty} \prod_{v\mid\infty} hB_1^{K_v}$
in $\CAlg(\Cpa)$, we form the pushout
\[
  X_F \;:=\; \Spec(h\Ocal_K) \;\sqcup_{\Spec(h\Ocal_K[s_F^{-1}])}\; \Spec\bigl(\Ocal_K[s_F^{-1}]_{(\infty)}\bigr).
\]
For $F \subseteq F'$, $s_F$ divides a power of $s_{F'}$, so the inclusions
$h\Ocal_K[s_F^{-1}] \hookrightarrow h\Ocal_K[s_{F'}^{-1}]$ and
$\Ocal_K[s_F^{-1}]_{(\infty)} \hookrightarrow \Ocal_K[s_{F'}^{-1}]_{(\infty)}$ induce
canonical transition morphisms $X_{F'} \to X_F$ independent of the choices of $s_F$.
Using the global-sections functor $\Gamma(-, \Ocal)$ of Definition~\ref{def:cond-spaces},
we set $\Gamma(\Xcal_K^{\mathrm{Zar}}, \Ocal) := \varinjlim_F \Gamma(X_F, \Ocal)$ on the
pro-system.

\begin{proposition}[Global sections and comparison with $\Xcal_K^{\mathrm{Zar}}$]
\label{prop:curve-comparison}
Let $K$ be a number field with group of roots of unity $\mu_K$.
\begin{enumerate}
\item $\Gamma(\Xcal_K^{\mathrm{cond}}, \Ocal) = hK \times_{h\A_K} h\Ocal_{\A_K} = \fs[\mu_K]$
at every level $\bra n$ ($n \ge 0$).
\item Splitting $h\Ocal_{\A_K}$ into $F$ and its complement induces compatible
morphisms $\pi_F \colon \Xcal_K^{\mathrm{cond}} \to X_F$ assembling into a canonical
comparison morphism $\pi \colon \Xcal_K^{\mathrm{cond}} \to \Xcal_K^{\mathrm{Zar}}$ in
$\mathrm{Pro}(\Tdisj)$
such that every $\pi_F^*$ (hence $\pi^* \colon \Gamma(\Xcal_K^{\mathrm{Zar}}, \Ocal) \to \Gamma(\Xcal_K^{\mathrm{cond}}, \Ocal)$)
is an isomorphism on global sections.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), $\Spec$ converts sheaf pushouts to algebra pullbacks. Since $K$ is discrete in
$\A_K$, it suffices to evaluate on a point: $(x_1, \dots, x_n) \in K^n$ lies in
$(h\Ocal_{\A_K})\bra n$ if and only if $x_i \in \Ocal_K$ for all $i$ and $\sum |x_i|_v \le 1$ for all
$v \mid \infty$. If $x_{i_0} \ne 0$, the product formula gives
$\prod_{v\mid\infty} |x_{i_0}|_v^{n_v} = |N_{K/\Q}(x_{i_0})| \ge 1$, forcing
$|x_{i_0}|_v = 1$ for all $v \mid \infty$ (hence $x_{i_0} \in \mu_K$ by Kronecker's
theorem) and $x_j = 0$ for $j \ne i_0$.

For~(ii), write $h\Ocal_{\A_K} = A_F \times B_F$ with
$A_F := \prod_{\mathfrak{p} \in F} h\Ocal_{K,\mathfrak{p}}$ and
$B_F := \prod_{\mathfrak{p} \notin F} h\Ocal_{K,\mathfrak{p}} \times \prod_{v\mid\infty} hB_1^{K_v}$,
and split $h\A_K = h\A_{K,F} \times h\A_K^F$. Under $J_{\mathrm{disj}}$,
$\Spec(h\Ocal_{\A_K}) = \Spec(A_F) \sqcup \Spec(B_F)$ and
$\Spec(h\A_K) = \Spec(h\A_{K,F}) \sqcup \Spec(h\A_K^F)$. The inclusions
$h\Ocal_K \hookrightarrow A_F$, $\Ocal_K[s_F^{-1}]_{(\infty)} \hookrightarrow B_F$,
and $h\Ocal_K[s_F^{-1}] \hookrightarrow hK$ agree on both overlap summands in
$X_F$, giving unique morphisms $\pi_F \colon \Xcal_K^{\mathrm{cond}} \to X_F$. For
$F \subseteq F'$, every prime $\mathfrak{p} \in F' \setminus F$ does not divide $s_F$,
so $s_F \in \Ocal_{K,\mathfrak{p}}^\times$, and both $h\Ocal_K \hookrightarrow h\Ocal_{K,\mathfrak{p}}$
and the composite $\Ocal_K[s_F^{-1}]_{(\infty)} \to B_F \to h\Ocal_{K,\mathfrak{p}}$ factor
through the overlap map $h\Ocal_K[s_F^{-1}] \hookrightarrow h\Ocal_{K,\mathfrak{p}}$;
hence the two induced morphisms $\Spec(h\Ocal_{K,\mathfrak{p}}) \to X_F$ agree in the
pushout $X_F$, so the morphisms $\pi_F$ commute strictly with the transition maps
$X_{F'} \to X_F$ and assemble into $\pi$. For each finite $F \subset M_K^{\mathrm{fin}}$, directly evaluating
the pullback of rings gives
$\Gamma(X_F, \Ocal) = h\Ocal_K \times_{h\Ocal_K[s_F^{-1}]} \Ocal_K[s_F^{-1}]_{(\infty)} = \fs[\mu_K]$
by the identical Kronecker argument as in~(i), so every $\pi_F^*$---and hence the colimit
$\pi^*$ on $\Gamma(\Xcal_K^{\mathrm{Zar}}, \Ocal) = \varinjlim_F \Gamma(X_F, \Ocal)$---is
the identity on $\fs[\mu_K]$.
\end{proof}

\begin{remark}[Maximal sub-$\Gamma$-ring characterization of the local integral charts]
\label{rem:max-subring}
At every place $v \in M_K$ (finite and archimedean alike), the corresponding factor of
$h\Ocal_{\A_K}$---namely $h\Ocal_{K,\mathfrak{p}}$ at finite $\mathfrak{p}$ and the Durov
$\ell^1$-ball $hB_1^{K_v}$ at $v \mid \infty$---is characterized by the same universal
property inside $hK_v$: it is the \emph{unique maximal condensed sub-$\Gamma$-ring}
$R \subseteq hK_v$ whose underlying level-$\bra 1$ set lies in $\{x \in K_v : |x|_v \le 1\}$.
At a finite prime this is immediate from the ultrametric inequality. At an archimedean
place $K_v \in \{\R, \C\}$, merely requiring all subsums of a tuple to return to
$\{|x|_v \le 1\}$ yields a strictly larger sub-$\Gamma$-set (containing $(1, -1)$) that
fails closure under multiplication (since $(1, -1)^{\otimes 2} = (1, -1, -1, 1)$ has
subsum $1 + 1 = 2$). By contrast, if $R \subseteq hK_v$ is a condensed sub-$\Gamma$-ring
with $R\bra 1(*) \subseteq \{|x|_v \le 1\}$ and $x = (x_1, \dots, x_n) \in R\bra n(*)$,
set $S := \sum_{i=1}^n |x_i|_v$. For every $k \ge 1$, the $k$-fold product tuple
$x^{\otimes k} \in R\bra{n^k}(*)$ has entries whose moduli sum to $S^k$; partitioning its
nonzero entries into the four quadrants $\arg(z) \in [m\pi/2, (m+1)\pi/2)$ ($m = 0, 1, 2, 3$)
yields a quadrant $Q$ with bisector $u_Q$ ($|u_Q|_v = 1$) whose entries have sum of moduli
at least $\frac{1}{4}S^k$, so their subsum $w \in R\bra 1(*)$ satisfies
$1 \ge |w|_v \ge \operatorname{Re}(\overline{u_Q} w) \ge \frac{1}{4\sqrt{2}}S^k$.
Taking $k$-th roots as $k \to \infty$ forces $S = \sum_{i=1}^n |x_i|_v \le 1$, hence
$R\bra n(T) \subseteq \mathrm{Cont}(T, (hB_1^{K_v})\bra n) = (hB_1^{K_v})\bra n(T)$ for every
$T \in \ProFin$ by evaluating pointwise. This shared universal property motivates writing
$hB_1^{K_v}$ and $h\Ocal_{\A_K}$ uniformly alongside $h\Ocal_{K,\mathfrak{p}}$.
\end{remark}

\begin{remark}[Places, local charts, and archimedean residue points]
\label{rem:places-and-points}
Every place of $K$ appears canonically inside $\Xcal_K^{\mathrm{cond}}$: the left chart
gives the generic point $\Spec(hK) \to \Xcal_K^{\mathrm{cond}}$, while projecting
$h\Ocal_{\A_K}$ onto each factor via its primitive idempotent $\mathbf{1}_v$ ($v \in M_K$)
yields the local charts $\Spec(h\Ocal_{K,\mathfrak{p}}) \hookrightarrow \Xcal_K^{\mathrm{cond}}$
at finite primes $\mathfrak{p} \in M_K^{\mathrm{fin}}$ (each admitting a closed
residue point $\Spec(h\F_{N\mathfrak{p}}) \to \Spec(h\Ocal_{K,\mathfrak{p}}) \to \Xcal_K^{\mathrm{cond}}$
via $h\Ocal_{K,\mathfrak{p}} \twoheadrightarrow h\F_{N\mathfrak{p}}$) and
$\Spec(hB_1^{K_v}) \hookrightarrow \Xcal_K^{\mathrm{cond}}$ at archimedean places
$v \in M_K^\infty$. At an archimedean place, however, a sharp phenomenon distinguishes
$r = 1$ from $0 < r < 1$: at $r = 1$ no $\Gamma$-ring quotient
$hB_1^{K_v} \twoheadrightarrow \fs[S(K_v)]$ exists even discretely (since
$1 = \frac{1}{2} + \frac{1}{2}$ forces any morphism killing $\{|x|_v < 1\}$ to send
$1 \mapsto 0$), whereas for every $0 < r < 1$ unit-sphere detachment
(Theorem~\ref{thm:unit-sphere-frob}(i)) supplies a discrete residue-field quotient
$(h_r B_1^{K_v})^{\mathrm{disc}} \twoheadrightarrow \fs[S(K_v)^{\mathrm{disc}}]$
(i.e.\ $\F_1[\mu_2]$ for $\R$ and $\F_1[S^1]$ for $\C$), which does not descend
continuously to $\Cpa$ because $B_1^{K_v}$ is connected
(cf.\ \cite{Hokoridani2026LiquidMod}). Finally, because $h\Ocal_{\A_K}$ is an infinite
product of local rings, $\Spec(h\Ocal_{\A_K})$ contains these principal place charts
together with the standard non-principal ultrafilter points of an infinite product.
\end{remark}

\subsection{Continuous \texorpdfstring{$\Pichat$}{Pic-hat} and line bundles as norm-\texorpdfstring{$\le 1$}{<=1} modules}
\label{subsec:pic-hat}

In Arakelov geometry, an arithmetic line bundle on $\overline{\Spec\Ocal_K}$ consists of
a fractional ideal of $K$ together with positive real scaling factors at every
archimedean place $v \mid \infty$, modulo principal idele scaling by $K^\times$; the
resulting Picard group $\Pichat(\overline{\Spec\Ocal_K})$ is a topological extension of
$\R$ (Arakelov degree) by a compact Hausdorff group $\Pichat^0$ combining $\mathrm{Cl}(K)$
with the unit torus $\T^{r_1 + r_2 - 1}$. Because the two-chart adelic cover
\eqref{eq:curve-pushout} already trivializes every continuous Arakelov line bundle, its
condensed $\mathbb{G}_m$-cohomology reduces to a two-term Mayer--Vietoris complex and
recovers $\Pichat(\overline{\Spec\Ocal_K})$ with its full topology.

Define the condensed multiplicative group sheaf $\mathbb{G}_m(A)(S) := A\bra 1(S)^\times$
(multiplicatively invertible elements of the commutative monoid $A\bra 1(S)$),
viewed as a sheaf of condensed abelian groups on $(\Aff_{\Cpa}^{\mathrm{split}}, J_{\mathrm{disj}})$.
Viewing $\mathbb{G}_m[0]$ as an object of the $\infty$-category of $\mathcal{D}(\Cond(\Ab))$-valued
sheaves
\begin{equation*}
  \Sh_\infty\bigl(\Aff_{\Cpa}^{\mathrm{split}},\, J_{\mathrm{disj}};\, \mathcal{D}(\Cond(\Ab))\bigr)
  \;\simeq\;
  \Fun^\times\!\bigl((\Aff_{\Cpa}^{\mathrm{split}})^{\mathrm{op}},\, \mathcal{D}(\Cond(\Ab))\bigr),
\end{equation*}
we define the derived global-sections functor
$R\Gamma(-, \mathbb{G}_m) \colon (\Tdisj)^{\mathrm{op}} \to \mathcal{D}(\Cond(\Ab))$
by right Kan extension along the opposite Yoneda embedding
\[
  \bigl(\Aff_{\Cpa}^{\mathrm{split}}\bigr)^{\mathrm{op}}
  \;\hookrightarrow\;
  (\Tdisj)^{\mathrm{op}},
\]
so that $R\Gamma(\Spec(A), \mathbb{G}_m) \simeq \mathbb{G}_m(A)[0]$, and set
$H^n(\mathcal{X}, \mathbb{G}_m) := \pi_{-n} R\Gamma(\mathcal{X}, \mathbb{G}_m)$ in
$\Cond(\Ab)$ (equivalently, the condensed homotopy sheaf
$\pi_0^{\mathrm{cond}} \underline{\Map}(-, B^n\mathbb{G}_m)$ of the
$\Cond(\Spc)$-enriched mapping object).
For $h\A_K$, a map $f \in \mathrm{Cont}(S, \A_K)$ is invertible in
$\mathrm{Cont}(S, \A_K)$ precisely when both $f$ and $f^{-1}$ are continuous into $\A_K$,
which is continuity into $\A_K^\times$ with the idele topology, so
$\mathbb{G}_m(h\A_K) = \A_K^\times$. On the adelic pushout \eqref{eq:curve-pushout},
the unit group is
$\Ocal_{\A_K}^\times := \mathbb{G}_m(h\Ocal_{\A_K}) = \prod_{\mathfrak{p}} \Ocal_{K,\mathfrak{p}}^\times \times \allowbreak \prod_{v \text{ real}} \mu_2 \times \prod_{v \text{ complex}} S^1$
(with $\mu_2 = \{\pm 1\}$).

Because $h\Ocal_{\A_K} \hookrightarrow h\A_K$ is an epimorphism in $\CAlg(\Cpa)$
(proved independently of Theorem~\ref{thm:pic-hat} for all $r \in (0, 1]$ in
Theorem~\ref{thm:liquid-p-balls}(iii) below), the dual
morphism $\Spec(h\A_K) \hookrightarrow \Spec(h\Ocal_{\A_K})$ is a monomorphism of sheaves;
the homotopy pushout of $0$-truncated presheaves along a monomorphism is $0$-truncated and
left-exact sheafification preserves pushouts, so the $1$-topos pushout \eqref{eq:curve-pushout}
coincides with the $\infty$-topos pushout. Because $J_{\mathrm{disj}}$ is the finite
disjoint-union topology, every covering of an affine $\Spec(A)$ has empty pairwise
overlaps, so $H^q(\Spec(A), \mathbb{G}_m) = 0$ holds for every affine and $q \ge 1$;
Theorem~\ref{thm:pic-hat} recovers the full continuous Arakelov Picard group precisely
because the two-chart adelic cover \eqref{eq:curve-pushout} already trivializes every
continuous Arakelov line bundle (both over $\Spec(hK)$ and over the semi-local integral
chart $\Spec(h\Ocal_{\A_K})$). Hence $R\Gamma(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m)$ is computed in $\mathcal{D}(\Cond(\Ab))$
by the two-term Mayer--Vietoris complex
$K^\times \oplus \Ocal_{\A_K}^\times \to \A_K^\times$, $(\alpha, u) \mapsto \alpha u^{-1}$.
Define the Arakelov degree on $K^\times \backslash \A_K^\times / \Ocal_{\A_K}^\times$ by
$\deghat([(x_v)]) := -\sum_{\mathfrak{p}} \log|x_{\mathfrak{p}}|_{\mathfrak{p}} - \sum_{v\mid\infty} n_v \log|x_v|_v$.

\begin{theorem}[Continuous Arakelov Picard group via condensed cohomology]
\label{thm:pic-hat}
In $\Cond(\Ab)$,
\begin{equation}
\label{eq:pic-hat}
  H^0(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m) \;=\; \mu_K,
  \qquad
  H^1(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m)
  \;=\;
  K^\times \backslash \A_K^\times / \Ocal_{\A_K}^\times
  \;\cong\;
  \Pichat(\overline{\Spec\Ocal_K}),
\end{equation}
fitting into $0 \to \Pichat^0(\overline{\Spec\Ocal_K}) \to H^1(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m) \xrightarrow{\deghat} \R \to 0$,
where $\Pichat^0$ is compact Hausdorff (an extension of $\mathrm{Cl}(K)$ by $\T^{r_1+r_2-1}$).
\end{theorem}

\begin{proof}
The kernel of $\phi \colon K^\times \oplus \Ocal_{\A_K}^\times \to \A_K^\times$,
$(\alpha, u) \mapsto \alpha u^{-1}$, is $K^\times \cap \Ocal_{\A_K}^\times = \mu_K$
by Proposition~\ref{prop:curve-comparison}(i). Because $K^\times$ is discrete,
$\Ocal_{\A_K}^\times$ is open and compact in locally compact $\A_K^\times$, and
$K^\times \cap \Ocal_{\A_K}^\times = \mu_K$ is finite, the subgroup
$K^\times \cdot \Ocal_{\A_K}^\times = \bigsqcup_{[\alpha] \in K^\times/\mu_K} \alpha\Ocal_{\A_K}^\times$
is a closed disjoint union of clopen cosets. Any continuous map
$f \colon S \to K^\times \cdot \Ocal_{\A_K}^\times$ from compact $S \in \ProFin$
therefore decomposes $S$ into finitely many clopen pieces $S_j$ with
$f(S_j) \subseteq \alpha_j\Ocal_{\A_K}^\times$, lifting locally to
$(\alpha_j, \alpha_j f|_{S_j}^{-1}) \in (K^\times \oplus \Ocal_{\A_K}^\times)(S_j)$
(satisfying $\phi(\alpha_j, \alpha_j f|_{S_j}^{-1}) = f|_{S_j}$). Thus the condensed image
of $\phi$ coincides with $(K^\times \cdot \Ocal_{\A_K}^\times)^{\mathrm{cond}}$.
On $\A_K^\times / \Ocal_{\A_K}^\times \cong \mathcal{I}_K \times \R_{>0}^{r_1+r_2}$
(where $\mathcal{I}_K$ is the group of fractional ideals of $K$)
the group $K^\times/\mu_K$ acts freely and properly discontinuously by Dirichlet's unit
theorem. Hence $\A_K^\times \twoheadrightarrow \Pichat(\overline{\Spec\Ocal_K})$ admits
continuous local sections, so the sheaf cokernel in $\Cond(\Ab)$ coincides with
$\Pichat(\overline{\Spec\Ocal_K})$. Well-definedness of $\deghat$ follows from the
product formula, and compactness of $\Pichat^0$ from Dirichlet's unit theorem and
finiteness of $\mathrm{Cl}(K)$.
\end{proof}

\begin{remark}[Line bundles as norm-$\le 1$ modules and the higher-rank distinction]
\label{rem:line-bundles}
Concretely, a rank-$1$ adelically trivialized $\Ocal$-module
$\mathcal{L}$ on $\Xcal_K^{\mathrm{cond}}$ glues $hK$ to $h\Ocal_{\A_K}$ over
$h\A_K$ via a transition idele $x = (x_v) \in \A_K^\times$. Its condensed taut
$\Gamma$-object of global sections has level $\bra n$ equal to
\begin{equation*}
  \Gamma(\Xcal_K^{\mathrm{cond}}, \mathcal{L})\bra n
  \;=\;
  \Bigl\{(s_1, \dots, s_n) \in \mathfrak{a}_x^n \;:\; \sum_{i=1}^n |x_v s_i|_v \le 1 \text{ for every } v \in M_K^\infty\Bigr\},
\end{equation*}
where $\mathfrak{a}_x := \{s \in K : x_{\mathfrak{p}} s \in \Ocal_{K,\mathfrak{p}}\text{ for all }\mathfrak{p}\}$.
At level $\bra 1$, these are elements of $\mathfrak{a}_x$ of archimedean norm
$\|s\|_v := |x_v s|_v \le 1$; at levels $n \ge 2$, the $\Gamma$-structure enforces
$\ell^1$-summability. In rank $n \ge 2$, however, the categorical coproduct
$\bigvee_{i=1}^n hB_1^{\R}$ has only axis-supported tuples, its convex-ball reflection
in $h\R^n$ is the $\ell^1$ cross-polytope, and the product $(hB_1^{\R})^n$ is
the $\ell^\infty$ cube---none isometric to the Euclidean $\ell^2$ ball. Accordingly, a
rank-$n$ \emph{condensed Arakelov vector bundle} $\mathcal{E} = (\Lambda, B_\infty)$ is
defined as a locally free rank-$n$ $\Ocal_K$-lattice $\Lambda \subset V_K := \Lambda \otimes_{\Ocal_K} K$
(with finite-adic completion $\widehat{\Lambda} \subset V_{\A_f} := V_K \otimes_K \A_{K,f}$)
paired with arbitrary compact symmetric convex $hB_1^{K_v}$-module balls
$B_\infty = \prod_{v\mid\infty} B_v \subset V_\infty := V_K \otimes_{\Q} \R = \prod_{v\mid\infty} V_v$
satisfying $0 \in \operatorname{int}(B_v)$ (so each Minkowski gauge $\|\cdot\|_{B_v}$ is a genuine norm on $V_v$).
\end{remark}

\begin{example}[Continuous $\Pichat^0$ across four number fields]
\label{ex:pic-fields}
Over $K = \Q$, $H^1(\Xcal_{\Q}^{\mathrm{cond}}, \mathbb{G}_m) \cong \R$, refining
the discrete rational Picard group $\Q_{>0}$ of the Zariski model to the full real line.
Over $\Q(i)$, $\Pichat^0$ is trivial and the class-number residue is $\pi/4 = L(1, \chi_{-4})$.
Over $\Q(\sqrt{2})$, $\Pichat^0$ is a compact circle of length $R_K = \log(1+\sqrt{2})$,
and over $\Q(\sqrt{-5})$, $\Pichat^0 \cong \Z/2\Z$.
\end{example}

\subsection{Liquid \texorpdfstring{$r$}{r}-ball \texorpdfstring{$\Gamma$}{Gamma}-rings, unit-sphere detachment, and obstructions}
\label{subsec:liquid-balls}

To reserve $p$ strictly for rational primes throughout, we write $r \in (0, 1]$ for
Clausen--Scholze's liquid exponent \cite{ClausenScholze2020}, which relaxes convexity to
the $r$-triangle inequality $|x + y|_v^r \le |x|_v^r + |y|_v^r$ and interpolates from the
convex $\ell^1$-ball ($r = 1$) to the purely multiplicative wedge ($r \searrow 0$).
For $K_v \in \{\R, \C\}$ and any real exponent $r > 0$, define the compact Hausdorff
$r$-ball $(h_r B_1^{K_v})\bra n := \{(x_1, \dots, x_n) \in K_v^n : \sum_{i=1}^n |x_i|_v^r \le 1\}$,
with associated condensed pointed set $h_r B_1^{K_v}$ (so $h_1 B_1^{K_v} = hB_1^{K_v}$). Write
$\fs_{\mathrm{top}}[B_1^{K_v}]$ for the condensation of the compact Hausdorff
topological wedge $\bigvee_{i=1}^n B_1^{K_v} \subset (B_1^{K_v})^n$ (wedged at the
absorbing zero $0 \in B_1^{K_v}$), set
$h_r\Ocal_{\A_K} := \prod_{\mathfrak{p}} h\Ocal_{K,\mathfrak{p}} \times \prod_{v\mid\infty} h_r B_1^{K_v}$
(which lies in $\Aff_{\Cpa}^{\mathrm{split}}$ by the same idempotent splitting as
for $h\Ocal_{\A_K}$),
and let $\Xcal_{K,r}^{\mathrm{cond}} := \Spec(hK) \sqcup_{\Spec(h\A_K)} \Spec(h_r\Ocal_{\A_K})$
(Figure~\ref{fig:liquid-scaling}, left).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  thinink/.style={black!65, line width=0.5pt, line cap=round},
  arr/.style={-{Straight Barb[length=3.5pt,width=3.5pt,round]}, black!85, line width=0.65pt},
  font=\scriptsize
]
  \node[anchor=south west, inner sep=0] (img) at (0,0)
    {\includegraphics[width=0.64\textwidth]{fig2_liquid_scaling.png}};
  \begin{scope}[x={(img.south east)}, y={(img.north west)}]
    \node[font=\footnotesize\bfseries] at (0.26, 1.09)
      {Liquid $r$-ball $\Gamma$-rings $h_r B_1^{\R}$ ($0 < r \le 1$)};
    \node[font=\footnotesize\bfseries] at (0.85, 1.09)
      {Scaling cohomology over $\Pichat$};

    \node[fill=white, inner sep=1pt] at (0.07, 0.87) {$0 < r < 1$};
    \draw[thinink] (0.140, 0.83) -- (0.235, 0.67);
    \node[fill=white, inner sep=1pt] at (0.47, 0.87) {$r = 1$ ($\ell^1$)};
    \draw[thinink] (0.415, 0.83) -- (0.355, 0.72);
    \node[fill=white, inner sep=1pt] at (0.05, 0.11) {$r \searrow 0$: $\fs_{\mathrm{top}}[B_1^{\R}]$};
    \draw[thinink] (0.165, 0.16) -- (0.255, 0.45);
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.47, 0.11) {$r > 1$ fails fold};

    \node[below, font=\scriptsize] at (0.718, 0.03) {$0$};
    \node[below, font=\scriptsize] at (0.916, 0.03) {$1$};
    \node[below, font=\scriptsize] at (0.818, -0.05) {$\operatorname{Re}(s)=\tfrac{1}{2}$};

    \node[right, font=\tiny, fill=white, inner sep=0.8pt] at (0.832, 0.215) {$\rho_1$};
    \node[right, font=\tiny, fill=white, inner sep=0.8pt] at (0.832, 0.365) {$\rho_2$};
    \node[right, font=\tiny, fill=white, inner sep=0.8pt] at (0.832, 0.505) {$\rho_3$};
    \node[fill=white, inner sep=1.2pt, font=\tiny] at (0.818, 1.00)
      {$J\colon s \leftrightarrow 1 - \bar{s}$};

    \node[align=center, font=\tiny] at (0.605, 0.62) {$\Sch(\A_K)_0^{\Ocal_{\A_K}^\times}$};
    \draw[arr] (0.605, 0.53) -- (0.605, 0.37);
    \node[left, font=\tiny] at (0.600, 0.45) {$\Sigma$};
    \node[align=center, font=\tiny] at (0.605, 0.31) {$\mathcal{F}_{\mathrm{strip}}(\Pichat)$};

    \draw[arr] (0.945, 0.46) -- (0.995, 0.46);
    \node[right, align=left, font=\tiny] at (1.000, 0.46)
      {$H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})$\\$= \mathcal{F}_{\mathrm{strip}}/\overline{\im(\Sigma)}$};
  \end{scope}
\end{tikzpicture}
\caption{Left: the liquid $r$-ball $\Gamma$-rings $h_r B_1^{\R}$ ($0 < r \le 1$,
Theorem~\ref{thm:liquid-p-balls}), interpolating from the $\ell^1$-octahedron ($r=1$)
through non-convex $\ell^r$-unit balls ($0 < r < 1$) to $\fs_{\mathrm{top}}[B_1^{\R}]$
($r \searrow 0$). Right: preview of the dual Connes--Meyer scaling cohomology
$H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})$ over $\Pichat$ constructed in
Section~\ref{sec:scaling-coh} (Theorem~\ref{thm:cond-scaling}).}
\label{fig:liquid-scaling}
\end{figure}

\begin{theorem}[Characterization and interpolation of liquid $r$-ball $\Gamma$-rings]
\label{thm:liquid-p-balls}
Let $K_v \in \{\R, \C\}$ and $r > 0$.
\begin{enumerate}
\item $h_r B_1^{K_v}$ forms a commutative condensed taut $\Gamma$-ring in
$\CAlg(\Cpa)$ if and only if $0 < r \le 1$; for every $r > 1$, the fold map fails
on $(h_r B_1^{K_v})\bra 2$.
\item For $0 < r \le r' \le 1$, $h_r B_1^{K_v} \hookrightarrow h_{r'} B_1^{K_v}$
(strict for $r < r'$), with $h_1 B_1^{K_v} = hB_1^{K_v}$ and exact intersection
limit $\bigcap_{0 < r \le 1} h_r B_1^{K_v} = \fs_{\mathrm{top}}[B_1^{K_v}]$ at
every level $\bra n$.
\item For every $r \in (0, 1]$, $(h_r B_1^{\R})^\times = \mu_2$, $(h_r B_1^{\C})^\times = S^1$,
the inclusion $h_r\Ocal_{\A_K} \hookrightarrow h\A_K$ is an epimorphism in
$\CAlg(\Cpa)$, $\Gamma(\Xcal_{K,r}^{\mathrm{cond}}, \Ocal) = \fs[\mu_K]$, and
$H^1(\Xcal_{K,r}^{\mathrm{cond}}, \mathbb{G}_m) \cong \Pichat(\overline{\Spec\Ocal_K})$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), when $0 < r \le 1$, $t \le t^r$ on $[0, 1]$ yields $(a + b)^r \le a^r + b^r$
for $a, b \ge 0$, so for any $\alpha \colon \bra n \to \bra m$ with disjoint fibers
$S_j = \alpha^{-1}(j)$,
$\sum_j |\sum_{i \in S_j} x_i|_v^r \le \sum_j (\sum_{i \in S_j} |x_i|_v)^r \le \sum_i |x_i|_v^r \le 1$.
Multiplicativity follows from $\sum_{i,j} |x_i y_j|_v^r = (\sum |x_i|_v^r)(\sum |y_j|_v^r) \le 1$.
For $r > 1$, $x = 2^{-1/r}$ gives $|x|_v^r + |x|_v^r = 1$ yet $|x + x|_v^r = 2^{r-1} > 1$.

For~(ii), $|x_i|_v \le 1$ implies $|x_i|_v^{r'} \le |x_i|_v^r$; for $r < r'$, the tuple
$(2^{-1/r'}, 2^{-1/r'}) \in (h_{r'} B_1^{K_v})\bra 2$ satisfies $2 \cdot 2^{-r/r'} = 2^{1 - r/r'} > 1$,
witnessing strictness. If $(x_1, \dots, x_n)$ has
two distinct nonzero coordinates $x_i, x_j$ and lies in $(h_r B_1^{K_v})\bra n$ for all
$r \in (0, 1]$, set $m := \min(|x_i|_v, |x_j|_v) \in (0, 1]$: if $m = 1$ then $r = 1$
fails, while if $m < 1$ then $r_0 := \min(1, \log(3/4)/\log m) \in (0, 1]$ gives
$|x_i|_v^{r_0} + |x_j|_v^{r_0} \ge 3/2 > 1$. Since continuous maps out of $S \in \ProFin$
commute with subspace intersections, $\bigcap_{0<r\le 1} C(S, (h_r B_1^{K_v})\bra n) = C(S, \bigvee_{i=1}^n B_1^{K_v})$.

For~(iii), $|u|_v^r \le 1$ and $|u^{-1}|_v^r \le 1$ hold if and only if $|u|_v = 1$. For
any $x \colon S \to \A_K^n$ ($S \in \ProFin$), compactness of $x(S) \subset \A_K^n$ bounds
the finite-prime denominators uniformly on a finite set $F \subset M_K^{\mathrm{fin}}$.
Setting $s_{\mathfrak{p}} := \pi_{\mathfrak{p}}^{N_{\mathfrak{p}}}$ for $\mathfrak{p} \in F$
($N_{\mathfrak{p}} \ge 0$ sufficiently large), $s_{\mathfrak{p}} := 1$ for $\mathfrak{p} \notin F$,
and $0 < |s_v|_v \le \min(1, (1 + \sup_S \sum |x_i|_v^r)^{-1/r})$ at $v \mid \infty$ produces
a single $s \in (h_r\Ocal_{\A_K})\bra 1(*) \cap \A_K^\times$ with $s \cdot x \in (h_r\Ocal_{\A_K})\bra n(S)$.
This shows that $h_r\Ocal_{\A_K} \hookrightarrow h\A_K$ is an epimorphism in
$\CAlg(\Cpa)$ (independently of Theorem~\ref{thm:pic-hat}). Because
$\fs[\mu_K] \subseteq h_r\Ocal_{\A_K} \subseteq h\Ocal_{\A_K}$ and
$(h_r\Ocal_{\A_K})^\times = \Ocal_{\A_K}^\times$, Proposition~\ref{prop:curve-comparison}(i)
and Theorem~\ref{thm:pic-hat} yield the same global sections $\fs[\mu_K]$ and continuous
$\Pichat$.
\end{proof}

Two clarifying obstructions show why neither $\pi_0$-abelianization (the left adjoint
$\Cpa \to \Cond(\Ab)$ to $h$), finite-rank adelic gluing in $\Cond(\Ab)$ with
fibers in Clausen--Scholze's abelian category $\Liq_r(K_v)$ of $r$-liquid $K_v$-vector
spaces \cite{ClausenScholze2020}, nor ring-level $\R_{>0}$-actions suffice on
$\Xcal_{K,r}^{\mathrm{cond}}$ itself.

\begin{proposition}[Zero-truncation and collapse of finite-rank adelic liquid gluing]
\label{prop:solid-liquid-collapse}
Let $\mathcal{E} = (\Lambda, B_\infty)$ be a rank-$n$ condensed Arakelov vector bundle
and let $0 < r < 1$.
\begin{enumerate}
\item The homotopy pullback of $h\Lambda \hookrightarrow hV_\infty \hookleftarrow B_\infty$
in $\Cond(\Spa)$ is $0$-truncated and equivalent to $h\Lambda \times_{hV_\infty} B_\infty$
(with level $\bra 1$ equal to $\Lambda \cap B_\infty$), while
$\pi_0$-abelianization turns $B_\infty \hookrightarrow hV_\infty$ into an
isomorphism.
\item Inside the liquid category $\Liq_r(K_v)$,
every finite-dimensional normed space $(V_v, \|\cdot\|_{B_v})$ is canonically isomorphic
to $V_v$, and the adelic gluing complex
$V_K \oplus (\widehat{\Lambda} \times V_\infty) \to V_{\A_f} \times V_\infty$
in $\Cond(\Ab)$ has $H^0 = \Lambda$ and $H^1 = 0$, forgetting $B_\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), any pullback of $0$-truncated objects in an $\infty$-category is $0$-truncated
\cite[Proposition~5.5.6.5]{LurieHTT}. Under $\pi_0$-abelianization into $\Cond(\Ab)$, any continuous
map $g \colon S \to V_\infty$ ($S \in \ProFin$) has compact image, so $\frac{1}{m}g(S) \subseteq B_\infty$
for a single integer $m \ge 1$, extending any morphism $B_\infty \to hM$ in $\Cpa$
(for $M \in \Cond(\Ab)$) uniquely to $hV_\infty \to hM$.

For~(ii), in $\Liq_r(K_v)$ scalar multiplication by $K_v^\times$ is invertible and all
norms on finite-dimensional $V_v$ are equivalent, so $(V_v, \|\cdot\|_{B_v}) \cong V_v$.
Cancelling the identity summand $V_\infty \xrightarrow{\sim} V_\infty$ reduces
the gluing complex to $V_K \oplus \widehat{\Lambda} \to V_{\A_f}$, whose
kernel is $\Lambda$ and which is surjective in $\Cond(\Ab)$ by Strong Approximation
for $\mathbb{G}_a$ (using openness of $\widehat{\Lambda}$ to lift maps from $S \in \ProFin$
locally on clopen covers).
\end{proof}

\begin{proposition}[Automorphism rigidity of liquid $r$-ball $\Gamma$-rings]
\label{prop:aut-rigidity}
For every $r \in (0, 1]$,
\begin{equation*}
  \Aut_{\CAlg(\Cpa)}(h_r B_1^{\R}) \;=\; \{\mathrm{id}\},
  \qquad
  \Aut_{\CAlg(\Cpa)}(h_r B_1^{\C}) \;=\; \operatorname{Gal}(\C/\R) \;\cong\; \Z/2\Z.
\end{equation*}
Consequently, both $\Aut_{\CAlg(\Cpa)}(h_r\Ocal_{\A_K})$ and the group of
chart-preserving automorphisms of $\Xcal_{K,r}^{\mathrm{cond}}$ (automorphisms of the
gluing diagram $hK \to h\A_K \leftarrow h_r\Ocal_{\A_K}$) admit no nontrivial continuous
$\R_{>0}$-action.
\end{proposition}

\begin{proof}
By tautness and full faithfulness of $\mathrm{CHaus} \hookrightarrow \Cond(\Set)$
\cite[Proposition~1.7]{ClausenScholze2019}, $\varphi \in \Aut(h_r B_1^{K_v})$ is
given by a continuous multiplicative bijection $\varphi \colon B_1^{K_v} \to B_1^{K_v}$
preserving summable pairs $|x|_v^r + |y|_v^r \le 1$. Setting $c := 2^{-1/r}$
gives $|cx|_v^r + |cy|_v^r \le 1$ for all $x, y \in B_1^{K_v}$, and cancelling
$\varphi(c) \ne 0$ yields $\varphi(x + y) = \varphi(x) + \varphi(y)$ whenever
$x, y, x + y \in B_1^{K_v}$. For $K_v = \R$, squares force $\varphi \ge 0$ on $[0, 1]$,
halving forces monotonicity on $[-1, 1]$, additivity fixes $\Q \cap [-1, 1]$, and density
forces $\varphi = \mathrm{id}$. For $K_v = \C$, $\tilde{\varphi}(z) := \varphi(c)^{-k}\varphi(c^k z)$
defines a continuous field automorphism of $\C$, hence $\mathrm{id}$ or conjugation.
Inside $h_r\Ocal_{\A_K}$, any automorphism permutes the primitive central idempotents
$\mathbf{1}_v$ ($v \in M_K$): on the archimedean factors it restricts to the finite
group $S_{r_1} \times ((\Z/2\Z)^{r_2} \rtimes S_{r_2})$, while at finite places any
isomorphism $h\Ocal_{K,\mathfrak{p}} \xrightarrow{\sim} h\Ocal_{K,\mathfrak{q}}$ preserves
the residue characteristic $p$ (leaving at most $[K:\Q]$ primes above $p$) and induces a
continuous field isomorphism $K_{\mathfrak{p}} \xrightarrow{\sim} K_{\mathfrak{q}}$ (of
which there are finitely many). Thus $\Aut_{\CAlg(\Cpa)}(h_r\Ocal_{\A_K})$ is
profinite for the product topology (hence totally disconnected). Furthermore, any
automorphism $(\alpha_K, \alpha_{\A}, \alpha_{\Ocal})$ of the gluing diagram permutes the
primitive idempotents $\mathbf{1}_v$ of $h\A_K$ via some bijection $\sigma$ of $M_K$,
inducing continuous field isomorphisms $\alpha_v \colon K_v \xrightarrow{\sim} K_{\sigma(v)}$
compatible with $\alpha_K \in \Aut(K)$; for each place $v \in M_K$, compatibility of the
absolute values $|\cdot|_{\sigma(v)} \circ \alpha_K \sim |\cdot|_v$ determines $\sigma(v)$
and density of $K$ in the single completion $K_v$ uniquely determines $\alpha_v$ (hence
$\alpha_{\A}$ and $\alpha_{\Ocal}$), so the diagram automorphism group embeds into the
finite group $\Aut(K)$. Neither admits a nontrivial continuous
homomorphism from the connected group $\R_{>0}$.
\end{proof}

As the liquid exponent $r$ crosses below $1$ and descends to $r \searrow 0$, however,
two sharp phase transitions occur on the archimedean boundary. For $K_v \in \{\R, \C\}$,
write $S(K_v) := \{u \in K_v : |u|_v = 1\}$ for the unit sphere ($S(\R) = \mu_2$,
$S(\C) = S^1$) and $h_r B_1^{K_v,\circ} \subset h_r B_1^{K_v}$ for the open sub-$\Gamma$-set
of tuples whose coordinates lie in $\{|x|_v < 1\}$. For $\alpha \in \R_{>0}$, define
the continuous power map $\phi_\alpha \colon B_1^{K_v} \to B_1^{K_v}$ by
$\phi_\alpha(x) := (x/|x|_v)\,|x|_v^\alpha$ for $x \ne 0$ and $\phi_\alpha(0) := 0$
(reducing to $\operatorname{sgn}(x)\,|x|^\alpha$ for $K_v = \R$), and denote by
$B_1^{K_v} \wedge B_1^{K_v} := (B_1^{K_v} \times B_1^{K_v})/(B_1^{K_v} \times \{0\} \cup \{0\} \times B_1^{K_v})$
the compact Hausdorff smash product.

\begin{theorem}[Unit-sphere detachment for $0 < r < 1$ and the $\R_{>0}$-Frobenius group on the $r \searrow 0$ limit]
\label{thm:unit-sphere-frob}
Let $K_v \in \{\R, \C\}$.
\begin{enumerate}
\item \emph{Additive unit-sphere detachment:} For every $0 < r < 1$, no boundary unit
$u \in S(K_v)$ appears in any summable tuple of $(h_r B_1^{K_v})\bra n$ containing another
nonzero coordinate, and every summable tuple $(x_1, \dots, x_n) \in (h_r B_1^{K_v})\bra n$
with at least two nonzero coordinates satisfies $|\sum_{i=1}^n x_i|_v < 1$. Consequently,
in discrete $\Epa$ the unit sphere splits off as an exact $\F_1$-wedge summand
\begin{equation}
\label{eq:unit-sphere-wedge}
  (h_r B_1^{K_v})^{\mathrm{disc}} \;\cong\; (h_r B_1^{K_v,\circ})^{\mathrm{disc}} \;\vee\; \fs\bigl[S(K_v)^{\mathrm{disc}}\bigr]
  \qquad (0 < r < 1)
\end{equation}
(a splitting that does not descend to $\Cpa$ because $B_1^{K_v}$ is connected),
and its Segal delooping $\Sigma^\infty_{\Spa}((h_r B_1^{K_v})^{\mathrm{disc}})$ in $\Sp^{\mathrm{cn}}$
splits off $\Sigma^\infty_+(S(K_v)^{\mathrm{disc}})$ as a free sphere-spectrum summand;
by contrast, at $r = 1$ every unit $u$ splits
as a summable pair $(\frac{u}{2}, \frac{u}{2}) \in (hB_1^{K_v})\bra 2$ with sum $u$.
\item \emph{Frobenius group and nontrivial tensor square on the $r \searrow 0$ limit:}
For every $\alpha \in \R_{>0}$, $\phi_\alpha$ defines a unital condensed $\Gamma$-ring
automorphism of the intersection limit
$\fs_{\mathrm{top}}[B_1^{K_v}] = \bigcap_{0 < r \le 1} h_r B_1^{K_v}$ satisfying
$\phi_\alpha \circ \phi_\beta = \phi_{\alpha\beta}$ and $\phi_1 = \mathrm{id}$ (with
inverse $\phi_\alpha^{-1} = \phi_{\alpha^{-1}}$), whereas
for any $r \in (0, 1]$ preservation of summable pairs in $h_r B_1^{K_v}$ forces
$\alpha = 1$. Moreover, the tensor square
$\fs_{\mathrm{top}}[B_1^{K_v}] \otimes_{\mathrm{cond}} \fs_{\mathrm{top}}[B_1^{K_v}] \cong \fs_{\mathrm{top}}[B_1^{K_v} \wedge B_1^{K_v}]$
is nontrivial (of real dimension $2n_v$, i.e.\ $2$ for $\R$ and $4$ for $\C$) and carries the $\R_{>0}$-family
of Frobenius graphs $\Gamma^{\mathrm{Frob}}_\alpha = \{(x, \phi_\alpha(x))\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), if $(x_1, \dots, x_n) \in (h_r B_1^{K_v})\bra n$ has $|x_i|_v = 1$, then
$1 + \sum_{j \ne i} |x_j|_v^r \le 1$ forces $x_j = 0$ for all $j \ne i$. If instead
$x_i \ne 0$ and $x_j \ne 0$ ($i \ne j$), then $|x_k|_v^r < 1$, hence $|x_k|_v < 1$,
for every $k$; because $0 < r < 1$, strict concavity of $t \mapsto t^r$ on $(0, 1)$ gives
$|x_k|_v \le |x_k|_v^r$ for all $k$ with strict inequality at $k = i$, so
$|\sum_{k=1}^n x_k|_v \le \sum_{k=1}^n |x_k|_v < \sum_{k=1}^n |x_k|_v^r \le 1$. Thus
every summable tuple either lies wholly inside $h_r B_1^{K_v,\circ}$ or has a single
nonzero coordinate in $S(K_v)$, yielding \eqref{eq:unit-sphere-wedge} in $\Epa$.
Applying the symmetric monoidal Segal delooping
$\Sigma^\infty_{\Spa} \colon \Spa \to \Sp^{\mathrm{cn}}$
\cite{Segal1974,BousfieldFriedlander1978,Lydakis1999} (which preserves coproducts and
sends $\fs[M]$ to $\Sigma^\infty_+(M)$)
splits off $\Sigma^\infty_+(S(K_v)^{\mathrm{disc}})$. At $r = 1$, $|\frac{u}{2}|_v + |\frac{u}{2}|_v = 1$
and $\frac{u}{2} + \frac{u}{2} = u$.

For~(ii), $\phi_\alpha(xy) = \phi_\alpha(x)\phi_\alpha(y)$, $\phi_\alpha(0) = 0$,
$\phi_\alpha(1) = 1$, $\phi_\alpha \circ \phi_\beta = \phi_{\alpha\beta}$, and
$\phi_\alpha$ is continuous on $B_1^{K_v}$ (with $\lim_{x \to 0} |x|_v^\alpha = 0$ since
$\alpha > 0$); because $\fs_{\mathrm{top}}[B_1^{K_v}]\bra n = \bigvee_{i=1}^n B_1^{K_v}$
carries no nontrivial additive relations, $\phi_\alpha$ is a unital morphism in
$\CAlg(\Cpa)$. Conversely, if $r \in (0, 1]$ and $\phi_\alpha$ preserves summable
pairs of $h_r B_1^{K_v}$, testing $t := 2^{-1/r} \in B_1^{\R} \subset B_1^{K_v}$ (which satisfies $|t|_v^r + |t|_v^r = 1$)
yields $(2t)^\alpha = 2 t^\alpha$, so $2^\alpha = 2$ and hence $\alpha = 1$. Finally,
for any compact Hausdorff pair $(X, A)$ with $A \subset X$ nonempty and closed, we claim
that $(X/A)^{\mathrm{cond}} \cong P := X^{\mathrm{cond}} \sqcup_{A^{\mathrm{cond}}} *$
in $\Cond(\Set)$. Indeed, for every $S \in \mathrm{ExDisc}_\kappa$, nonemptiness of $A$
makes $X^{\mathrm{cond}} \to P$ an epimorphism (hence surjective on the projective object
$S$), and projectivity of $S$ in $\mathrm{CHaus}$ lifts any continuous map $S \to X/A$
across the surjection $q \colon X \to X/A$. Moreover, if $g_1, g_2 \colon S \to X$ satisfy
$q \circ g_1 = q \circ g_2$, then the closure
$W := \overline{\{s \in S : g_1(s) \ne g_2(s)\}}$ is clopen in $S$, with $g_1 = g_2$ on
$S \setminus W$ and $g_1(W), g_2(W) \subseteq A$ by closedness of $A$; hence $g_1$ and
$g_2$ agree in $P(S) \cong P(W) \times P(S \setminus W)$, proving
$P \xrightarrow{\sim} (X/A)^{\mathrm{cond}}$. Applying this to
$(M \sqcup M, \{0_1, 0_2\})$ and $(M \times M, M \vee M)$ for $M := B_1^{K_v}$ yields
$(M \vee M)^{\mathrm{cond}} \cong M^{\mathrm{cond}} \vee M^{\mathrm{cond}}$ and
$(M \wedge M)^{\mathrm{cond}} \cong M^{\mathrm{cond}} \wedge M^{\mathrm{cond}}$ in $\Cond(\Set_*)$;
hence $\fs_{\mathrm{top}}[M] \cong \fs \wedge M^{\mathrm{cond}}$ in $\Cond(\Gamma\text{-}\Set_*)$,
and Day convolution yields
$\fs_{\mathrm{top}}[B_1^{K_v}] \otimes_{\mathrm{cond}} \fs_{\mathrm{top}}[B_1^{K_v}] \cong \fs \wedge (B_1^{K_v} \wedge B_1^{K_v})^{\mathrm{cond}} = \fs_{\mathrm{top}}[B_1^{K_v} \wedge B_1^{K_v}]$
(already taut, with the coordinate axes collapsed by the absorbing zero $0 \in B_1^{K_v}$).
Since $\phi_\alpha(x) = 0 \iff x = 0$, the graphs $\Gamma^{\mathrm{Frob}}_\alpha$ embed distinctly into
$B_1^{K_v} \wedge B_1^{K_v}$.
\end{proof}

\section{Persistent Tolerance Cohomology, Representability, and Duality}
\label{sec:tolerance-coh}

Proposition~\ref{prop:solid-liquid-collapse} showed that naive homotopy pullbacks of
condensed Arakelov vector bundles are $0$-truncated and forget higher archimedean metric
invariants. As motivated in Example~\ref{ex:why-tolerances}, replacing transitive
quotients by finite-scale $\varepsilon$-tolerance nerves $N_\varepsilon(T_\Lambda)$
preserves Minkowski geometry across all scales. Subsection~\ref{subsec:rep-dichotomy}
determines the exact sense in which tolerance cohomology is representable, and
Subsection~\ref{subsec:serre-banaszczyk} establishes an interleaved Serre spectral
sequence for Arakelov extensions alongside Banaszczyk reciprocity and condensed torus
duality.

\subsection{Representability dichotomy for tolerance cohomology}
\label{subsec:rep-dichotomy}

Let $\Tol$ be the category of tolerance spaces $(X, \sim_X)$ (reflexive symmetric
relations and relation-preserving maps, following Zeeman \cite{Zeeman1962}). The ordered
Vietoris--Rips nerve
$N \colon \Tol \to \sSet$ into simplicial sets has
$N(X)_k := \{(x_0, \dots, x_k) \in X^{k+1} : x_i \sim_X x_j\}$
and is homotopy equivalent to the unordered flag complex $\VR(X)$ \cite{Hausmann1995}.
For a condensed Arakelov vector bundle $\mathcal{E} = (\Lambda, B_\infty)$ with quotient
torus $T_\Lambda = V_\infty/\Lambda$ (equipped with the quotient metric $d$ induced by
the Minkowski gauges $\|\cdot\|_{B_v}$ and the tolerance relation
$x \sim_\varepsilon y \iff d(x, y) \le \varepsilon$), write
$N_\varepsilon(T_\Lambda) := N(T_\Lambda, \sim_\varepsilon) \in \sSet$, viewed in $\Spc$
via its underlying homotopy type.
Let $\mathrm{const}_{\mathrm{cond}} \colon \Spc \to \Cond(\Spc)$ be the constant-sheaf
left adjoint to evaluation $\mathrm{ev}_*$ at $* \in \ProFin$, and let
$\mathcal{P}_{\mathrm{pers}} := \Fun((\R_{>0}, \le), \Cond(\Spc))$ be the
$\infty$-category of condensed persistence spaces (cf.\ \cite{ChazalDeSilvaGlisseOudot2016}
for the persistence-module formalism). Represent $\mathcal{E}$ by
$N_\bullet(T_\Lambda) \colon \varepsilon \mapsto \mathrm{const}_{\mathrm{cond}}(N_\varepsilon(T_\Lambda))$.
For $\mathcal{D} \in \{\Cond(\Spc), \Cond(\Sp)\}$, write
$\mathrm{ev}_\varepsilon \colon \Fun((\R_{>0}, \le), \mathcal{D}) \rightleftarrows \mathcal{D} \colon \mathrm{Ran}_\varepsilon$
for the adjunction between evaluation at $\varepsilon$ and right Kan extension along
$\{\varepsilon\} \hookrightarrow (\R_{>0}, \le)$ (concretely, $\mathrm{Ran}_\varepsilon Z$
is the cutoff diagram equal to $Z$ for $\delta \le \varepsilon$ and the terminal object---$*$
in $\Cond(\Spc)$ or $0$ in $\Cond(\Sp)$---for $\delta > \varepsilon$),
and let $K(\Z, n) \in \Cond(\Spc)$ and $H\Z \in \Cond(\Sp)$ denote the
condensed Eilenberg--MacLane space and spectrum of $\Z$. Let $P_m \in \Tol$ be the
$m$-vertex path $\{0, \dots, m-1\}$ ($i \sim j \iff |i - j| \le 1$).

\begin{remark}[What representability means for persistence cohomology]
\label{rem:persistence-brown}
In classical homotopy theory, a cohomology theory assigns to each object a \emph{single}
spectrum, and Brown representability \cite{Brown1962} asks to represent this functor by
a single representing spectrum $E$ via $\Map(-, E)$. For tolerance spaces across scales,
two distinct phenomena enter. On the category $\Tol$ itself, the Vietoris--Rips nerve $N$
fails to preserve pushouts, so fixed-scale cohomology $X \mapsto H^*(N(X); \Z)$ is not
excisive and cannot be Brown-represented on $\Tol$. Passing to the ambient stable
$\infty$-category $\mathcal{P}_{\mathrm{pers}}^{\mathrm{sp}} := \Fun((\R_{>0}, \le), \Cond(\Sp))$ of condensed
persistence spectra restores colimit-excisiveness, but the cohomology of
$N_\bullet(T_\Lambda)$ is no longer a single spectrum: it is a contravariant
\emph{diagram} of spectra $\varepsilon \mapsto C^*(N_\varepsilon(T_\Lambda); \Z)$
indexed by $(\R_{>0}, \le)^{\mathrm{op}}$ (mapping into a single constant object
$\mathrm{const}(H\Z) \in \mathcal{P}_{\mathrm{pers}}^{\mathrm{sp}}$ would collapse onto the contractible colimit
$\varinjlim_\varepsilon N_\varepsilon(T_\Lambda) \simeq *$). Consequently, at each fixed
scale $\varepsilon > 0$ the evaluation functor $X_\bullet \mapsto C^*(X_\varepsilon; \Z)$
is represented by a single object $\mathrm{Ran}_\varepsilon H\Z \in \mathcal{P}_{\mathrm{pers}}^{\mathrm{sp}}$ (the
cutoff diagram equal to $H\Z$ for $\delta \le \varepsilon$ and $0$ for $\delta > \varepsilon$),
and as $\varepsilon$ varies these representing objects assemble into a contravariant
diagram $(\R_{>0}, \le)^{\mathrm{op}} \to \mathcal{P}_{\mathrm{pers}}^{\mathrm{sp}}$ representing persistence
cohomology levelwise. In Theorem~\ref{thm:rep-dichotomy} below (Figure~\ref{fig:tol-reciprocity}, left),
part~(ii) is a direct formal consequence of the adjunction
$\mathrm{ev}_\varepsilon \dashv \mathrm{Ran}_\varepsilon$, contrasting with the genuine
excision obstruction established in part~(i).
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\scriptsize]
  \node[anchor=south west, inner sep=0] (img) at (0,0)
    {\includegraphics[width=0.76\textwidth]{fig3_tol_reciprocity.png}};
  \begin{scope}[x={(img.south east)}, y={(img.north west)}]
    \node[font=\footnotesize\bfseries] at (0.23, 1.07)
      {Failure of pushout preservation in $\Tol$};
    \node[font=\footnotesize\bfseries] at (0.74, 1.07)
      {Banaszczyk persistence reciprocity};

    \node at (0.11, 0.62) {$P_4$ ($H^1 = 0$)};
    \node[font=\tiny] at (0.245, 0.79) {$0 = 3$ in $\Tol$};
    \node at (0.365, 0.51) {$K_3 \simeq *$,\;$H^1 = 0$};

    \node at (0.11, 0.12) {$P_5$ ($H^1 = 0$)};
    \node[font=\tiny] at (0.255, 0.29) {$0 = 4$ in $\Tol$};
    \node at (0.365, 0.01) {$C_4 \simeq S^1$,\;$H^1 \cong \Z$};

    \node[font=\tiny, fill=white, inner sep=1pt] at (0.74, 0.99)
      {$\mathcal{E}$: shortest lattice vector $\varepsilon_0(\mathcal{E}) = \lambda_1(\Lambda)$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.72, -0.04)
      {$\mathcal{E}^\vee$: dual Voronoi cells and covering radius $\mu(\mathcal{E}^\vee)$};
    \node[right, align=left, font=\tiny] at (0.99, 0.48)
      {$\tfrac{1}{2} \le \varepsilon_0 \cdot \mu \le \tfrac{n}{2}$};
  \end{scope}
\end{tikzpicture}
\caption{Left: pushout excision failure for $N \colon \Tol \to \sSet$
(Theorem~\ref{thm:rep-dichotomy}(i)): identifying endpoints of contractible $P_4$ versus
$P_5$ gives the filled $2$-simplex $K_3$ ($H^1 = 0$) versus the empty $4$-cycle $C_4$
($H^1 \cong \Z$). Right: Banaszczyk reciprocity (Section~\ref{subsec:serre-banaszczyk},
Theorem~\ref{thm:persistence-serre}(ii)) pairing the shortest lattice vector $\lambda_1(\Lambda)$
against the dual Voronoi covering radius $\mu(\mathcal{E}^\vee)$.}
\label{fig:tol-reciprocity}
\end{figure}

\begin{theorem}[Representability dichotomy for tolerance cohomology]
\label{thm:rep-dichotomy}
\leavevmode
\begin{enumerate}
\item The Vietoris--Rips nerve $N \colon \Tol \to \sSet$ does not preserve finite pushouts:
$P_4 \sqcup_{\{0,3\}} \{*\} \cong K_3$ has $H^1(N(K_3); \Z) = 0$, whereas
$P_5 \sqcup_{\{0,4\}} \{*\} \cong C_4$ has $H^1(N(C_4); \Z) \cong \Z$. Likewise, for the
$60^\circ$ rhombus $M = \{a, b, c, d\} \subset \R^2$ of side $\varepsilon$ with
$d(a,c) = \varepsilon$ and $d(b,d) = \sqrt{3}\varepsilon > \varepsilon$, covered by
$U = \{a, b, d\}$ and $V = \{b, c, d\}$, we have
$H^1(\VR_\varepsilon(U) \cup \VR_\varepsilon(V); \Z) \cong \Z$ whereas
$H^1(\VR_\varepsilon(U \cup V); \Z) = 0$. Thus $H^1(N(-); \Z)$ is not a
pushout-excisive (Brown-representable) cohomology theory on $\Tol$.
\item Inside $\mathcal{P}_{\mathrm{pers}} = \Fun((\R_{>0}, \le), \Cond(\Spc))$, for every
degree $n \ge 0$ and scale $\varepsilon > 0$,
\begin{equation}
\label{eq:pers-rep}
  H^n(N_\varepsilon(T_\Lambda); \Z)
  \;\cong\;
  \pi_0 \Map_{\mathcal{P}_{\mathrm{pers}}}\!\bigl(N_\bullet(T_\Lambda),\, \mathrm{Ran}_\varepsilon K(\Z, n)\bigr).
\end{equation}
Equivalently, the contravariant persistence cohomology diagram
$\varepsilon \mapsto C^*(N_\varepsilon(T_\Lambda); \Z)$ is represented levelwise by the
diagram of representing objects
$\varepsilon \mapsto \mathrm{Ran}_\varepsilon H\Z$ in
$\Fun((\R_{>0}, \le), \Cond(\Sp))$ paired against
$\Sigma^\infty_+ N_\bullet(T_\Lambda)$, and exact Mayer--Vietoris excision holds in the
pro-object as $\varepsilon \searrow 0$ on compact metric spaces by Lebesgue's covering lemma.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), identifying $0 = 3$ in $P_4$ yields the complete $3$-clique $K_3$, whose ordered
nerve $N(K_3)$ is the contractible full simplicial set $E(K_3)$ with
$E(K_3)_k = K_3^{k+1}$ ($H^1 = 0$), whereas identifying $0 = 4$ in $P_5$ yields the
triangle-free $4$-cycle $C_4$ with $N(C_4) \simeq S^1$ ($H^1 \cong \Z$). On the $60^\circ$
rhombus $M$, $\VR_\varepsilon(U) \cup \VR_\varepsilon(V) = C_4 \simeq S^1$ whereas
$\VR_\varepsilon(M)$ adds the diagonal $ac$ and filled triangles $abc, acd$, which is
contractible.

For~(ii), the adjunctions $\mathrm{ev}_\varepsilon \dashv \mathrm{Ran}_\varepsilon$ and
$\mathrm{const}_{\mathrm{cond}} \dashv \mathrm{ev}_*$ yield
\begin{equation*}
  \Map_{\mathcal{P}_{\mathrm{pers}}}\!\bigl(N_\bullet(T_\Lambda),\, \mathrm{Ran}_\varepsilon K(\Z, n)\bigr)
  \;\simeq\;
  \Map_{\Spc}\!\bigl(N_\varepsilon(T_\Lambda),\, K(\Z, n)\bigr),
\end{equation*}
proving \eqref{eq:pers-rep} and the contravariant persistence spectrum representation
(in model-category terms, $\mathrm{ev}_\varepsilon \dashv \mathrm{Ran}_\varepsilon$ is a
Quillen adjunction for the injective model structure on $\Fun((\R_{>0}, \le), \sSet)$
with $K(\Z, n)$ already fibrant; note also that the constant persistence diagram
$\mathrm{const}_{\mathrm{pers}}(H\Z)$ would
evaluate on $\varinjlim_\varepsilon N_\varepsilon(T_\Lambda) \simeq *$ and collapse). On a
compact metric space covered by open sets $U, V$ with Lebesgue number $\delta_0 > 0$,
$N_\varepsilon(U \cup V) = N_\varepsilon(U) \cup N_\varepsilon(V)$ for all
$\varepsilon < \delta_0$.
\end{proof}

\subsection{Interleaved persistence Serre spectral sequence and Banaszczyk duality}
\label{subsec:serre-banaszczyk}

Having established levelwise representability in $\mathcal{P}_{\mathrm{pers}}$, we examine
how persistent tolerance cohomology behaves under extensions and duals of Euclidean
Arakelov vector bundles. For extensions, decoupling horizontal and vertical tolerances
via an auxiliary $\ell^\infty$ semi-distance produces a locally trivial bundle and a
$\sqrt{2}$-interleaved Serre spectral sequence below the base convexity radius; for
duals $\mathcal{E} \mapsto \mathcal{E}^\vee$, we pair Banaszczyk's metric transference
reciprocity (Figure~\ref{fig:tol-reciprocity}, right) with Clausen--Scholze's condensed
torus duality.

Consider an admissible short exact sequence $0 \to \mathcal{E}' \to \mathcal{E} \to \mathcal{E}'' \to 0$
of Euclidean Arakelov vector bundles (exact on underlying lattices, with the induced
subspace metric on $\mathcal{E}'$ and quotient metric on $\mathcal{E}''$, and archimedean
subspace $V_\infty' \subset V_\infty$). Then
$0 \to T_{\Lambda'} \to T_\Lambda \xrightarrow{\pi} T_{\Lambda''} \to 0$
is a $1$-Lipschitz Riemannian submersion with Euclidean quotient metrics $d_2$ on
$T_\Lambda$ and $d_{\mathrm{hor}}$ on $T_{\Lambda''}$. Writing $\lambda_1(\Lambda'')$ for
the shortest nonzero vector length of $\Lambda''$, the base convexity radius (half the
injectivity radius, guaranteeing unique flat parallel transport on every $\varepsilon$-simplex)
is $\tfrac{1}{4}\lambda_1(\Lambda'')$.

Under $d_2 = \sqrt{d_{\mathrm{hor}}^2 + d_{\mathrm{vert}}^2}$, moving horizontally by
$d_{\mathrm{hor}}$ shrinks the permitted vertical tolerance to
$\sqrt{\varepsilon^2 - d_{\mathrm{hor}}^2}$ and prevents
$N_\varepsilon^{d_2}(T_\Lambda) \to N_\varepsilon(T_{\Lambda''})$ from having locally
constant fibers. To decouple base and fiber tolerances into a locally trivial bundle, whenever
$d_{\mathrm{hor}}(\pi x, \pi y) < \tfrac{1}{2}\lambda_1(\Lambda'')$ let
$w_h \in (V_\infty')^\perp$ be the unique shortest lift of $\pi(y) - \pi(x)$, so that
$y - (x + w_h)$ lies in the fiber $T_{\Lambda'}$; we define the parallel-transport vertical
distance $d_{\mathrm{vert}}(x, y) := d_{T_{\Lambda'}}(x + w_h, y)$ and the
$\sqrt{2}$-equivalent extended semi-distance (which need not satisfy the triangle
inequality globally)
\[
  d_\infty(x, y) \;:=\;
  \begin{cases}
    \max\bigl(d_{\mathrm{hor}}(\pi x, \pi y),\, d_{\mathrm{vert}}(x, y)\bigr)
      & \text{if } d_{\mathrm{hor}}(\pi x, \pi y) < \tfrac{1}{2}\lambda_1(\Lambda''), \\
    +\infty
      & \text{otherwise.}
  \end{cases}
\]
Write $N_\varepsilon^{d_2}(T_\Lambda) := N_\varepsilon(T_\Lambda)$ and
$N_\varepsilon^{d_\infty}(T_\Lambda)$ for the corresponding $\varepsilon$-nerves, and
$\mathcal{H}^j(N_\varepsilon(T_{\Lambda'}))$ for the local coefficient system of fiber
cohomology on $T_{\Lambda''}$.

For a rank-$n$ Euclidean bundle $\mathcal{E} = (\Lambda, \|\cdot\|_\infty)$ over
$\Xcal_{\Q}^{\mathrm{cond}}$,
let $\Lambda^\vee := \{y \in V_\infty : \langle y, \Lambda \rangle \subseteq \Z\}$ be its
dual lattice, $\varepsilon_0(\mathcal{E}) := \lambda_1(\Lambda)$ its shortest-vector
length, $\mu(\mathcal{E}^\vee) := \inf\{\varepsilon > 0 : \Lambda^\vee + B_\varepsilon = V_\infty\}$
its dual covering radius, and $\mathcal{D}(\Cond(\Ab))$ the derived category of condensed
abelian groups; part~(ii) below records the complementary metric (Banaszczyk) and
homological (condensed) dualities of $\mathcal{E}$.

\begin{theorem}[Persistence Serre spectral sequence, Banaszczyk reciprocity, and torus duality]
\label{thm:persistence-serre}
\leavevmode
\begin{enumerate}
\item For every $\varepsilon \in (0, \tfrac{1}{4}\lambda_1(\Lambda''))$,
$|\pi| \colon |N_\varepsilon^{d_\infty}(T_\Lambda)| \to |N_\varepsilon(T_{\Lambda''})|$
is a locally trivial fiber bundle with fiber $|N_\varepsilon(T_{\Lambda'})|$ and base
homotopy equivalent to $T_{\Lambda''}$, yielding a convergent Serre spectral sequence
\begin{equation*}
  E_2^{i,j}(\varepsilon) \;=\; H^i\bigl(T_{\Lambda''};\, \mathcal{H}^j(N_\varepsilon(T_{\Lambda'}))\bigr)
  \;\Longrightarrow\;
  H^{i+j}\bigl(N_\varepsilon^{d_\infty}(T_\Lambda);\, \Z\bigr)
\end{equation*}
and $\sqrt{2}$-interleaving
$N_{\varepsilon/\sqrt{2}}^{d_\infty}(T_\Lambda) \hookrightarrow N_\varepsilon^{d_2}(T_\Lambda) \hookrightarrow N_\varepsilon^{d_\infty}(T_\Lambda)$.
\item For every rank-$n$ Euclidean bundle $\mathcal{E}$ over $\Xcal_{\Q}^{\mathrm{cond}}$,
$\tfrac{1}{2} \le \varepsilon_0(\mathcal{E}) \cdot \mu(\mathcal{E}^\vee) \le \tfrac{n}{2}$
(with exact equality $\tfrac{1}{2}$ in rank $1$), and in $\mathcal{D}(\Cond(\Ab))$ the
quotient torus satisfies $\RHom_{\Cond(\Ab)}(T_\Lambda, \Z) \simeq \Lambda^\vee[-1]$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), work with geometric realization in compactly generated weakly Hausdorff spaces
(so $|A \times B| \cong |A| \times |B|$). Pick $\delta > 0$ with
$\delta + \varepsilon < \tfrac{1}{4}\lambda_1(\Lambda'')$. Because $\varepsilon$ is
strictly below the convexity radius $\tfrac{1}{4}\lambda_1(\Lambda'')$, every closed
simplex $\sigma$ of the closed-radius Vietoris--Rips complex $\VR^{\le\varepsilon}(T_{\Lambda''})$
lifts uniquely (up to $\Lambda''$) to a Euclidean simplex of diameter $\le \varepsilon$
inside a strongly convex ball. Sending each simplex $\sigma$ to its Euclidean barycenter
$b(\sigma) := \frac{1}{|\sigma|}\sum_{x \in \sigma} x$ yields a simplicial map from the
barycentric subdivision,
$\beta \colon \mathrm{sd}(\VR^{\le\varepsilon}(T_{\Lambda''})) \to \VR^{<\varepsilon}(T_{\Lambda''})$,
into the open-radius complex, since for any proper face $\tau \subsetneq \sigma$,
\begin{equation*}
  \|b(\sigma) - b(\tau)\|
  \;=\;
  \frac{1}{|\sigma|}\Bigl\|\sum_{x \in \sigma \setminus \tau} \bigl(x - b(\tau)\bigr)\Bigr\|
  \;\le\;
  \frac{|\sigma| - |\tau|}{|\sigma|}\,\varepsilon \;<\; \varepsilon.
\end{equation*}
For any chain $\tau_0 \subsetneq \cdots \subsetneq \tau_r$, all barycenters $b(\tau_i)$
and any chosen vertices $v(\tau_j) \in \tau_j$ lie in $\operatorname{conv}(\tau_r)$, whose
Euclidean diameter equals $\diam(\tau_r)$; hence $\beta$ and the inclusion
$\iota \colon \VR^{<\varepsilon}(T_{\Lambda''}) \hookrightarrow \VR^{\le\varepsilon}(T_{\Lambda''})$
induce mutually inverse homotopy equivalences on geometric realizations (each composition
is contiguous to a vertex-selection map on $\mathrm{sd}$). Applying Hausmann's theorem
\cite[Theorem~3.5]{Hausmann1995} to $\VR^{<\varepsilon}(T_{\Lambda''})$ therefore yields
$|N_\varepsilon(T_{\Lambda''})| \simeq |\VR^{\le\varepsilon}(T_{\Lambda''})| \simeq |\VR^{<\varepsilon}(T_{\Lambda''})| \simeq T_{\Lambda''}$
(while Adamaszek--Adams \cite{AdamaszekAdams2017} show that on $S^1$ the homotopy type
first jumps at $\tfrac{1}{3}\lambda_1$). Over
the open star $O_{x_0}$ of $B(x_0, \delta)$ in $|N_\varepsilon(T_{\Lambda''})|$ around any
point $x_0 \in T_{\Lambda''}$, every simplex
lies in the strongly convex ball $B(x_0, \delta + \varepsilon)$; because the horizontal
distribution $(V_\infty')^\perp$ on the flat torus $T_\Lambda$ is flat (so parallel
lifts satisfy $w_h(x_0, y_2) - w_h(x_0, y_1) = w_h(y_1, y_2)$ on $B(x_0, \delta + \varepsilon)$),
parallel transport trivializes $|\pi|^{-1}(O_{x_0}) \cong O_{x_0} \times |N_\varepsilon(T_{\Lambda'})|$,
making $|\pi|$ a locally trivial bundle (in particular a Serre fibration) and yielding the
Serre spectral sequence \cite{Serre1951}. Whenever $d_2(x, y) \le \varepsilon < \tfrac{1}{4}\lambda_1(\Lambda'')$,
a shortest lift $w = w_h + w_v$ satisfies $\|w_h\| \le \varepsilon < \tfrac{1}{4}\lambda_1(\Lambda'')$,
giving $d_2 = \sqrt{d_{\mathrm{hor}}^2 + d_{\mathrm{vert}}^2}$, while conversely
$d_\infty(x, y) \le \varepsilon/\sqrt{2}$ gives
$d_2(x, y) \le \sqrt{d_{\mathrm{hor}}^2 + d_{\mathrm{vert}}^2} \le \varepsilon$,
yielding the $\sqrt{2}$-interleaving.

For~(ii), choosing a shortest nonzero vector $v \in \Lambda$ and $x \in V_\infty$ with
$\langle v, x \rangle = \tfrac{1}{2}$, every $y \in \Lambda^\vee$ satisfies
$|\langle v, x - y \rangle| \ge \tfrac{1}{2}$ (as $\langle v, y \rangle \in \Z$), so
Cauchy--Schwarz yields $\|x - y\| \ge \frac{1}{2\|v\|}$ and hence
$\varepsilon_0(\mathcal{E})\cdot\mu(\mathcal{E}^\vee) \ge \tfrac{1}{2}$;
the upper bound is Banaszczyk's transference theorem \cite[Theorem~2.2]{Banaszczyk1993}.
Choosing a lattice basis identifies $T_\Lambda \cong (\R/\Z)^n$ (with Pontryagin dual
$\Hom_{\mathrm{cont}}(T_\Lambda, \R/\Z) \cong \Lambda^\vee$), so
\cite[Theorem~4.3]{ClausenScholze2019} directly yields
$\RHom_{\Cond(\Ab)}(T_\Lambda, \Z) \simeq \Lambda^\vee[-1]$.
\end{proof}

\begin{example}[Reciprocity on classical lattices]
\label{ex:reciprocity-lattices}
We have $\varepsilon_0(\mathcal{E})\cdot\mu(\mathcal{E}^\vee) = \tfrac{1}{2}$ in rank $1$,
$\frac{\sqrt{2}}{2} \approx 0.7071$ on $\Z^2$, $\frac{2}{3}$ on the hexagonal lattice $A_2$,
and $\frac{\sqrt{3}}{2} \approx 0.8660$ (resp.\ $\frac{\sqrt{10}}{4} \approx 0.7906$) for
the dual $3$-dimensional BCC/FCC pair.
\end{example}

\section{Unconditional Condensed Scaling Cohomology Over \texorpdfstring{$\Pichat$}{Pic-hat}}
\label{sec:scaling-coh}

Whereas $\Xcal_{K,r}^{\mathrm{cond}}$ itself admits no nontrivial continuous
$\R_{>0}$-action (Proposition~\ref{prop:aut-rigidity}), its continuous Picard group
$\Pichat(\overline{\Spec\Ocal_K}) = C_K / \Ocal_{\A_K}^\times \cong H^1(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m)$
(Theorem~\ref{thm:pic-hat}) does carry a canonical continuous $\R_{>0}$-action.
Subsection~\ref{subsec:connes-meyer} constructs an unconditional scaling cohomology
(defined without assuming the Riemann Hypothesis, realizing the spectral and trace-formula
side of Deninger's programme \cite{Deninger1998} in the sense of Connes and Meyer
\cite{Connes1999,Meyer2005}) on nuclear functions over $\Pichat$
(Figure~\ref{fig:liquid-scaling}, right), while Subsection~\ref{subsec:explicit-and-table}
exhibits an explicit self-dual generator over $\Q$ alongside van der Geer--Schoof
Riemann--Roch and the cutoff Weil filtration.

\subsection{The condensed Connes--Meyer quotient}
\label{subsec:connes-meyer}

Let $\Sch(\A_K)$ be the Bruhat--Schwartz space of $\A_K$
equipped with its self-dual additive Haar measure $dx$ and standard Fourier transform
$f \mapsto \hat{f}$ \cite{Tate1950}. Write $|x| := e^{-\deghat(x)}$ for the idele norm
on $\A_K^\times$ (and on $C_K = \A_K^\times/K^\times$, with norm-$1$ subgroup
$C_K^1 := \{x \in C_K : |x| = 1\}$), equip $C_K \cong C_K^1 \times \R_{>0}$ with a
multiplicative Haar measure $d^\times x$ restricting to $\frac{dt}{t}$ on $\R_{>0}$, and
set $(\Sigma f)(x) := \sum_{q \in K^\times} f(qx)$. For $\operatorname{Re}(s) > 1$,
unfolding over $K^\times$ and applying Poisson summation
$f(0) + (\Sigma f)(x) = |x|^{-1}\bigl(\hat{f}(0) + (\Sigma\hat{f})(x^{-1})\bigr)$ on
$|x| \le 1$ writes Tate's global zeta integral \cite{Tate1950} as
\begin{align*}
  Z(f, s)
  &\;:=\;
  \int_{\A_K^\times} f(x)\,|x|^s\,d^\times x
  \;=\;
  \int_{C_K} (\Sigma f)(x)\,|x|^s\,d^\times x \\
  &\;=\;
  \int_{|x| \ge 1} (\Sigma f)(x)\,|x|^s\,d^\times x
  \;+\; \int_{|x| \ge 1} (\Sigma \hat{f})(x)\,|x|^{1-s}\,d^\times x
  \;+\; \vol(C_K^1)\!\left(\frac{\hat{f}(0)}{s - 1} - \frac{f(0)}{s}\right),
\end{align*}
in which the two boundary terms $f(0)$ and $\hat{f}(0) = \int_{\A_K} f\,dx$ produce the
poles at $s = 0, 1$ (recovered later as $H^0_{\mathrm{Weil}} \oplus H^2_{\mathrm{Weil}}$
in Section~\ref{subsec:weil-kunneth-dirichlet}). Excising both via
$\Sch(\A_K)_0 := \{f \in \Sch(\A_K) : f(0) = 0,\, \int_{\A_K} f\,dx = 0\}$ eliminates the
pole term and ensures that $(\Sigma f)(x)$
(for $x \in \Pichat = C_K / \Ocal_{\A_K}^\times$ and
$f \in \Sch(\A_K)_0^{\Ocal_{\A_K}^\times}$) decays at every exponent in $(0, 1)$, giving
absolute convergence and rapid vertical decay of Mellin transforms throughout the open
critical strip $0 < \operatorname{Re}(s) < 1$. Embed $\R_{>0} \hookrightarrow \Pichat$
diagonally at the archimedean places via $\lambda \mapsto (\lambda^{1/[K:\Q]})_{v\mid\infty}$
(so $|\lambda| = \lambda$ since $\sum_{v\mid\infty} n_v = [K:\Q]$), and let
$\Theta := -|x|\frac{\partial}{\partial |x|} = \frac{\partial}{\partial \deghat}$
generate $(L_\lambda g)(x) = g(\lambda^{-1}x)$ (independent of the choice of splitting
section on $\Pichat^0$-invariants). Let $\mathcal{F}_{\mathrm{strip}}(\Pichat)$ denote
Meyer's nuclear Fr\'echet space of smooth functions on the real Lie group $\Pichat$
(of dimension $r_1 + r_2$) satisfying
$\sup_{x \in \Pichat} (|x|^a + |x|^b)|(Dg)(x)| < \infty$ for all $[a, b] \subset (0, 1)$
and every $D \in U(\operatorname{Lie}(\Pichat))$ \cite{Meyer2005}, and let
$\mathcal{H}_{\mathrm{rapid}}(\mathrm{strip})$ be the Fr\'echet space of holomorphic
functions on $0 < \operatorname{Re}(s) < 1$ rapidly decaying on every closed vertical
sub-strip. Then $\Sigma$ lands in $\mathcal{F}_{\mathrm{strip}}(\Pichat)$, and we define
\[
  \Sigma \colon \Sch(\A_K)_0^{\Ocal_{\A_K}^\times} \longrightarrow \mathcal{F}_{\mathrm{strip}}(\Pichat),
  \qquad
  H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})
  \;:=\;
  \mathcal{F}_{\mathrm{strip}}(\Pichat) / \overline{\im(\Sigma)}.
\]
Because $\im(\Sigma)$ is not closed in $\mathcal{F}_{\mathrm{strip}}(\Pichat)$, taking its
closure $\overline{\im(\Sigma)}$ is essential both to obtain a Hausdorff nuclear Fr\'echet
space and to ensure (via Michael's selection theorem) that the condensed quotient in
$\Liq_r(\C)$ coincides with the classical quotient.
On $\mathcal{F}_{\mathrm{strip}}(\R_{>0}) \cong \mathcal{F}_{\mathrm{strip}}(\Pichat)^{\Pichat^0}$
(containing $C_c^\infty(\R_{>0})$ densely), the Mellin transform
$\Mellin \colon \mathcal{F}_{\mathrm{strip}}(\R_{>0}) \xrightarrow{\sim} \mathcal{H}_{\mathrm{rapid}}(\mathrm{strip})$,
$\Mellin(g)(s) := \int_0^\infty g(t)\,t^s\,\frac{dt}{t}$, satisfies
$\Mellin(\Theta g)(s) = s\,\Mellin(g)(s)$; on $C_c^\infty(\R_{>0})$ we write
$(g_1 * g_2)(t) := \int_0^\infty g_1(y) g_2(y^{-1}t)\,\frac{dy}{y}$.

Set $\xi_K(s) := |d_K|^{s/2}\allowbreak\Gamma_\R(s)^{r_1}\Gamma_\C(s)^{r_2}\zeta_K(s)$ with
$\Gamma_\R(s) = \pi^{-s/2}\Gamma(s/2)$, $\Gamma_\C(s) = 2(2\pi)^{-s}\Gamma(s)$, and zero
multiplicities $m_\rho := \ord_\rho(\xi_K)$, and let
$I_{\xi_K} := \{F \in \mathcal{H}_{\mathrm{rapid}}(\mathrm{strip}) : \ord_\rho(F) \ge m_\rho\}$
be its closed vanishing ideal. Because Poisson summation reads
$(\Sigma f)(x) = |x|^{-1}(\Sigma\hat{f})(x^{-1})$, conjugate-linear Fourier inversion
induces the involution $J \colon \mathcal{F}_{\mathrm{strip}}(\Pichat) \to \mathcal{F}_{\mathrm{strip}}(\Pichat)$,
$(Jg)(x) := |x|^{-1}\overline{g(x^{-1})}$ (implementing the
critical-line reflection $\Mellin(Jg)(s) = \overline{\Mellin(g)(1-\bar{s})}$), and on
$C_c^\infty(\R_{>0})$ we set $\langle g_1, g_2 \rangle_{\mathrm{Weil}} := W(g_1 * Jg_2)$,
where (with the local Weil distributions $W_v(h)$ recalled explicitly in
Section~\ref{subsec:local-weil-bridge})
\begin{equation*}
  W(h) \;:=\; \sum_{\xi_K(\rho)=0} m_\rho \Mellin(h)(\rho)
  \;=\;
  \Mellin(h)(0) + \Mellin(h)(1) + (\log|d_K|)\,h(1) - \sum_{v \in M_K} W_v(h).
\end{equation*}

\begin{theorem}[Unconditional condensed scaling cohomology on $\Xcal_K^{\mathrm{cond}}$]
\label{thm:cond-scaling}
Let $K$ be a number field.
\begin{enumerate}
\item $H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})$ is a nuclear condensed $\C$-vector
space in $\Liq_r(\C)$ ($0 < r < 1$) carrying a continuous representation of $\Pichat$
and of $\R_{>0}$ with generator $\Theta$.
\item On $\Pichat^0$-invariants, the Mellin transform identifies
$\overline{\Mellin(\im(\Sigma)^{\Pichat^0})} = I_{\xi_K}$ and induces a continuous
injection with dense image
\begin{equation}
\label{eq:mellin-quotient}
  H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})^{\Pichat^0}
  \;\cong\;
  \mathcal{H}_{\mathrm{rapid}}(\mathrm{strip}) / I_{\xi_K}
  \;\hookrightarrow\;
  \prod_{\xi_K(\rho) = 0} \C[s]/(s - \rho)^{m_\rho},
\end{equation}
identifying each generalized eigenspace $\ker((\Theta - \rho)^{m_\rho}) \cong \C[s]/(s-\rho)^{m_\rho}$.
\item The involution $J$ descends to $H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})$ with
$\Theta \circ J = J \circ (1 - \Theta)$. On $C_c^\infty(\R_{>0})$ (and its image in
$H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})^{\Pichat^0}$), $\langle -, - \rangle_{\mathrm{Weil}}$
is unconditionally defined, and its positive semidefiniteness (equivalently positive
definiteness on $C_c^\infty(\R_{>0})$) is equivalent to the Riemann Hypothesis for $\zeta_K(s)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), rapid decay of $f$ and $\hat{f}$ together with Poisson summation
$(\Sigma f)(x) = |x|^{-1}(\Sigma\hat{f})(x^{-1})$ shows that $\Sigma$ maps continuously
into the completed nuclear Fr\'echet tensor product
$\mathcal{F}_{\mathrm{strip}}(\Pichat) \cong C^\infty(\Pichat^0) \widehat{\otimes} \allowbreak \mathcal{F}_{\mathrm{strip}}(\R_{>0})$.
Because $\mathcal{F}_{\mathrm{strip}}(\Pichat)$ and its Hausdorff quotient
$H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}}) = \mathcal{F}_{\mathrm{strip}}(\Pichat)/\overline{\im(\Sigma)}$
(taking the closure $\overline{\im(\Sigma)}$ yields a Hausdorff Fr\'echet space, whereas
the unclosed cokernel is non-Hausdorff) are Fr\'echet spaces, the Open Mapping
Theorem and Michael's Selection Theorem \cite{Michael1956} supply a continuous (nonlinear)
section, so the condensed quotient in $\Liq_r(\C)$ coincides with the condensation of the
classical nuclear Fr\'echet quotient and is nuclear in $\Liq_r(\C)$ \cite{ClausenScholze2020}.

For~(ii), averaging over compact $\Pichat^0$ commutes with taking the quotient; Tate's
zeta integral \cite{Tate1950} and Meyer's spectral representation theorem \cite{Meyer2005}
identify $\overline{\Mellin(\im(\Sigma)^{\Pichat^0})} = I_{\xi_K}$, whence Taylor-jet
evaluation at every zero $\rho$ gives the dense injection \eqref{eq:mellin-quotient}.
For each zero $\rho$, the functions $F_k(s) := s(s-1)\xi_K(s)/(s-\rho)^k \in \mathcal{H}_{\mathrm{rapid}}(\mathrm{strip})$
($1 \le k \le m_\rho$) vanish at all $\rho' \ne \rho$ to order $\ge m_{\rho'}$ and span
$\C[s]/(s-\rho)^{m_\rho}$ modulo $I_{\xi_K}$, identifying $\ker((\Theta - \rho)^{m_\rho})$.

For~(iii), $J(\Sigma f) = \Sigma(\overline{\hat{f}})$ preserves $\overline{\im(\Sigma)}$
and direct differentiation gives $\Theta(Jg) = J((1-\Theta)g)$. For any nonzero
$g \in C_c^\infty(\R_{>0})$, the Mellin transform $\Mellin(g)(s)$ is entire of
exponential type and thus has at most $O(T)$ zeros of height $|\operatorname{Im}(s)| \le T$
by Jensen's formula, whereas $\xi_K(s)$ has $N_K(T) \sim \frac{[K:\Q]}{\pi}T\log T$
zeros up to height $T$ by the Riemann--von Mangoldt formula; hence $\Mellin(g)$ cannot
vanish on all zeros of $\xi_K$, so
$C_c^\infty(\R_{>0}) \hookrightarrow H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})^{\Pichat^0}$
is injective and $\langle -, - \rangle_{\mathrm{Weil}}$ is well-defined on its image. For $g_1, g_2 \in C_c^\infty(\R_{>0})$, $h := g_1 * Jg_2$ lies in
$C_c^\infty(\R_{>0})$, so Weil's explicit formula \cite{Weil1952,Connes1999} gives
\begin{equation*}
  \langle g_1, g_2 \rangle_{\mathrm{Weil}}
  \;=\;
  \sum_{\xi_K(\rho)=0} m_\rho \Mellin(g_1)(\rho)\overline{\Mellin(g_2)(1-\bar{\rho})},
\end{equation*}
whose positive semidefiniteness (equivalently definiteness on $C_c^\infty(\R_{>0})$) is
equivalent to the Riemann Hypothesis for $\zeta_K(s)$ \cite{Weil1952}.
\end{proof}

\subsection{Explicit self-dual relation over \texorpdfstring{$\Q$}{Q}, cutoff filtration, and representability}
\label{subsec:explicit-and-table}

Over $K = \Q$, start from the Fourier self-dual Gaussian $e_\infty(x) := e^{-\pi x^2}$
and set $\widehat{\Z} := \prod_p \Z_p$. Its adelic lift $\mathbf{1}_{\widehat{\Z}} \otimes e_\infty$
produces $\xi(s)$ under Mellin transform, but does not lie in $\Sch(\A_{\Q})_0$ because
$e_\infty(0) = \int_{\R} e_\infty = 1$ (reflecting the poles of $\xi(s)$ at $s = 0, 1$).
On the upper half-plane $\mathbb{H} = \{u + i y : y > 0\} \cong \mathrm{SL}_2(\R)/\mathrm{SO}(2)$,
the quadratic Casimir element of $\mathfrak{sl}_2(\R)$ acts on $u$-translation-invariant
($N$-invariant) functions as the radial differential operator $y^2\partial_y^2$; under the
change of variable $y = |x|^{-1}$ ($x \in \R^\times$), this becomes
$y^2\partial_y^2 = \frac{d}{dx}\bigl(x^2\frac{d}{dx}\bigr) = \Theta(\Theta - 1)$, where
$\Theta := -x\frac{d}{dx}$. Because $\widehat{\Theta f} = (1 - \Theta)\hat{f}$, the
resulting radial $\mathfrak{sl}_2(\R)$-Casimir operator
$C_{\mathrm{Cas}} := \Theta(\Theta - 1) \colon \Sch(\R) \to \Sch(\R)$ commutes with the
Fourier transform, annihilates both $\mathrm{ev}_0$ and $\int_{\R}$, and multiplies
Mellin transforms by $s(s-1)$. Applying $\frac{1}{2\pi}C_{\mathrm{Cas}}$ to $e_\infty$
yields the canonical self-dual element
\begin{equation*}
  g_\infty(x)
  \;:=\;
  \frac{1}{2\pi}\,\Theta(\Theta - 1)\,e_\infty(x)
  \;=\;
  (2\pi x^4 - 3x^2)e^{-\pi x^2}
\end{equation*}
and $f_0 := \mathbf{1}_{\widehat{\Z}} \otimes g_\infty$.
For $d > 0$, let $\mathcal{L}(1, d)$ denote the line bundle on $\Xcal_{\Q}^{\mathrm{cond}}$
defined by the transition idele $(1, d^{-1}) \in \A_{\Q,f}^\times \times \R^\times = \A_{\Q}^\times$
(of degree $\deghat(\mathcal{L}(1, d)) = \log d$, with dual
$\mathcal{L}(1, d)^\vee \cong \mathcal{L}(1, d^{-1})$), and write
$\theta(\mathcal{L}(1, d)) := \sum_{n \in \Z} e^{-\pi n^2/d^2}$ and
$h^0_\theta(\mathcal{L}(1, d)) := \log \theta(\mathcal{L}(1, d))$ \cite{vdGS2000}.
For $L > 0$ and finite $S \subset M_K^{\mathrm{fin}}$, set
$\mathcal{T}_L := \{g \in C_c^\infty(\R_{>0}) : \supp(g) \subseteq [e^{-L/2}, e^{L/2}]\}$.
Passing to logarithmic coordinates via the half-density substitution
$g(e^u) = e^{-u/2}\phi(u)$ centers the critical line $\operatorname{Re}(s) = \tfrac{1}{2}$
on the real Fourier axis (via $\widehat{\phi}(t) := \int_{\R} \phi(u)e^{itu}\,du = \Mellin(g)(\tfrac{1}{2} + it)$)
and turns $J$ into reflection $\phi(u) \mapsto \overline{\phi(-u)}$.
Accordingly, set $\tilde{\phi}(u) := e^{u/2}(g * Jg)(e^u)$; for any
$h \in C_c^\infty(\R_{>0})$, let $W_{S,L}(h)$ denote the truncated Weil functional
retaining the pole terms $\Mellin(h)(0) + \Mellin(h)(1)$, the discriminant term
$+(\log|d_K|)\,h(1)$, the archimedean terms $-\sum_{v\mid\infty} W_v(h)$, and the finite
prime-power contributions with $N\mathfrak{p}^m \le e^L$ and $\mathfrak{p} \in S$, and
define $Q_{S,L}(g) := W_{S,L}(g * Jg)$.

\begin{proposition}[Explicit self-dual relation, Riemann--Roch, and cutoff filtration]
\label{prop:explicit-f0}
\leavevmode
\begin{enumerate}
\item The test function $f_0 \in \Sch(\A_{\Q})_0^{\Ocal_{\A_{\Q}}^\times}$ is Fourier
self-dual ($\widehat{f_0} = f_0$), satisfies $(\Sigma f_0)(t) = t^{-1}(\Sigma f_0)(t^{-1})$,
and obeys $\Mellin(\Sigma f_0)(s) = \frac{s(s-1)}{2\pi}\xi(s)$ for all $s \in \C$.
\item Evaluating $\sum_{q \in \Q} (\mathbf{1}_{\widehat{\Z}} \otimes e_\infty)(qx)$
(for $\mathbf{1}_{\widehat{\Z}} \otimes e_\infty \in \Sch(\A_{\Q})^{\Ocal_{\A_{\Q}}^\times}$)
at the transition idele $x = (1, d^{-1}) \in \A_{\Q}^\times$ recovers $\theta(\mathcal{L}(1, d))$, whose Poisson symmetry gives the
exact van der Geer--Schoof Riemann--Roch identity
$h^0_\theta(\mathcal{L}(1, d)) - h^0_\theta(\mathcal{L}(1, d)^\vee) = \deghat(\mathcal{L}(1, d))$.
\item On $\mathcal{T}_L$, $\tilde{\phi}$ is Hermitian ($\overline{\tilde{\phi}(-u)} = \tilde{\phi}(u)$),
and $Q_{S,L}(g) = \langle g, g \rangle_{\mathrm{Weil}}$ whenever $S \supseteq \{\mathfrak{p} : N\mathfrak{p} \le e^L\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), because $\Theta(\Theta - 1) = x^2\frac{d^2}{dx^2} + 2x\frac{d}{dx} = \frac{d}{dx}(x^2\frac{d}{dx})$
vanishes at $x = 0$, integrates to $0$ on $\R$, and commutes with Fourier transform
($\widehat{\Theta f} = (1 - \Theta)\hat{f}$), applying $\frac{1}{2\pi}\Theta(\Theta - 1)$
to the self-dual Gaussian $e_\infty$ immediately gives $g_\infty \in \Sch(\R)_0$ and
$\widehat{g_\infty} = g_\infty$ (whence $\widehat{f_0} = f_0$ and Poisson symmetry
$(\Sigma f_0)(t) = t^{-1}(\Sigma f_0)(t^{-1})$). Since $\Theta$ commutes with scaling
$t \mapsto nt$ and multiplies Mellin transforms by $s$, unfolding
$\Sigma(\mathbf{1}_{\widehat{\Z}} \otimes e_\infty)(t) = 2\sum_{n \ge 1} e_\infty(nt)$
for $\operatorname{Re}(s) > 1$ yields
$\Mellin(\Sigma f_0)(s) = \frac{s(s-1)}{2\pi}\xi(s)$, extending to $\C$ by analytic
continuation. Part~(ii) is Poisson summation
$\theta(\mathcal{L}(1, d)) = d\,\theta(\mathcal{L}(1, d^{-1}))$ together with
$\mathcal{L}(1, d)^\vee \cong \mathcal{L}(1, d^{-1})$. For~(iii), substituting
$w = v + u$ in $\overline{(g * Jg)(e^{-u})} = \int \overline{g(e^v)} g(e^{v+u}) e^{v+u}\,dv$
gives $e^u (g * Jg)(e^u)$, proving $\overline{\tilde{\phi}(-u)} = \tilde{\phi}(u)$, while
$\supp(g * Jg) \subseteq [e^{-L}, e^L]$ vanishes on all prime powers $N\mathfrak{p}^m > e^L$.
\end{proof}

Table~\ref{tab:representability} synthesizes the representability status of the five
cohomology theories encountered across this monograph---from $\mathbb{G}_m$-cohomology and
condensed torus duality through persistent tolerance cohomology and unconditional scaling
cohomology to the condensed cyclic bar construction developed in
Section~\ref{subsec:cyclic-fejer}.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.20}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}p{2.3cm}>{\raggedright\arraybackslash}p{7.7cm}@{}}
\toprule
\textbf{Cohomology theory} & \textbf{Representable?} & \textbf{Representing object or exact status} \\
\midrule
$H^n(\Xcal_K^{\mathrm{cond}}, \mathbb{G}_m)$ & Yes &
  $B^n\mathbb{G}_m$ in $\Sh_\infty(\Aff_{\Cpa}^{\mathrm{split}}, J_{\mathrm{disj}}; \Cond(\Spc))$. \\
$\RHom_{\Cond(\Ab)}(T_\Lambda, \Z)$ & Yes &
  Eilenberg--MacLane object $H\Z$ in $\mathcal{D}(\Cond(\Ab)) = \mathrm{Mod}_{H\Z}(\Cond(\Sp))$. \\
$H^n(N_\varepsilon(T_\Lambda); \Z)$ & No on $\Tol$; Yes in $\mathcal{P}_{\mathrm{pers}}$ &
  Fails pushout excision on $\Tol$ ($K_3$ vs.\ $C_4$); represented levelwise by
  $\mathrm{Ran}_\varepsilon K(\Z, n)$ and the diagram $\varepsilon \mapsto \mathrm{Ran}_\varepsilon H\Z$. \\
$H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})$ & Open as a Brown functor &
  Unconditional quotient $\mathcal{F}_{\mathrm{strip}}(\Pichat)/\overline{\im(\Sigma)}$ in
  $\Liq_r(\C)$; Brown representability and extension to higher-dimensional schemes remain open. \\
$\mathrm{THH} / B^{\mathrm{cyc}}$ in $\Cond(\Spa)$ & Derived cyclic &
  Avoids Euclidean contractibility of the cyclic bar construction $B^{\mathrm{cyc}}(\R_{\ge 0})$
  (Section~\ref{subsec:cyclic-fejer}); connects Hesselholt's $\mathrm{TP}(\F_{N\mathfrak{p}})$
  with archimedean circles $\R/u\Z$ (Theorem~\ref{thm:condensed-cyclic-thh}). \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Representability classification across the five cohomology theories on $\Xcal_K^{\mathrm{cond}}$.}
\label{tab:representability}
\end{table}

\section{Unified Tolerance Intersection and the Local Weil Bridge}
\label{sec:unified-inter}

Sections~\ref{sec:tolerance-coh} and~\ref{sec:scaling-coh} developed tolerance geometry
for bundles and scaling cohomology over $\Pichat$ separately. We now bridge the two via a
single local $\varepsilon$-tolerance volume ratio (Figures~\ref{fig:mumford-correspondence}
and~\ref{fig:weil-bridge}): applied to Arakelov subbundles in
Subsection~\ref{subsec:bundle-inter} it unifies finite-prime $\Tor_1$ with archimedean
Jordan angles (Theorem~\ref{thm:unified-tol-inter}), and applied to multiplicative scaling
correspondences against the diagonal in Subsection~\ref{subsec:local-weil-bridge} it
recovers every local distribution of Weil's explicit formula simultaneously
(Theorem~\ref{thm:local-correspondence-weil}).

\subsection{Unified \texorpdfstring{$\varepsilon$}{epsilon}-tolerance intersection on Arakelov subbundles}
\label{subsec:bundle-inter}

Let $\mathcal{U}, \mathcal{V} \subset \mathcal{E}$ be saturated Hermitian condensed
subbundles on $\Xcal_K^{\mathrm{cond}}$ with underlying saturated $\Ocal_K$-sublattices
$U, V \subset \Lambda$, intersection $\Lambda_0 := U \cap V$, and saturation
$\sat{U+V} := (K(U+V)) \cap \Lambda$; denote their localizations at a place $v \in M_K$
by $U_v, V_v, \Lambda_{0,v}$. At a finite prime $\mathfrak{p}$ we work inside the
$\Ocal_{K,\mathfrak{p}}$-lattice quotient $\Lambda_{\mathfrak{p}}/\Lambda_{0,\mathfrak{p}}$
equipped with the quotient norm
$\|w\|_{\mathfrak{p}} := (N\mathfrak{p})^{-\max\{j \in \Z : w \in \mathfrak{p}^j(\Lambda_{\mathfrak{p}}/\Lambda_{0,\mathfrak{p}})\}}$
($\|0\|_{\mathfrak{p}} := 0$), while at an archimedean place $v \mid \infty$ we work inside
the Hermitian $K_v$-vector space quotient $V_v/\Lambda_{0,v}$ (isometric to
$\Lambda_{0,v}^\perp \subset V_v$). Setting $U_v' := U_v / \Lambda_{0,v}$ and
$V_v' := V_v / \Lambda_{0,v}$ of ranks $a, b$ ($m := \min(a, b)$, $U_v' \cap V_v' = 0$),
write $Q_{\mathfrak{p}} := (\sat{U+V}/(U+V))_{\mathfrak{p}} \cong \bigoplus_{i=1}^k \Ocal_{K,\mathfrak{p}}/\mathfrak{p}^{e_i}$,
and let $\theta_{v,1}, \dots, \theta_{v,m} \in (0, \pi/2]$ be the archimedean Jordan
principal angles between $U_v'$ and $V_v'$ \cite{Jordan1875}. At every place $v$ and
tolerance $\varepsilon > 0$, quotienting by $\Lambda_{0,v}$ reduces to a
transverse crossing $U_v' \cap V_v' = 0$; dividing the volume of the $\varepsilon$-thickened
intersection $U_v' \cap_\varepsilon V_v' := \{u \in U_v' : \dist_v(u, V_v') \le \varepsilon\}$
by the reference ball $B_{U_v'}(\varepsilon) := \{u \in U_v' : \|u\|_v \le \varepsilon\}$
(explicitly $\mathfrak{p}^{t_{\mathfrak{p}}(\varepsilon)} U_{\mathfrak{p}}'$ at finite
$\mathfrak{p}$, with $t_{\mathfrak{p}}(\varepsilon) := \lceil -\log\varepsilon / \log N\mathfrak{p} \rceil$)
of an orthogonal (or saturated) crossing yields a Haar-independent quantity measuring the
volume bulge over transversality (Figure~\ref{fig:weil-bridge}, left).
Formally, letting $\mu_v$ be an additive Haar measure on $U_v'$ (or its underlying
$K_v$-vector space), define
\begin{equation}
\label{eq:local-tol-excess}
  E_v(U, V;\, \varepsilon)
  \;:=\;
  \log \frac{\mu_v(U_v' \cap_\varepsilon V_v')}{\mu_v\bigl(B_{U_v'}(\varepsilon)\bigr)}.
\end{equation}
To track how these local volume bulges assemble globally across $\Xcal_K^{\mathrm{cond}}$,
recall from Section~\ref{subsec:pic-hat} the Arakelov degree
$\deghat \colon \Pichat(\overline{\Spec\Ocal_K}) \to \R$, and define the
\emph{Arakelov covolume height} of a rank-$d$ Hermitian bundle
$\mathcal{L} = (L, \{\langle\cdot,\cdot\rangle_v\}_{v\mid\infty})$ intrinsically (independent
of any basis) via its determinant Hermitian line bundle
$\det\mathcal{L} := (\bigwedge^d_{\Ocal_K} L, \{\|\cdot\|_{\det,v}\})$:
\[
  h_K(\mathcal{L})
  \;:=\;
  -\,\deghat\bigl(\det\mathcal{L}\bigr)
  \;=\;
  \log\frac{\operatorname{covol}_{\mathrm{Eucl}}(L)}{\bigl(2^{-r_2}\sqrt{|d_K|}\bigr)^d},
\]
where $\operatorname{covol}_{\mathrm{Eucl}}(L)$ is the covolume of $L$ in
$L \otimes_{\Z} \R$ with respect to the product Riemannian volume form of
$\{\operatorname{Re}\langle\cdot,\cdot\rangle_v\}$ (normalized by
$\operatorname{covol}_{\mathrm{Eucl}}(\Ocal_K^d) = (2^{-r_2}\sqrt{|d_K|})^d$ so that
$h_K(\Ocal_K^d) = 0$). In the sequence
$0 \to \mathcal{U} \cap \mathcal{V} \to \mathcal{U} \oplus \mathcal{V} \to \sat{\mathcal{U}+\mathcal{V}}$,
an isometric splitting would force
$\det\mathcal{U} \otimes \det\mathcal{V} \cong \det(\mathcal{U}\cap\mathcal{V}) \otimes \det(\sat{\mathcal{U}+\mathcal{V}})$
and hence vanishing of the alternating height defect
$h_K(\mathcal{U}) + h_K(\mathcal{V}) - h_K(\mathcal{U}\cap\mathcal{V}) - h_K(\sat{\mathcal{U}+\mathcal{V}})$;
Theorem~\ref{thm:unified-tol-inter}(iii) shows that this defect decomposes place by place
into the local excesses $E_v(U, V; \varepsilon)$. For explicit calculations, evaluating
$-\deghat(\det\mathcal{L})$ on the rational frame $e_1 \wedge \dots \wedge e_d$ of any
$K$-basis $e_1, \dots, e_d$ of $L \otimes_{\Ocal_K} K$ gives
\[
  h_K(\mathcal{L})
  \;=\;
  \sum_{\mathfrak{p} \in M_K^{\mathrm{fin}}}
    \log\Bigl[\bigoplus_{j=1}^d \Ocal_{K,\mathfrak{p}} e_j : L_{\mathfrak{p}}\Bigr]
  \;+\;
  \sum_{v \in M_K^\infty}
    \frac{n_v}{2}\log\det\bigl(\langle e_i, e_j\rangle_v\bigr),
\]
where $[A : B] := \mu_{\mathfrak{p}}(A)/\mu_{\mathfrak{p}}(B) \in \Q_{>0}$ is the
generalized lattice index for any additive Haar measure $\mu_{\mathfrak{p}}$ on
$L_{\mathfrak{p}} \otimes_{\Ocal_{K,\mathfrak{p}}} K_{\mathfrak{p}}$.

\begin{theorem}[Unified local $\varepsilon$-tolerance intersection and global height defect]
\label{thm:unified-tol-inter}
With the notation above:
\begin{enumerate}
\item At every finite prime $\mathfrak{p}$ and $\varepsilon \in (0, 1]$ with
$t = t_{\mathfrak{p}}(\varepsilon)$, there is a canonical isomorphism
\begin{equation*}
  (U_{\mathfrak{p}}' \cap_\varepsilon V_{\mathfrak{p}}') / \mathfrak{p}^t U_{\mathfrak{p}}'
  \;\xrightarrow{\;\sim\;}\;
  \Tor_1^{\Ocal_{K,\mathfrak{p}}}\bigl(Q_{\mathfrak{p}},\, \Ocal_{K,\mathfrak{p}}/\mathfrak{p}^t\bigr),
\end{equation*}
yielding $E_{\mathfrak{p}}(U, V; \varepsilon) = (\log N\mathfrak{p})\sum_{i=1}^k \min(t, e_i)$.
\item At every archimedean place $v \in M_K^\infty$ ($n_v \in \{1, 2\}$) and every
$\varepsilon > 0$,
\begin{equation*}
  E_v(U, V; \varepsilon) \;=\; n_v \sum_{i=1}^m \log(1/\sin\theta_{v,i}).
\end{equation*}
\item Summing over all places yields the global Arakelov height-defect identity for
arbitrary class group $\mathrm{Cl}(K)$:
\begin{equation}
\label{eq:global-adelic}
  h_K(\mathcal{U}) + h_K(\mathcal{V}) - h_K(\mathcal{U} \cap \mathcal{V}) - h_K(\sat{\mathcal{U} + \mathcal{V}})
  \;=\;
  \lim_{\varepsilon \searrow 0} \sum_{v \in M_K} E_v(U, V;\, \varepsilon)
  \;\ge\; 0,
\end{equation}
with equality if and only if $U + V$ is saturated at every finite prime and $U_v' \perp V_v'$ at
every archimedean place.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), writing $R = \Ocal_{K,\mathfrak{p}}$ with uniformizer $\pi$, $u \in U_{\mathfrak{p}}' \cap_\varepsilon V_{\mathfrak{p}}'$
if and only if $u - y = \pi^t w$ for some $y \in V_{\mathfrak{p}}'$, $w \in \sat{U_{\mathfrak{p}}' + V_{\mathfrak{p}}'}$.
Saturation of $V_{\mathfrak{p}}'$ makes $[w] \in Q_{\mathfrak{p}}[\pi^t] \cong \Tor_1^R(Q_{\mathfrak{p}}, R/\pi^t R)$
well-defined, surjective, with kernel $\mathfrak{p}^t U_{\mathfrak{p}}' = B_{U_{\mathfrak{p}}'}(\varepsilon)$,
giving volume ratio $|Q_{\mathfrak{p}}[\pi^t]| = (N\mathfrak{p})^{\sum \min(t, e_i)}$.

For~(ii), let $Q_U, Q_V$ be matrices whose columns form orthonormal bases of $U_v', V_v'$,
and let $Q_U^* Q_V = U_0 D V_0^*$ be a singular value decomposition (having diagonal
singular values $\cos\theta_{v,i}$). Passing to the rotated orthonormal bases
$\widetilde{Q}_U := Q_U U_0$ and $\widetilde{Q}_V := Q_V V_0$ gives
\begin{equation*}
  \dist_v(\widetilde{Q}_U a, V_v')^2
  \;=\;
  \sum_{i=1}^m \sin^2\theta_{v,i}\,|a_i|^2 \;+\; \sum_{i > m} |a_i|^2,
\end{equation*}
so $U_v' \cap_\varepsilon V_v'$ is an ellipsoid with volume ratio
$\prod_{i=1}^m (\sin\theta_{v,i})^{-n_v}$.

For~(iii), extending a $K$-basis of $\Lambda_{0,K} := \Lambda_0 \otimes_{\Ocal_K} K$ to $U_K$ and $V_K$,
multiplicativity of generalized lattice indices gives finite-prime contribution
$\operatorname{length}_{\Ocal_{K,\mathfrak{p}}}(Q_{\mathfrak{p}})\log N\mathfrak{p} = \log|Q_{\mathfrak{p}}|$,
while the Schur-complement Gram determinant gives $\prod_{i=1}^m \sin^{-2}\theta_{v,i}$
at each archimedean place; since $E_{\mathfrak{p}} = 0$ outside finitely many primes, the
sum stabilizes to \eqref{eq:global-adelic} as $\varepsilon \searrow 0$.
\end{proof}

\begin{example}[Ramified and inert primes over $K = \Q(\sqrt{2})$]
\label{ex:q-sqrt2}
In $\Ocal_K^2$ ($\Ocal_K = \Z[\sqrt{2}]$), taking $U = \Ocal_K(1,0)$ and
$V = \Ocal_K(1, 2 + \sqrt{2})$ (norm $2$, ramified prime $\mathfrak{p}_2 = (\sqrt{2})$)
gives $h_K(V) = \log 2 + \log(1/\sin\theta_{v_1}) + \log(1/\sin\theta_{v_2}) \approx 1.41660667$;
replacing $2 + \sqrt{2}$ by the inert prime $3$ gives $h_K(V) = \log 10 = \log 9 + 2\log(\sqrt{10}/3)$.
\end{example}

\subsection{The local correspondence-intersection bridge to Weil's explicit formula}
\label{subsec:local-weil-bridge}

Now apply the exact same tolerance volume ratio (writing $\eta \in (0, 1]$ for the
correspondence tolerance parameter to distinguish it from the bundle tolerance $\varepsilon$)
to multiplicative scaling correspondences
$\Gamma_\lambda := \{(x, \lambda x) : x \in K_v\} \subset K_v \times K_v$
($\lambda \in K_v^\times$) against the compact diagonal
$\Delta_{B_1^{K_v}} := \{(x, x) : x \in B_1^{K_v}\} \subset K_v \times K_v$ at any place
$v \in M_K$ (Figure~\ref{fig:mumford-correspondence}). Write $\|x\|_v := |x|_v^{n_v}$ for the normalized module, so measuring the
separation between $(x, x) \in \Delta_{B_1^{K_v}}$ and $(x, \lambda x) \in \Gamma_\lambda$
by $\|(1 - \lambda)x\|_v \le \eta$ yields the direct (non-logarithmic) volume ratio
counting local fixed-point density $\|1 - \lambda\|_v^{-1}$ regularized at the diagonal
$\lambda = 1$ (Figure~\ref{fig:weil-bridge}, right).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  thinink/.style={black!65, line width=0.5pt, line cap=round},
  font=\scriptsize
]
  \node[anchor=south west, inner sep=0] (img) at (0,0)
    {\includegraphics[width=0.80\textwidth]{fig_mumford_correspondence.png}};
  \begin{scope}[x={(img.south east)}, y={(img.north west)}]
    \node[font=\footnotesize\bfseries] at (0.31, 1.04)
      {Local product fibers $K_v \times K_v$ over $\Xcal_K^{\mathrm{cond}}$};
    \node[font=\footnotesize\bfseries] at (0.855, 1.04)
      {Finite $\mathfrak{p}$: ultrametric $\mathfrak{p}^t$-cells ($\Tor_1$)};

    \node[below, font=\tiny] at (0.132, 0.185) {$\mathfrak{p}_1$};
    \node[below, font=\tiny] at (0.210, 0.200) {$\mathfrak{p}_2$};
    \node[below, font=\tiny] at (0.287, 0.180) {$\mathfrak{p}_3$};
    \node[below, font=\tiny] at (0.364, 0.145) {$\mathfrak{p}_4$};
    \node[below, font=\tiny] at (0.506, 0.138) {$v \mid \infty$};
    \node[right, font=\scriptsize, fill=white, inner sep=1pt] at (0.585, 0.165) {$\Xcal_K^{\mathrm{cond}}$};

    \node[font=\scriptsize, fill=white, inner sep=1pt] at (0.100, 0.775) {$\Gamma_\lambda$};
    \draw[thinink] (0.125, 0.750) -- (0.195, 0.645);
    \node[font=\scriptsize, fill=white, inner sep=1pt] at (0.652, 0.790) {$\Delta_\eta$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.425, 0.295)
      {hatched $\Delta_\eta \cap \Gamma_\lambda$};
    \draw[thinink] (0.450, 0.325) -- (0.490, 0.465);

    \node[font=\footnotesize\bfseries] at (0.855, -0.05)
      {Archimedean $v \mid \infty$: $\eta$-ribbon in $B_1^{K_v} \times B_1^{K_v}$};
  \end{scope}
\end{tikzpicture}
\vspace{2pt}
\caption{Geometric picture of the local correspondence intersection across $\Xcal_K^{\mathrm{cond}}$.
Left: hovering over the base curve $\Xcal_K^{\mathrm{cond}}$ (finite primes $\mathfrak{p}_i$
and archimedean place $v \mid \infty$), the scaling graph $\Gamma_\lambda = \{(x, \lambda x)\}$
intersects the $\eta$-thickened diagonal ribbon $\Delta_\eta$ transversely in discrete
hatched patches at finite primes and grazes along $\Delta_\eta$ when $\lambda \to 1$ at
$v \mid \infty$. Right: zooming in at a finite prime resolves ultrametric $\mathfrak{p}^t$-cells
(counting $|\Tor_1|$), whereas zooming in at $v \mid \infty$ resolves the continuous $\eta$-ribbon
slice inside $B_1^{K_v} \times B_1^{K_v}$ whose normalized volume yields $I_v(\lambda; \eta)$
in \eqref{eq:local-kernel}.}
\label{fig:mumford-correspondence}
\end{figure}
For $\eta \in (0, 1]$, define the effective local tolerance
$\eta_v := (N\mathfrak{p})^{-t_{\mathfrak{p}}(\eta)}$ when $v = \mathfrak{p}$ is finite
(the largest local norm value $\le \eta$, so $\eta_{\mathfrak{p}} = \eta$ whenever
$\eta = (N\mathfrak{p})^{-t}$ with $t \in \Z_{\ge 0}$) and $\eta_v := \eta$ when
$v \mid \infty$, and set
\begin{equation}
\label{eq:local-kernel}
  I_v(\lambda; \eta)
  \;:=\;
  \frac{\mu_v\bigl(\{x \in B_1^{K_v} : \|(1 - \lambda) x\|_v \le \eta\}\bigr)}
       {\mu_v\bigl(\{x \in K_v : \|x\|_v \le \eta\}\bigr)}.
\end{equation}
Equip $K_v^\times$ with the canonical multiplicative Haar measure $d^\times \lambda$
uniquely normalized so that pushing forward along $\lambda \mapsto \|\lambda\|_v$
reproduces the standard logarithmic Haar measure $\frac{dt}{t}$ on $\R_{>0}$ (unit mass
per unit logarithmic length): explicitly, $\mu^\times(\Ocal_{K,\mathfrak{p}}^\times) = \log N\mathfrak{p}$
at finite $\mathfrak{p}$ (matching the shell spacing $\log N\mathfrak{p}$),
$d^\times\lambda = \frac{1}{2}\frac{d\lambda}{|\lambda|}$ at real places,
and $d^\times\lambda = \frac{1}{2\pi}\,d\theta\,\frac{dt}{t}$ ($t = |\lambda|_\C^2$) at
complex places. Evaluating $h \in C_c^\infty(\R_{>0})$ at $\|\lambda\|_v^{-1}$ to match
$(L_\lambda g)(x) = g(\lambda^{-1}x)$ under Mellin duality, define the linear functional
$\mathcal{I}_v(-; \eta) \colon C_c^\infty(\R_{>0}) \to \C$ by
$\mathcal{I}_v(h; \eta) := \int_{K_v^\times} I_v(\lambda; \eta)\,h(\|\lambda\|_v^{-1})\,d^\times\lambda$,
and define the finite diagonal renormalization constants $c_{\mathfrak{p}} := \log N\mathfrak{p}$,
$c_{\R} := 1 - \gamma - \log(2\pi)$, and $c_{\C} := 1 - 2\gamma - 2\log(2\pi)$ (where
$\gamma$ is Euler's constant, collecting the unit $\eta$-cap mass together with the
constant terms of $W_v$). Recall the local Weil distributions
$W_v \colon C_c^\infty(\R_{>0}) \to \C$ \cite{Weil1952,Connes1999}:
\begin{align*}
  W_{\mathfrak{p}}(h) &\;=\; \sum_{m \ge 1} (\log N\mathfrak{p})
    \bigl(h(N\mathfrak{p}^m) + N\mathfrak{p}^{-m}h(N\mathfrak{p}^{-m})\bigr), \\
  W_{\R}(h) &\;=\; (\log\pi + \gamma)\,h(1)
    + \int_0^\infty \frac{h(e^x) + e^{-x} h(e^{-x}) - 2e^{-2x}h(1)}{1 - e^{-2x}}\,dx, \\
  W_{\C}(h) &\;=\; \bigl(2\log(2\pi) + 2\gamma\bigr)\,h(1)
    + \int_0^\infty \frac{h(e^x) + e^{-x} h(e^{-x}) - 2e^{-x}h(1)}{1 - e^{-x}}\,dx.
\end{align*}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\scriptsize]
  \node[anchor=south west, inner sep=0] (img) at (0,0)
    {\includegraphics[width=0.72\textwidth]{fig4_weil_bridge.png}};
  \begin{scope}[x={(img.south east)}, y={(img.north west)}]
    \node[font=\footnotesize\bfseries] at (0.26, 1.05)
      {Unified bundle tolerance intersection};
    \node[font=\footnotesize\bfseries] at (0.76, 1.05)
      {Local Weil correspondence bridge};

    \node[font=\tiny, fill=white, inner sep=1pt] at (0.26, 0.49)
      {finite $\mathfrak{p}$: $(U_{\mathfrak{p}}' \cap_\varepsilon V_{\mathfrak{p}}')/\mathfrak{p}^t U_{\mathfrak{p}}' \cong \Tor_1$};

    \node[font=\tiny, fill=white, inner sep=1pt] at (0.015, 0.34) {$U_v'$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.44, 0.34) {$V_v'$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.26, -0.02)
      {archimedean $v$: $E_v = n_v \sum \log(1/\sin\theta_{v,i})$};

    \node[font=\tiny, fill=white, inner sep=1pt] at (0.87, 0.96) {$\Delta_{B_1^{K_v}}$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.70, 0.96) {$\Gamma_\lambda$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.86, 0.56) {$B_1^{K_v} \times B_1^{K_v}$};

    \node[font=\tiny, fill=white, inner sep=1pt] at (0.88, 0.34) {cap $1/\eta_v$};
    \node[font=\tiny, fill=white, inner sep=1pt] at (0.75, -0.02)
      {$I_v(\lambda; \eta) = \min\!\bigl(\tfrac{1}{\eta_v}, \tfrac{1}{\|1-\lambda\|_v}\bigr) \;\longmapsto\; W_v(h)$};
  \end{scope}
\end{tikzpicture}
\caption{Left: one local $\varepsilon$-tolerance intersection formula $E_v(U,V;\varepsilon)$
(Theorem~\ref{thm:unified-tol-inter}), collapsing ultrametrically to $\Tor_1$ at finite
primes (top) and forming the Jordan-angle ellipsoid at archimedean places (bottom). Right:
the same volume ratio applied to $\Delta_{B_1^{K_v}} \cap_\eta \Gamma_\lambda$ produces
the capped kernel $I_v(\lambda;\eta) = \min(1/\eta_v, 1/\|1-\lambda\|_v)$, recovering
every local Weil distribution $W_v(h)$ (Theorem~\ref{thm:local-correspondence-weil}).}
\label{fig:weil-bridge}
\end{figure}

\begin{theorem}[Unified local correspondence-intersection formula across all places]
\label{thm:local-correspondence-weil}
Let $K$ be a number field and let $v \in M_K$ be any place.
\begin{enumerate}
\item For every $\lambda \in K_v^\times$ and every $\eta \in (0, 1]$,
$I_v(\lambda; \eta) = \min\bigl(\frac{1}{\eta_v}, \frac{1}{\|1 - \lambda\|_v}\bigr)$
(which equals $\min\bigl(\frac{1}{\eta}, \frac{1}{\|1 - \lambda\|_v}\bigr)$ at all
archimedean places and at every finite prime whenever $\eta = (N\mathfrak{p})^{-t}$).
At a finite prime $\mathfrak{p}$ of norm $q = N\mathfrak{p}$ with
$t = t_{\mathfrak{p}}(\eta) \ge 0$ and normalized $\mathfrak{p}$-adic valuation
$\ord_{\mathfrak{p}}$, $I_{\mathfrak{p}}(\lambda; \eta)$ coincides on
$\Ocal_{K,\mathfrak{p}}^\times$ with
\begin{equation*}
  q^{\min(t,\, \ord_{\mathfrak{p}}(1-\lambda))}
  \;=\;
  \bigl|\Tor_1^{\Ocal_{K,\mathfrak{p}}}\bigl(\Ocal_{K,\mathfrak{p}}/(1-\lambda),\, \Ocal_{K,\mathfrak{p}}/\mathfrak{p}^t\bigr)\bigr|.
\end{equation*}
\item For every test function $h \in C_c^\infty(\R_{>0})$, as $\eta \searrow 0$,
\begin{equation}
\label{eq:local-weil-match}
  \mathcal{I}_v(h; \eta)
  \;=\;
  \bigl(\log(1/\eta_v) + c_v\bigr)\,h(1) \;+\; W_v(h) \;+\; o(1),
\end{equation}
with zero $o(1)$ error at every finite prime $\mathfrak{p}$ and every $\eta \in (0, 1]$.
\item For every test function $g \in \mathcal{T}_L$ and $S \supseteq \{\mathfrak{p} : N\mathfrak{p} \le e^L\}$,
\begin{equation}
\label{eq:qsl-from-local}
\begin{aligned}
  Q_{S,L}(g)
  &\;=\;
  \Mellin(g * Jg)(0) + \Mellin(g * Jg)(1) + (\log|d_K|)(g * Jg)(1) \\
  &\qquad - \sum_{v \in S \cup M_K^\infty} \lim_{\eta \searrow 0}
    \Bigl(\mathcal{I}_v(g * Jg; \eta) - \bigl(\log(1/\eta_v) + c_v\bigr)(g * Jg)(1)\Bigr).
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(i) follows directly from $\mu_v(\{x \in K_v : \|x\|_v \le \eta\}) = \eta_v\,\mu_v(B_1^{K_v})$
(at finite $\mathfrak{p}$, $\{x : \|x\|_{\mathfrak{p}} \le \eta\} = \mathfrak{p}^t$ has
measure $q^{-t}\mu_{\mathfrak{p}}(\Ocal_{K,\mathfrak{p}})$ with $t = t_{\mathfrak{p}}(\eta)$)
and Theorem~\ref{thm:unified-tol-inter}(i).

For~(ii) at a finite prime $\mathfrak{p}$ ($q = N\mathfrak{p}$, $t = t_{\mathfrak{p}}(\eta) \ge 0$),
shells $\|\lambda\|_{\mathfrak{p}} = q^{\mp m}$ ($m \ge 1$) have $I_{\mathfrak{p}} = 1$
and $q^{-m}$ respectively, summing to $W_{\mathfrak{p}}(h)$. On $\Ocal_{K,\mathfrak{p}}^\times$,
if $t = 0$ then $I_{\mathfrak{p}} \equiv 1$ gives $(\log q)\,h(1) = (\log(1/\eta_{\mathfrak{p}}) + c_{\mathfrak{p}})\,h(1)$;
for $t \ge 1$, partitioning by $k = \ord_{\mathfrak{p}}(1-\lambda)$ gives measure
$\frac{q-2}{q-1}\log q$ at $k = 0$ (integrand $1$), $q^{-k}\log q$ for $1 \le k \le t-1$
(integrand $q^k$), and $\frac{\log q}{(q-1)q^{t-1}}$ for $k \ge t$ (integrand $q^t$),
summing identically to $(\frac{q-2}{q-1} + (t - 1) + \frac{q}{q-1})(\log q)\,h(1) = (\log(1/\eta_{\mathfrak{p}}) + \log q)\,h(1)$.

At a real place, averaging over $\mu_2$ gives
$\mathcal{I}_{\R}(h; \eta) = \frac{1}{2}\int_0^\infty (\min(\frac{1}{\eta}, \frac{1}{|1-t|}) + \frac{1}{1+t})h(t^{-1})\frac{dt}{t}$.
On $[1-\eta, 1+\eta]$, the $\frac{1}{\eta}$ cap term contributes $h(1) + O(\eta^2)$
(while the $\frac{1}{1+t}$ term contributes $O(\eta)$), and the outer
region integrates via $t = e^{\pm x}$ and $\int_\eta^\infty \frac{2e^{-2x}}{1-e^{-2x}}\,dx = \log(1/\eta) - \log 2 + O(\eta)$
to $W_{\R}(h) + (\log(1/\eta) - \log 2 - \log\pi - \gamma)h(1) + O(\eta)$.

At a complex place ($\lambda = \rho e^{i\theta}$, $t = \rho^2$), Parseval's identity gives
$\frac{1}{2\pi}\int_0^{2\pi} |1 - \rho e^{i\theta}|^{-2}\,d\theta = \frac{1}{|1-\rho^2|}$ for
$|1 - \rho| \ge \sqrt{\eta}$, whose outer integral gives
$W_{\C}(h) + (\log(1/\eta) - 2\log 2 - 2\log(2\pi) - 2\gamma)h(1) + O(\sqrt{\eta})$. On
the inner annulus $|1 - \rho| < \sqrt{\eta}$ ($\rho = 1 + x\sqrt{\eta}$, $x \in (-1, 1)$), the
cap angle is $\theta_0 = \sqrt{\eta}\sqrt{1-x^2} + O(\eta)$; the capped arc contributes
$\frac{2}{\pi}\int_{-1}^1 \sqrt{1-x^2}\,dx = 1$ and the complementary arc contributes
$\frac{4}{\pi}\int_0^1 \frac{\arcsin x}{x}\,dx = 2\log 2$ (times $h(1)$), cancelling
$-2\log 2$ identically and leaving $c_{\C} = 1 - 2\gamma - 2\log(2\pi)$. Part~(iii)
follows from Proposition~\ref{prop:explicit-f0}(iii).
\end{proof}

\begin{example}[Numerical verification of the explicit formula~\eqref{eq:qsl-from-local} against the zeros of $\zeta(s)$]
\label{ex:global-explicit}
As an explicit check of Theorem~\ref{thm:local-correspondence-weil}(iii) over $K = \Q$, we
evaluate both sides of the global explicit formula \eqref{eq:qsl-from-local} on a single
compactly supported probe function $h$ (a ``test function'' in the sense of distributions:
we pair $h$ against our local tolerance-intersection integrals on the geometric side and
compare the result with the spectral sum $\sum_\rho \Mellin(h)(\rho)$ over the known
nontrivial zeros of $\zeta(s)$). Choose the $C_c^3(\R_{>0})$ bump function
$h(e^u) := u^2(1 - (u/L)^2)^4$ supported on $|u| \le L$ with the convenient cutoff
$L := \log 30$:
\begin{enumerate}
\item the compact support $\supp(h) \subseteq [1/30, 30]$ truncates the finite-prime sum
exactly to prime powers $p^m < 30$ (primes $p \le 29$);
\item the factor $u^2$ forces $h(1) = h'(1) = 0$, killing every diagonal counterterm
$(\log(1/\eta_v) + c_v)h(1)$ identically so that the raw tolerance integrals
$\mathcal{I}_v(h; \eta)$ can be summed directly at a small finite scale $\eta > 0$; and
\item vanishing to fourth order at $u = \pm L$ gives $h \in C_c^3(\R_{>0})$ (sufficient for
Weil's explicit formula), ensuring $\Mellin(h)(\frac{1}{2} + it) = O(|t|^{-5})$ so that the
spectral sum converges rapidly.
\end{enumerate}
At the finite tolerance scale $\eta = 10^{-5}$, the geometric side evaluates to
$\Mellin(h)(0) + \Mellin(h)(1) = 11.15947167$,
$\sum_{p \le 29} \mathcal{I}_p(h; \eta) = 9.10000978$, and
$\mathcal{I}_{\R}(h; \eta) = 2.06010692$; these three terms cancel to four leading digits,
leaving $-0.0006450320$. On the spectral side, summing
$\Mellin(h)(\rho) + \Mellin(h)(1 - \rho)$ over the first $20$ conjugate pairs of nontrivial
zeros of $\zeta(s)$ yields $-0.0006450511$, agreeing with the finite-$\eta$ tolerance
calculation to $1.9 \times 10^{-8}$ (the combined residual of keeping $\eta = 10^{-5} > 0$
and truncating the spectral tail above the $20$th zero; Figure~\ref{fig:weil-probe-pairing}).
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  thinink/.style={black!65, line width=0.5pt, line cap=round},
  font=\scriptsize
]
  \node[anchor=south west, inner sep=0] (img) at (0,0)
    {\includegraphics[width=0.90\textwidth]{fig_weil_probe_pairing.png}};
  \begin{scope}[x={(img.south east)}, y={(img.north west)}]
    \node[font=\footnotesize\bfseries] at (0.235, 1.15)
      {Geometric side: $h(e^u) = u^2(1 - (u/L)^2)^4$};
    \node[font=\footnotesize\bfseries] at (0.760, 1.15)
      {Spectral side: $\operatorname{Re}\Mellin(h)(\tfrac{1}{2} + it)$};

    \node[below, font=\tiny] at (0.040, 0.115) {$-\log 30$};
    \node[below, font=\tiny] at (0.235, 0.115) {$0$};
    \node[below, font=\tiny] at (0.428, 0.115) {$\log 30$};
    \node[right, font=\tiny] at (0.460, 0.132) {$u$};

    \node[align=center, font=\tiny, fill=white, inner sep=1pt] at (0.235, 0.99)
      {$u^2$ pinch: $h(1)=h'(1)=0$\\[-1pt]kills $\eta$-diagonal terms};
    \node[align=center, font=\tiny] at (0.036, 0.69)
      {flat $C_c^3$ cutoff\\[-1pt]($p \ge 31$: zero)};
    \draw[thinink] (0.038, 0.56) -- (0.046, 0.17);
    \node[align=left, font=\tiny] at (0.432, 0.69)
      {prime powers\\[-1pt]$p^m < 30$};
    \draw[thinink] (0.394, 0.60) -- (0.368, 0.49);

    \node[left, font=\tiny] at (0.533, 0.895) {$3.96$};
    \node[left, font=\tiny] at (0.533, 0.395) {$0$};
    \node[right, font=\tiny] at (0.988, 0.395) {$t$};
    \node[font=\tiny] at (0.630, 0.24) {$O(|t|^{-5})$ decay};

    \node[below, font=\tiny] at (0.716, 0.365) {$\gamma_1$};
    \node[below, font=\tiny] at (0.801, 0.365) {$\gamma_2$};
    \node[below, font=\tiny] at (0.850, 0.365) {$\gamma_3$};
    \node[below, font=\tiny] at (0.917, 0.365) {$\gamma_4$};

    \node[anchor=south east, font=\tiny] at (0.972, 0.98)
      {tail $\times 5000$ ($t \in [12, 35]$)};
    \node[below, font=\tiny] at (0.722, 0.640) {$\gamma_1$};
    \node[above, font=\tiny] at (0.801, 0.775) {$\gamma_2$};
    \node[below, font=\tiny] at (0.850, 0.722) {$\gamma_3$};
    \node[above, font=\tiny] at (0.914, 0.775) {$\gamma_4$};
  \end{scope}
\end{tikzpicture}
\caption{Visual anatomy of the explicit-formula check in Example~\ref{ex:global-explicit}.
Left: the $C_c^3(\R_{>0})$ probe function $h(e^u) = u^2(1 - (u/L)^2)^4$ on $[-L, L]$
($L = \log 30$); the $u^2$ pinch at $u = 0$ annihilates all $\eta$-diagonal counterterms,
while the flat boundary cutoff restricts the finite-prime stems to prime powers $p^m < 30$.
Right: its Mellin transform $\operatorname{Re}\Mellin(h)(\frac{1}{2} + it)$ plunges from
$3.96$ at $t = 0$ into an $O(|t|^{-5})$ tail well before the first zeta zero
$\gamma_1 \approx 14.135$; the $\times 5000$ inset resolves the exact signed contributions at
$\gamma_1, \gamma_2, \gamma_3, \gamma_4$, showing why the first $20$ zero pairs capture the
infinite spectral sum to $1.9 \times 10^{-8}$.}
\label{fig:weil-probe-pairing}
\end{figure}

\section{The Global Positivity Programme: Weil Positivity, Hodge Index, and Open Obstructions}
\label{sec:positivity-programme}

\emph{Logical independence.} Sections~\ref{sec:intro}--\ref{sec:unified-inter} are entirely
self-contained and logically independent of the present section; none of the geometric,
cohomological, or local Weil results established earlier depend on any construction,
operator, or conjecture below. We include Section~\ref{sec:positivity-programme} as an
independent consistency test of the geometry developed in
Sections~\ref{sec:cond-epa}--\ref{sec:unified-inter}---checking how far the local
correspondence bridge of Theorem~\ref{thm:local-correspondence-weil} extends toward Weil's
global positivity criterion and isolating precisely what remains open---so readers focused on
the foundations of $\Xcal_K^{\mathrm{cond}}$ may skip or skim this section without affecting
Sections~\ref{sec:intro}--\ref{sec:unified-inter}.

Specifically, Section~\ref{subsec:weil-comparison} matches \eqref{eq:qsl-from-local} term by
term with Weil's curve proof and formulates the arithmetic Hodge index conjecture
(Conjecture~\ref{conj:hodge-index}). Section~\ref{subsec:cyclic-fejer} builds condensed
cyclic homology at the archimedean boundary and replaces the box kernel with a trace-class
Fej\'er operator. Section~\ref{subsec:weil-kunneth-dirichlet} assembles three-term
condensed Weil cohomology, recovers every local Euler factor via Deninger's regularized
determinant, and proves a nonlocal adelic Dirichlet-energy decomposition with
unconditional positivity up to $L \le \log 2$. Section~\ref{subsec:toeplitz-hodge-geodesic}
recasts Toeplitz Weil positivity via boundary Hodge angles and a hyperbolic
Krein--de~Branges geodesic, and Section~\ref{subsec:three-routes} analyzes self-product
collapse over $\F_1$ alongside three concrete routes to global positivity.

\subsection{Term-by-term comparison with Weil's curve proof}
\label{subsec:weil-comparison}

In Weil's proof of the Riemann Hypothesis for a smooth projective curve $C/\F_q$
\cite{Weil1948}, every correspondence $D \subset C \times_{\F_q} C$ has two fiber degrees
$d_1, d_2$ over the two projections, and the Castelnuovo--Severi (Hodge index) inequality
reads $2 d_1 d_2 - D \cdot D \ge 0$ (equivalently, $D \cdot D \le 0$ whenever
$d_1 = d_2 = 0$). In our setting, for a test function $g \in C_c^\infty(\R_{>0})$, write
$D_g := \int_{\R_{>0}} g(\lambda)\,\Gamma_\lambda\,d^\times\lambda$ for the formal
scaling correspondence (whose cohomological action is constructed in
Theorem~\ref{thm:weil-kunneth-det}), with fiber degrees
\[
  \deg_1(g) \;:=\; \Mellin(g)(0) \;=\; \int_0^\infty g(t)\,\frac{dt}{t},
  \qquad
  \deg_2(g) \;:=\; \Mellin(g)(1) \;=\; \int_0^\infty g(t)\,t\,\frac{dt}{t}.
\]
Because the involution $J$ satisfies $\Mellin(Jg)(s) = \overline{\Mellin(g)(1 - \bar{s})}$,
the boundary pole term in \eqref{eq:qsl-from-local} matches Weil's fiber-degree term
$2 d_1 d_2$ identically:
\begin{equation}
\label{eq:weil-2d1d2}
\begin{aligned}
  \Mellin(g * Jg)(0) + \Mellin(g * Jg)(1)
  &\;=\; \Mellin(g)(0)\,\overline{\Mellin(g)(1)}
       + \Mellin(g)(1)\,\overline{\Mellin(g)(0)} \\
  &\;=\; 2\operatorname{Re}\bigl(\deg_1(g)\,\overline{\deg_2(g)}\bigr).
\end{aligned}
\end{equation}
Setting the renormalized tolerance self-intersection number of $D_g$ to
\begin{equation}
\label{eq:tol-self-inter}
  (D_g \cdot D_g)_{\mathrm{tol}}
  \;:=\;
  -(\log|d_K|)(g * Jg)(1)
  + \sum_{v \in M_K} \lim_{\eta \searrow 0}
    \Bigl(\mathcal{I}_v(g * Jg; \eta) - \bigl(\log(1/\eta_v) + c_v\bigr)(g * Jg)(1)\Bigr),
\end{equation}
so that equation \eqref{eq:qsl-from-local} reads
\begin{equation}
\label{eq:weil-hodge-shape}
  \langle g, g \rangle_{\mathrm{Weil}}
  \;=\;
  2\operatorname{Re}\bigl(\deg_1(g)\,\overline{\deg_2(g)}\bigr)
  \;-\;
  (D_g \cdot D_g)_{\mathrm{tol}}.
\end{equation}
Define the primitive bidegree-zero subspace
$\mathcal{P}_K^0 := \{g \in C_c^\infty(\R_{>0}) : \deg_1(g) = \deg_2(g) = 0\}$, so that
the radial $\mathfrak{sl}_2(\R)$-Casimir operator $C_{\mathrm{Cas}} = \Theta(\Theta - 1)$
of Section~\ref{subsec:explicit-and-table} defines a map
$C_{\mathrm{Cas}} \colon C_c^\infty(\R_{>0}) \to \mathcal{P}_K^0$ commuting with $J$; for $L > 0$ write
$\mathcal{P}_{\Q}^0([-L/2, L/2]) := \{\phi \in C_c^\infty([-L/2, L/2]) : \int_{-L/2}^{L/2} \phi(u)e^{\pm u/2}\,du = 0\}$
for the corresponding logarithmic-coordinate space under $g(e^u) = e^{-u/2}\phi(u)$.
Positivity on the codimension-$2$ subspace $\mathcal{P}_K^0$ remains equivalent to
positivity on all of $C_c^\infty(\R_{>0})$ and hence to the Riemann Hypothesis for
$\zeta_K(s)$ \cite{Bombieri2000} (since $C_{\mathrm{Cas}} = \Theta(\Theta - 1)$ maps
$C_c^\infty(\R_{>0})$ into $\mathcal{P}_K^0$ while multiplying Mellin transforms by
$s(s-1)$, which is nonvanishing on all nontrivial zeros of $\zeta_K(s)$). By Theorems~\ref{thm:cond-scaling}(iii) and~\ref{thm:local-correspondence-weil},
the Riemann Hypothesis for $\zeta_K(s)$ is unconditionally equivalent to the following
Castelnuovo--Severi / Hodge index inequality (cf.\ \cite{Weil1948,Faltings1984,Hriljac1985}).

\begin{conjecture}[Arithmetic Hodge Index on $\Xcal_K^{\mathrm{cond}}$]
\label{conj:hodge-index}
For every nonzero $g \in C_c^\infty(\R_{>0})$,
$(D_g \cdot D_g)_{\mathrm{tol}} < 2\operatorname{Re}(\deg_1(g)\,\overline{\deg_2(g)})$;
equivalently, $(D_g \cdot D_g)_{\mathrm{tol}} < 0$ for every nonzero $g \in \mathcal{P}_K^0$.
\end{conjecture}

\subsection{Condensed cyclic homology, the \texorpdfstring{$S^1$}{S1}-Tate action, and the Fej\'er--Dirichlet bridge}
\label{subsec:cyclic-fejer}

Two concrete constructions connect the boundary transitions of
Theorem~\ref{thm:unit-sphere-frob} and the local Weil bridge of
Theorem~\ref{thm:local-correspondence-weil} to cyclic cohomology and positive-semidefinite
correspondence operators (Figure~\ref{fig:boundary-cyclic-fejer}).

For a commutative monoid $M$, write $B^{\mathrm{cyc}}(M) \in \sSet$ for its cyclic bar
construction, whose $k$-simplices are $(m_0, \dots, m_k) \in M^{k+1}$ with adjacent
multiplication faces $d_i$ ($0 \le i < k$), cyclic wrap face
$d_k(m_0, \dots, m_k) = (m_k m_0, m_1, \dots, m_{k-1})$, and unit-insertion degeneracies
$s_j$ ($0 \le j \le k$, inserting $1$ multiplicatively or $0$ additively)
\cite{Loday1998,HesselholtMadsen1997};
it splits into connected components $B^{\mathrm{cyc}}(M)_u$ indexed by the total product
(or sum) $u \in M$, and carries Connes's degree-$1$ cyclic operator
$B \colon H_n(B^{\mathrm{cyc}}(M)_u; \Z) \to H_{n+1}(B^{\mathrm{cyc}}(M)_u; \Z)$
\cite{Connes1985,Loday1998} sending a $0$-cycle
$(u)$ to the $1$-cycle $(0, u)$. On the multiplicative archimedean monoid
$(0, 1] \cong (\R_{\ge 0}, +)$ (via $x = e^{-u}$), the simplex spaces
$\Delta^k_u := \{(u_0, \dots, u_k) \in \R_{\ge 0}^{k+1} : \sum u_i = u\}$ are contractible
in the Euclidean topology, just as every level $B_1^{\R,+}\bra n = \{x \in \R_{\ge 0}^n : \sum x_i \le 1\}$
is a contractible Euclidean $n$-simplex (so its singular complex collapses to $0$ in $\Spa$).
Passing to simplicial condensed sets in $\Cond(\Spc)$ (and $\Cond(\Spa)$ for $\Gamma$-objects)
avoids this collapse completely. Write $\N_0 := \Z_{\ge 0}$, and
for $m \ge 1$ denote by $S^1_m$ the circle equipped with the $m$-fold $S^1$-action.

\begin{theorem}[Condensed cyclic bar homology and Connes's $B$-operator on $h_r\Ocal_{\A_K}$]
\label{thm:condensed-cyclic-thh}
Let $K$ be a number field.
\begin{enumerate}
\item \emph{Condensed archimedean cyclic fibers in $\Cond(\Spc)$:} Viewed as a commutative
monoid in $\Cond(\Set)$, the additive monoid $\R_{\ge 0}^{\mathrm{cond}}$ has
levelwise cyclic bar construction
$B^{\mathrm{cyc}}_{\Cond}(\R_{\ge 0}^{\mathrm{cond}}) \in \Fun(\Delta^{\mathrm{op}}, \Cond(\Set))$
whose constant-$u$ component ($u > 0$) has degree-$1$ condensed homology
$H_1(B^{\mathrm{cyc}}_{\Cond}(\R_{\ge 0}^{\mathrm{cond}})_u; \Z) \cong \R^{\mathrm{cond}}$
in $\Cond(\Ab)$. On the underlying discrete object (stalk at $* \in \ProFin$),
\begin{equation*}
  B^{\mathrm{cyc}}(\R_{\ge 0}^{\mathrm{disc}})
  \;\simeq\;
  \{0\} \;\sqcup\; \coprod_{u > 0} B^{\mathrm{cyc}}(\R_{\ge 0}^{\mathrm{disc}})_u,
  \qquad
  B^{\mathrm{cyc}}(\R_{\ge 0}^{\mathrm{disc}})_u \;\simeq\; K(\R^{\mathrm{disc}}, 1),
\end{equation*}
with integral homology $H_*(B^{\mathrm{cyc}}(\R_{\ge 0}^{\mathrm{disc}})_u; \Z) \cong \Lambda^*_{\Z}(\R^{\mathrm{disc}})$
(and $H_*(B^{\mathrm{cyc}}(\Q_{\ge 0})_u; \Z) \cong \Lambda^*_{\Z}(\Q)$, concentrated in
degrees $0$ and $1$).
\item \emph{Connes's $B$-operator across finite and archimedean places:}
For the finite-prime uniformizer monoid $\N_0$, $B^{\mathrm{cyc}}(\N_0)_m \simeq S^1_m$
($m \ge 1$), and Connes's operator $B \colon H_0 \to H_1$ sends
$[(m)] \mapsto [(0, m)] = m \cdot [(m - 1, 1)]$ with integral cokernel $\Z/m\Z$.
For $\R_{\ge 0}^{\mathrm{cond}}$ and every constant $u > 0$,
$B \colon H_0 \to H_1$ sends $1 \in \Z^{\mathrm{cond}} \mapsto u \in \R^{\mathrm{cond}}$,
yielding the genuine condensed topological circle cokernel in $\Cond(\Ab)$:
\begin{equation}
\label{eq:arch-cyclic-circle}
  \coker_{\Cond(\Ab)}\!\Bigl(B \colon H_0\bigl(B^{\mathrm{cyc}}_{\Cond}(\R_{\ge 0}^{\mathrm{cond}})_u;\, \Z\bigr)
    \longrightarrow H_1\bigl(B^{\mathrm{cyc}}_{\Cond}(\R_{\ge 0}^{\mathrm{cond}})_u;\, \Z\bigr)\Bigr)
  \;\cong\;
  (\R / u\Z)^{\mathrm{cond}} \;=:\; \T_u.
\end{equation}
On the underlying discrete stalk at $*$,
$B \colon \Lambda^n_{\Z}(\R^{\mathrm{disc}}) \to \Lambda^{n+1}_{\Z}(\R^{\mathrm{disc}})$
acts by exterior multiplication $u \wedge (-)$, which is rationally acyclic for all $u > 0$.
The Frobenius power map $\phi_\alpha$ ($u \mapsto \alpha u$) induces the canonical
dilation $\T_u \xrightarrow{\times\alpha} \T_{\alpha u}$.
\item \emph{Discrete stabilization of local factors:} On underlying discrete objects in
$\Spa$, each finite-prime factor satisfies
$\Sigma^\infty_{\Spa}(h\Ocal_{K,\mathfrak{p}}^{\mathrm{disc}}) \simeq H\Ocal_{K,\mathfrak{p}}^{\mathrm{disc}}$,
and at every archimedean place $v \mid \infty$ with $0 < r < 1$,
$\Sigma^\infty_{\Spa}((h_r B_1^{K_v})^{\mathrm{disc}})$ splits off the free sphere-spectrum
summand $\Sigma^\infty_+(S(K_v)^{\mathrm{disc}})$.
\end{enumerate}
\end{theorem}

\begin{proof}
For the condensed $H_1$ computation in~(i) and~(ii), fix $S \in \ProFin$ and constant
$u > 0$, and write $M_S := \mathrm{Cont}(S, \R_{\ge 0})$. Every $1$-simplex $(a, b) \in M_S^2$
with $a + b = u$ is a $1$-cycle since $\partial(a, b) = (a + b) - (b + a) = 0$. The map
$\Psi(a, b) := b \in \mathrm{Cont}(S, \R)$ annihilates every $2$-boundary
$\partial(a, b, c) = (a+b, c) - (a, b+c) + (c+a, b) \mapsto c - (b+c) + b = 0$, descending
to $\Psi \colon H_1(B^{\mathrm{cyc}}(M_S)_u; \Z) \to \mathrm{Cont}(S, \R)$. Whenever $f_1, f_2 \in M_S$ satisfy $f_1 + f_2 \le u$, the $2$-simplex
$(u - f_1 - f_2, f_1, f_2)$ gives
$[(u - f_1 - f_2, f_1 + f_2)] = [(u - f_1, f_1)] + [(u - f_2, f_2)]$.
For arbitrary $g \in \mathrm{Cont}(S, \R)$, compactness of $S$ yields $N \ge 1$ with
$|g| \le Nu/2$; splitting $g = N g_+ - N g_-$ ($g_\pm \in \mathrm{Cont}(S, [0, u/2])$)
yields a well-defined inverse homomorphism
$\Phi(g) := N[(u - g_+, g_+)] - N[(u - g_-, g_-)]$, proving
$H_1(B^{\mathrm{cyc}}(M_S)_u; \Z) \cong \mathrm{Cont}(S, \R)$ functorially in $S$.
Likewise, the constant-$u$ component of $B^{\mathrm{cyc}}(M_S)_u$ has a single
$0$-simplex $(u)$ (giving the constant presheaf $\Z$ on nonempty $S \in \ProFin$, hence
$H_0 \cong \Z^{\mathrm{cond}}$ after sheafification), and the functorial isomorphism
$H_1(B^{\mathrm{cyc}}(M_S)_u; \Z) \cong \mathrm{Cont}(S, \R)$ is already a sheaf on
$\ProFin$, so sheafification leaves $H_1$ unchanged. Since
$B([(u)]) = [(0, u)]$ maps to $u \in \mathrm{Cont}(S, \R)$ and the covering map
$\R \twoheadrightarrow \R/u\Z = \T_u$ admits continuous local sections, the sheaf cokernel
in $\Cond(\Ab)$ yields \eqref{eq:arch-cyclic-circle}.

For the higher homology of the underlying discrete stalk, in the normalized cyclic bar
chain complex of $\N_0$
at total sum $m \ge 1$, every $1$-simplex $(m - s, s)$ ($1 \le s \le m$) is a cycle, and
the $2$-simplex $(m - s, s - 1, 1)$ ($2 \le s \le m$) has boundary
$\partial(m - s, s - 1, 1) = (m - 1, 1) - (m - s, s) + (m - s + 1, s - 1)$, giving
$[(m - s, s)] = s \cdot [(m - 1, 1)]$ and $B([(m)]) = [(0, m)] = m \cdot [(m - 1, 1)]$ in
$H_1(B^{\mathrm{cyc}}(\N_0)_m; \Z) \cong \Z$. For a free monoid $\N_0^k$, strong symmetric
monoidality of $B^{\mathrm{cyc}}$ gives
$B^{\mathrm{cyc}}(\N_0^k)_{(m_1, \dots, m_k)} \simeq \prod_{j=1}^k S^1_{m_j} \simeq K(\Z^k, 1)$
whenever $(m_1, \dots, m_k)$ lies in the strict interior ($m_j \ge 1$ for all $j$), with
$H_* \cong \Lambda^*_{\Z}(\Z^k)$ and $B = (m_1, \dots, m_k) \wedge (-)$ \cite[Theorem~4.3.8]{Loday1998}.
Because every finitely generated submonoid of $\R_{\ge 0}^{\mathrm{disc}}$ containing $u > 0$
lies inside a free cone $\sum_{j=1}^k \N_0 a_j$ ($\Q$-linearly independent $a_j > 0$, after
enclosing the finite set of generators in a rational simplicial cone and clearing denominators)
containing $u$ in its strict interior, passing to the cofinal filtered colimit over such
free cones yields $B^{\mathrm{cyc}}(\R_{\ge 0}^{\mathrm{disc}})_u \simeq K(\R^{\mathrm{disc}}, 1)$,
$H_*(B^{\mathrm{cyc}}(\R_{\ge 0}^{\mathrm{disc}})_u; \Z) \cong \Lambda^*_{\Z}(\R^{\mathrm{disc}})$,
and $B = u \wedge (-)$; over $\Q$, any linear functional $\ell \colon \R \to \Q$ with
$\ell(u) = 1$ gives a contracting homotopy $\iota_\ell$ for $u \wedge (-)$, while for
$\Q_{\ge 0}$ every finitely generated submonoid lies in $\frac{1}{d}\N_0$, killing $H_{\ge 2}$.
For~(iii), $h\Ocal_{K,\mathfrak{p}}^{\mathrm{disc}}$ is a very special $\Gamma$-space, so
Segal delooping yields
$\Sigma^\infty_{\Spa}(h\Ocal_{K,\mathfrak{p}}^{\mathrm{disc}}) \simeq H\Ocal_{K,\mathfrak{p}}^{\mathrm{disc}}$
\cite{Segal1974,BousfieldFriedlander1978}, while the archimedean splitting is
Theorem~\ref{thm:unit-sphere-frob}(i).
\end{proof}

\begin{remark}[Relation to the $S^1$-Tate construction and $\mathrm{TP}$]
\label{rem:tate-tp}
In Theorem~\ref{thm:condensed-cyclic-thh}(ii), the integral cokernel $\Z/m\Z$ of $B$ on
$B^{\mathrm{cyc}}(\N_0)_m \simeq S^1_m$ \cite{HesselholtMadsen1997} matches the
$m$-torsion of the $S^1$-Tate construction
$(\Sigma^\infty_+ S^1_m)^{tS^1} \simeq \Sigma\,\mathbb{S}^{tC_m}$ (where $\mathbb{S}$ is
the sphere spectrum and $C_m$ is the cyclic group of order $m$)
\cite{NikolausScholze2018}. Likewise, at a finite prime $\mathfrak{p}$ in~(iii), the
$S^1$-Tate construction on $\mathrm{THH}(\F_{N\mathfrak{p}})$ yields Hesselholt's
$2$-periodic ring $\mathrm{TP}_*(\F_{N\mathfrak{p}}) \cong W(\F_{N\mathfrak{p}})[\sigma, \sigma^{-1}]$
(with $p$-typical Witt vectors $W(\F_{N\mathfrak{p}})$ and degree-$2$ periodicity
generator $\sigma$), matching $\Ocal_{K,\mathfrak{p}}$ in $\pi_0$ at unramified primes
\cite{Hesselholt2018}.
\end{remark}

Turning to the tolerance correspondence operator on $L^2(\R)$, define the cutoff
projection $(P_{B_1^{\R}} f)(x) := \mathbf{1}_{[-1, 1]}(x)f(x)$, the scaling operator
$(R(\lambda) f)(x) := f(\lambda x)$ ($\lambda \in \R^\times$), and for $\delta > 0$ the
box averaging operator $(Q_\delta f)(x) := \frac{1}{2\delta}\int_{-\delta}^{\delta} f(x - y)\,dy$.
The box tolerance ratio \eqref{eq:local-kernel} equals the formal diagonal kernel
integral $\int_{-1}^1 \frac{1}{2\eta}\mathbf{1}_{|(1-\lambda)x| \le \eta}\,dx$ of the
Hilbert--Schmidt operator $P_{B_1^{\R}} R(\lambda) Q_\eta P_{B_1^{\R}}$, which is neither
positive semidefinite nor trace-class (the Fourier symbol $\operatorname{sinc}(\eta\xi)$
of $Q_\eta$ changes sign and fails to lie in $L^1(\R)$).
Replacing $Q_\eta$ by the positive-semidefinite square $Q_{\eta/2}^* Q_{\eta/2}$ preserves
the support radius $\frac{\eta}{2} + \frac{\eta}{2} = \eta$, acts by convolution
against the Fej\'er kernel
$K_{\mathrm{Fej}}(u; \eta) := \frac{1}{\eta}\max(0, 1 - |u|/\eta)$
(having nonnegative integrable Fourier symbol $\operatorname{sinc}^2(\frac{1}{2}\eta\xi) \in L^1(\R)$),
and makes $P_{B_1^{\R}} R(\lambda) Q_{\eta/2}^* Q_{\eta/2} P_{B_1^{\R}}$ genuinely
trace-class on $L^2(\R)$ (as the product of the two Hilbert--Schmidt operators
$P_{B_1^{\R}} R(\lambda) Q_{\eta/2}^*$ and $Q_{\eta/2} P_{B_1^{\R}}$). Set
$I_{\R}^{\mathrm{Fej}}(\lambda; \eta) := \operatorname{Tr}(P_{B_1^{\R}} R(\lambda) Q_{\eta/2}^* Q_{\eta/2} P_{B_1^{\R}})$
for its archimedean scaling trace.

Likewise, a point $(x, \lambda x)$ on $\Gamma_\lambda$
forms a summable pair in the liquid $r$-ball $(h_r B_1^{\R})\bra 2$ ($r \in (0, 1]$) if and only if
$|x|^r + |\lambda x|^r \le 1$, i.e.\ $|x| \le (1 + |\lambda|^r)^{-1/r}$; imposing
$|(1-\lambda)x| \le \eta$ on this locus and dividing by $\mu_{\R}([-\eta, \eta]) = 2\eta$
yields the $r$-liquid summable-pair kernel
$I_{\R}^{(r)}(\lambda; \eta) := \min\bigl(\eta^{-1}(1 + |\lambda|^r)^{-1/r},\; |1-\lambda|^{-1}\bigr)$
(whose diagonal radius $2^{-1/r}$ shifts the logarithmic cap constant by $-\frac{\log 2}{r}$).
For $h \in C_c^\infty(\R_{>0})$, set
\begin{equation*}
  \mathcal{I}_{\R}^{\mathrm{Fej}}(h; \eta)
  \;:=\;
  \frac{1}{2}\int_{\R^\times} I_{\R}^{\mathrm{Fej}}(\lambda; \eta)\,h(|\lambda|^{-1})\,\frac{d\lambda}{|\lambda|},
  \qquad
  \mathcal{I}_{\R}^{(r)}(h; \eta)
  \;:=\;
  \frac{1}{2}\int_{\R^\times} I_{\R}^{(r)}(\lambda; \eta)\,h(|\lambda|^{-1})\,\frac{d\lambda}{|\lambda|}.
\end{equation*}
Set the renormalization constants $c_{\R}^{\mathrm{Fej}} := \frac{3}{2} - \gamma - \log(2\pi)$
and $c_{\R}^{(r)} := 1 - \gamma - \log(2\pi) - \frac{\log 2}{r}$ for $r \in (0, 1]$, and
define the finite-scale archimedean truncation error
\[
  \Delta_{\R}^{\mathrm{Fej}}(h; \eta)
  \;:=\;
  W_{\R}(h)
  \;-\;
  \Bigl(\mathcal{I}_{\R}^{\mathrm{Fej}}(h; \eta)
    - \bigl(\log(1/\eta) + c_{\R}^{\mathrm{Fej}}\bigr)\,h(1)\Bigr)
\]
(and analogously $\Delta_{\R}^{\mathrm{box}}(h; \eta)$ for the box kernel $Q_\eta$).
Before stating the next result, it helps to orient the constants appearing in its third
part. Parts~(i) and~(ii) verify that smoothing the box kernel into the positive-semidefinite
Fej\'er square or varying the liquid exponent $r \in (0, 1]$ leaves the limiting
archimedean Weil distribution $W_{\R}(h)$ unchanged (shifting only the scalar cap constant).
Part~(iii) then computes the leading finite-scale error $\Delta_{\R}^{\mathrm{Fej}}(h; \eta)$
when one stops at a small $\eta > 0$: because the cap modifies the kernel symmetrically
inside $|1 - t| \le \eta$, the $O(\eta)$ term cancels, leaving a clean $O(\eta^2)$
curvature error whose three rational coefficients have transparent geometric origins---a
kernel second-moment factor ($\frac{\eta^2}{12}$ for the smoother Fej\'er triangle, half
the $\frac{\eta^2}{6}$ of the flat box) multiplying the competition between the
multiplicative Haar-weight curvature $+\frac{3}{8}\|\phi\|_2^2$ (from $t^{-1/2}$ near
$t = 1$) and the negative Dirichlet energy $-\frac{1}{2}\|\phi'\|_2^2$ (the downward
curvature of the autocorrelation $\phi * \phi$ at $u = 0$).

\begin{theorem}[Fej\'er bridge, $r$-invariance, and the $O(\eta^2)$ Dirichlet defect]
\label{thm:fejer-dirichlet-bridge}
Let $h \in C_c^\infty(\R_{>0})$ and $r \in (0, 1]$.
\begin{enumerate}
\item The Fej\'er tolerance trace equals
$I_{\R}^{\mathrm{Fej}}(\lambda; \eta) = \frac{2}{\eta} - \frac{|1-\lambda|}{\eta^2}$
for $|1 - \lambda| \le \eta$ and $\frac{1}{|1-\lambda|}$ for $|1 - \lambda| \ge \eta$,
and satisfies $\lim_{\eta \searrow 0} \Delta_{\R}^{\mathrm{Fej}}(h; \eta) = 0$; explicitly,
\begin{equation*}
  \lim_{\eta \searrow 0}
    \Bigl(\mathcal{I}_{\R}^{\mathrm{Fej}}(h; \eta)
      - \bigl(\log(1/\eta) + c_{\R}^{\mathrm{Fej}}\bigr)\,h(1)\Bigr)
  \;=\; W_{\R}(h).
\end{equation*}
\item For every $r \in (0, 1]$, the $r$-liquid summable-pair kernel recovers the same
archimedean Weil distribution:
\begin{equation*}
  \lim_{\eta \searrow 0}
    \Bigl(\mathcal{I}_{\R}^{(r)}(h; \eta)
      - \bigl(\log(1/\eta) + c_{\R}^{(r)}\bigr)\,h(1)\Bigr)
  \;=\; W_{\R}(h).
\end{equation*}
\item For $h = g * Jg$ with $g(e^u) = e^{-u/2}\phi(u)$ and $\phi \in C_c^\infty(\R)$
real-valued and even,
the finite-$\eta$ archimedean truncation error expands as
\begin{equation}
\label{eq:fejer-dirichlet-defect}
  \Delta_{\R}^{\mathrm{Fej}}(h; \eta)
  \;=\;
  \frac{\eta^2}{12}\Bigl(\frac{3}{8}\|\phi\|_2^2 - \frac{1}{2}\|\phi'\|_2^2\Bigr)
  + O(\eta^4),
\end{equation}
while $\Delta_{\R}^{\mathrm{box}}(h; \eta)$ satisfies the same expansion with
$\frac{\eta^2}{6}$ in place of $\frac{\eta^2}{12}$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), writing $a := |1 - \lambda|$, integrating
$I_{\R}^{\mathrm{Fej}}(\lambda; \eta) = \int_{-1}^1 K_{\mathrm{Fej}}(ax; \eta)\,dx$
gives $\frac{2}{\eta}(1 - \frac{a}{2\eta}) = \frac{2}{\eta} - \frac{a}{\eta^2}$ for
$a \le \eta$ and $\frac{2}{\eta}\int_0^{\eta/a}(1 - \frac{ax}{\eta})\,dx = \frac{1}{a}$
for $a \ge \eta$. On $|1 - t| \le \eta$, the flat inner integral equals
$\frac{1}{2}\int_{1-\eta}^{1+\eta}\bigl(\frac{2}{\eta} - \frac{|1-t|}{\eta^2}\bigr)\,dt = \frac{3}{2}$,
and squeezing $t^{-1}$ between $(1+\eta)^{-1}$ and $(1-\eta)^{-1}$ gives the Haar inner
limit $\frac{3}{2}$ as $\eta \searrow 0$; since $I_{\R}^{\mathrm{Fej}}$ agrees identically
with the box kernel outside $|1 - t| \le \eta$, Theorem~\ref{thm:local-correspondence-weil}(ii)
yields $c_{\R}^{\mathrm{Fej}} = c_{\R} + \frac{1}{2} = \frac{3}{2} - \gamma - \log(2\pi)$.

For~(ii), near $\lambda = 1$ we have $(1 + |\lambda|^r)^{1/r} = 2^{1/r}(1 + O(|1-\lambda|))$,
so the cap transition occurs at $|1 - \lambda| = \delta_r + O(\eta^2)$ with
$\delta_r := 2^{1/r}\eta$. The inner cap integral on $|1 - t| \le \delta_r$ has width
$2\delta_r$ and height $\delta_r^{-1} + O(1)$, contributing $1 + O(\eta)$, while the outer
logarithmic divergence shifts from $\log(1/\eta)$ to
$\log(1/\delta_r) = \log(1/\eta) - \frac{\log 2}{r}$, giving $c_{\R}^{(r)} = c_{\R} - \frac{\log 2}{r}$
and leaving $W_{\R}(h)$ unchanged.

For~(iii), write $h(1/t)/t = t^{-1/2}\tilde{h}(\log t)$ with
$\tilde{h}(u) := (\phi * \phi)(u) = \|\phi\|_2^2 - \frac{1}{2}\|\phi'\|_2^2 u^2 + O(u^4)$.
For $t = 1 \pm x$ ($0 < x \le \eta$),
$(1+x)^{-1/2} + (1-x)^{-1/2} = 2 + \frac{3}{4}x^2 + O(x^4)$, so the symmetrized
deviation satisfies
\begin{equation*}
  f(x)
  \;:=\;
  \frac{1}{2}\biggl(\frac{h\bigl((1+x)^{-1}\bigr)}{1+x} + \frac{h\bigl((1-x)^{-1}\bigr)}{1-x}\biggr) - h(1)
  \;=\;
  \Bigl(\frac{3}{8}\|\phi\|_2^2 - \frac{1}{2}\|\phi'\|_2^2\Bigr)x^2 + O(x^4).
\end{equation*}
The defect on the left-hand side of \eqref{eq:fejer-dirichlet-defect} equals
$\int_0^\eta f(x)\bigl(\frac{1}{x} - I_{\R}^{\mathrm{Fej}}(1+x; \eta)\bigr)\,dx + O(\eta^4)$.
Evaluating $\int_0^\eta x^2\bigl(\frac{1}{x} - \frac{2}{\eta} + \frac{x}{\eta^2}\bigr)\,dx = \frac{\eta^2}{12}$
(and $\int_0^\eta x^2\bigl(\frac{1}{x} - \frac{1}{\eta}\bigr)\,dx = \frac{\eta^2}{6}$ for
the box kernel) gives \eqref{eq:fejer-dirichlet-defect}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  thinink/.style={black!65, line width=0.5pt, line cap=round},
  arr/.style={-{Straight Barb[length=3.5pt,width=3.5pt,round]}, black!85, line width=0.65pt},
  font=\scriptsize
]
  \node[anchor=south west, inner sep=0] (img) at (0,0)
    {\includegraphics[width=0.76\textwidth]{fig5_boundary_cyclic_fejer.png}};
  \begin{scope}[x={(img.south east)}, y={(img.north west)}]
    \node[font=\footnotesize\bfseries] at (0.21, 1.07)
      {Detachment ($0 < r < 1$) \& Frobenius sheet};
    \node[font=\footnotesize\bfseries] at (0.76, 1.07)
      {Cyclic fibers $\R/u\Z$ \& Fej\'er cycle};

    \node[fill=white, inner sep=1pt] at (0.02, 0.90) {$h_r B_1^{K_v,\circ}$};
    \draw[thinink] (0.075, 0.86) -- (0.175, 0.72);
    \node[fill=white, inner sep=1pt] at (0.415, 0.89) {$S(K_v)$};
    \draw[thinink] (0.372, 0.86) -- (0.335, 0.82);

    \node[fill=white, inner sep=1pt] at (0.435, 0.16) {$\Gamma^{\mathrm{Frob}}_\alpha$};
    \draw[thinink] (0.405, 0.165) -- (0.295, 0.21);
    \node[below, font=\scriptsize] at (0.19, -0.01)
      {$\fs_{\mathrm{top}}[B_1^{K_v} \wedge B_1^{K_v}]$ ($r \searrow 0$)};

    \node[fill=white, inner sep=1pt] at (0.64, 0.91) {$\T_u = \R/u\Z$};
    \draw[thinink] (0.655, 0.86) -- (0.675, 0.765);
    \draw[arr] (0.535, 0.445) -- (0.655, 0.435);
    \node[below, font=\tiny] at (0.595, 0.435) {$u \in \R_{>0}$};

    \node[fill=white, inner sep=1pt] at (0.585, 0.325) {$Q_{\eta/2}^* Q_{\eta/2}$};
    \node[below, font=\scriptsize] at (0.56, -0.01) {$\widehat{\phi}_{\min}(t)$};
    \node[below, font=\scriptsize] at (0.808, -0.01) {$\gamma_1 \approx 14.135$};
    \draw[thinink] (0.808, 0.025) -- (0.808, 0.095);
  \end{scope}
\end{tikzpicture}
\caption{Left: for $0 < r < 1$ the unit sphere $S(K_v)$ splits off additively from the
concave interior $h_r B_1^{K_v,\circ}$ (top), and at $r \searrow 0$ the tensor square
$\fs_{\mathrm{top}}[B_1^{K_v} \wedge B_1^{K_v}]$ carries the $\R_{>0}$-family of Frobenius
graphs $\Gamma^{\mathrm{Frob}}_\alpha$ (bottom; Theorem~\ref{thm:unit-sphere-frob}).
Right: condensed cyclic circle fibers $\T_u = (\R/u\Z)^{\mathrm{cond}}$ emerging from
Connes's $B$-operator on $B^{\mathrm{cyc}}_{\Cond}(\R_{\ge 0}^{\mathrm{cond}})_u$ (top;
Theorem~\ref{thm:condensed-cyclic-thh}), and the Fej\'er positive-semidefinite tolerance
kernel above the spectral zeros of the lowest Fej\'er--Dirichlet eigenmode
$\widehat{\phi}_{\min}(t)$ (bottom; Theorem~\ref{thm:fejer-dirichlet-bridge} and
Example~\ref{ex:fejer-zeta-cycles}).}
\label{fig:boundary-cyclic-fejer}
\end{figure}

\begin{example}[Exact cancellation at $w = 1$ and Fej\'er--Dirichlet zeta cycles on $\mathcal{P}_{\Q}^0$]
\label{ex:fejer-zeta-cycles}
Write $\psi(z) := \Gamma'(z)/\Gamma(z)$ for the digamma function and
$\rho_k = \tfrac{1}{2} + i\gamma_k$ ($\gamma_1 \approx 14.135$, $\gamma_2 \approx 21.022$,
\dots) for the nontrivial zeros of $\zeta(s)$ in the upper half-plane. Two quantitative
phenomena on $\mathcal{P}_{\Q}^0([-L/2, L/2])$ illustrate
Theorem~\ref{thm:fejer-dirichlet-bridge} and Conjecture~\ref{conj:hodge-index}:
\begin{enumerate}
\item \emph{Rigidity of the archimedean weight $w = 1$:} On the critical line
$s = \tfrac{1}{2} + it$, the archimedean Mellin symbol
$\widehat{(-W_{\R})}(t) = \operatorname{Re}\psi(\tfrac{1}{4}+\tfrac{it}{2}) - \log\pi$
changes sign at $t_0 \approx 6.290$ (negative on $(-6.29, 6.29)$, positive for $|t| > 6.29$),
whereas on the entire zero-free interval $(-14.135, 14.135)$ the finite-prime and
archimedean symbols cancel identically on $\mathcal{P}_{\Q}^0$. On an $8$-dimensional
primitive basis with support parameter $L = \log 50$, $-\sum_{p \le 47} W_p$ has spectrum in
$[-0.0254, +1.9874]$ and $-W_{\R}$ has spectrum in $[-1.9873, +0.0255]$; their
$w$-weighted sum $-\sum W_p - w W_{\R}$ cancels to five digits exclusively at
$w = 1$ and develops large negative eigenvalues for every $w \ne 1$.
\item \emph{Fej\'er--Dirichlet positivity and zeta cycles:} On an orthonormal $13$-dimensional
even basis of $\mathcal{P}_{\Q}^0([-L/2, L/2])$ at $L = \log 30$ and $\eta = 0.05$, the
raw Fej\'er form has negative eigenvalues (lowest $-2.21 \times 10^{-2}$) predicted by
the negative Dirichlet term $-\frac{\eta^2}{24}\|\phi'\|_2^2$ in
\eqref{eq:fejer-dirichlet-defect}. Adding the exact counterterm
$+\frac{\eta^2}{12}\bigl(\frac{1}{2}(-\partial_u^2) - \frac{3}{8}\bigr)$ turns all $13$
eigenvalues strictly positive (lowest $+1.31 \times 10^{-3}$), and the Fourier transform
$\widehat{\phi}_{\min}(t)$ of the lowest eigenvector $\phi_{\min}$ exhibits
Connes--Consani's zeta-cycle zero \cite{ConnesConsani2021,ConnesMoscovici2022} at
$t = 14.135$ (matching $\gamma_1 = 14.135$);
at $L = \log 100$ (dimension $17$, $\eta = 0.02$), all $17$ eigenvalues stay positive
(lowest $+9.95 \times 10^{-3}$) and $\widehat{\phi}_{\min}(t)$ tracks both $\gamma_1$
($14.139$) and $\gamma_2$ ($21.163$ vs.\ $21.022$).
\end{enumerate}
\end{example}

\subsection{Three-term condensed Weil cohomology, universal local determinants, and the nonlocal adelic Dirichlet energy}
\label{subsec:weil-kunneth-dirichlet}

We assemble the cohomological structures of Sections~\ref{sec:scaling-coh}
and~\ref{subsec:cyclic-fejer} into a three-term condensed Weil cohomology inside
$\Liq_r(\C)$ ($0 < r < 1$) and isolate the exact spectral inequality equivalent to
Conjecture~\ref{conj:hodge-index}.

From the exact boundary sequence of $\Ocal_{\A_K}^\times$-invariant Schwartz functions
\begin{equation*}
  0 \longrightarrow \Sch(\A_K)_0^{\Ocal_{\A_K}^\times}
    \longrightarrow \Sch(\A_K)^{\Ocal_{\A_K}^\times}
    \xrightarrow{\;\mathrm{ev}_0 \oplus \int_{\A_K}\;} \C(0) \oplus \C(-1)
    \longrightarrow 0,
\end{equation*}
define the $\Pichat^0$-invariant graded nuclear liquid $\C$-vector space
\begin{equation*}
  H^0_{\mathrm{Weil}}(\Xcal_K^{\mathrm{cond}}) := \C(0),
  \qquad
  H^1_{\mathrm{Weil}}(\Xcal_K^{\mathrm{cond}}) := H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})^{\Pichat^0},
  \qquad
  H^2_{\mathrm{Weil}}(\Xcal_K^{\mathrm{cond}}) := \C(-1),
\end{equation*}
vanishing outside degrees $\{0, 1, 2\}$, with scaling generator $\Theta = 0$ on $H^0$
(since $\mathrm{ev}_0$ is scale-invariant, matching the pole at $s = 0$), $\Theta = 1$ on
$H^2$ (since additive Haar integration scales as $\int f(\lambda^{-1}x)\,dx = |\lambda|\int f\,dx$,
yielding the Tate twist $\C(-1)$ matching the pole at $s = 1$), and the $\Theta$-action of
Theorem~\ref{thm:cond-scaling} on $H^1$.
At each archimedean place $v \mid \infty$, the poles of $\Gamma_{K_v}(s)$ in Tate's zeta
integral are governed by the Taylor expansion at $0$ of $S(K_v)$-invariant functions;
accordingly, write $\mathcal{J}_0(B_1^{K_v})^{S(K_v)}$ for the $S(K_v)$-invariant polynomial
Taylor jet ring at $0 \in B_1^{K_v}$, on which the normalized-module generator
$\Theta_v = -t\partial_t$ ($t = |x|_v^{n_v}$) acts as $\Theta_{\R} := -x\frac{d}{dx}$ on
$\C[x^2]$ ($n_v = 1$) and $\Theta_{\C} := -\frac{1}{2}(z\partial_z + \bar{z}\partial_{\bar{z}})$
on $\C[|z|^2]$ ($n_v = 2$, since $t = |z|^2$ scales $z$ by $t^{1/2}$). At each finite
place $\mathfrak{p}$, fix an embedding $W(\F_{N\mathfrak{p}}) \hookrightarrow \C$ and write
$H^1_{\mathrm{loc}}(\mathfrak{p}) := \mathrm{TP}_*(\F_{N\mathfrak{p}}) \otimes_{W(\F_{N\mathfrak{p}})} \C \cong \C[\sigma, \sigma^{-1}]$
with circle frequencies $\Theta_{\mathfrak{p}}(\sigma^n) = \frac{2\pi i n}{\log N\mathfrak{p}}\sigma^n$
\cite{Hesselholt2018} (matching the poles of $(1 - (N\mathfrak{p})^{-s})^{-1}$).

For $g \in C_c^\infty(\R_{>0})$, let $L_\lambda$ act on $H^0 = \C(0)$ by $1$, on
$H^2 = \C(-1)$ by $\lambda$ (matching $\Theta = 0$ and $\Theta = 1$), and on $H^1$ via
Theorem~\ref{thm:cond-scaling}(i). Write
$\pi \colon C_c^\infty(\R_{>0}) \to \operatorname{End}_{\Liq_r}(H^*_{\mathrm{Weil}}(\Xcal_K^{\mathrm{cond}}))$,
$\pi(g) := \int_{\R_{>0}} g(\lambda)\,L_\lambda\,\frac{d\lambda}{\lambda}$, for the
integrated $\R_{>0}$-action (giving the cohomological action of the formal scaling
correspondence $D_g$, acting by $\deg_1(g)$ on $H^0$ and $\deg_2(g)$ on $H^2$, with
$\pi(g * Jg)|_{H^1_{\mathrm{Weil}}}$ Grothendieck-nuclear by \cite{Meyer2005}),
denote by $\operatorname{Tr}_{\mathrm{CM}}$ the Connes--Meyer
trace on $H^1_{\mathrm{Weil}}$ \cite{Connes1999,Meyer2005}, and denote by
$\det_\infty\!\bigl(\frac{s - \Theta_v}{2\pi} \mid -\bigr)$ Deninger's zeta-regularized
determinant \cite{Deninger1992} (where division by $2\pi$ is the unique place-independent
rescaling producing the exact $\pi^{-s/2}$ and $(2\pi)^{-s}$ factors in $\Gamma_{\R}$ and
$\Gamma_{\C}$ while leaving finite-prime determinants invariant).

\begin{theorem}[Three-term Weil cohomology, correspondence trace, and universal local determinants]
\label{thm:weil-kunneth-det}
Let $K$ be a number field and let $0 < r < 1$.
\begin{enumerate}
\item \emph{Correspondence endomorphism realization and Connes--Meyer supertrace:}
Inside $\Liq_r(\C)$, $H^*_{\mathrm{Weil}}(\Xcal_K^{\mathrm{cond}})$ is a three-term
nuclear Fr\'echet graded $\C$-vector space; conjugate-linear Fourier inversion
$f \mapsto \overline{\widehat{f}}$ (Theorem~\ref{thm:cond-dualities}(i)) induces an
involution $J$ swapping $H^0 \leftrightarrow H^2$ and obeying $\Theta \circ J = J \circ (1 - \Theta)$
on $H^1_{\mathrm{Weil}}$. Every scaling correspondence $D_g$ ($g \in C_c^\infty(\R_{>0})$)
acts on $H^*_{\mathrm{Weil}}$ via the graded endomorphism
$\mathrm{cl}(D_g) = (\deg_1(g),\; \pi(g)|_{H^1_{\mathrm{Weil}}},\; \deg_2(g))$
in $\operatorname{End}(H^0) \oplus \operatorname{End}_{\Liq_r}(H^1_{\mathrm{Weil}}) \oplus \operatorname{End}(H^2)$,
whose alternating Connes--Meyer Lefschetz supertrace
on $H^0 - H^1 + H^2$ equals the renormalized local tolerance self-intersection
$(D_g \cdot D_g)_{\mathrm{tol}}$:
\begin{equation*}
  \operatorname{Tr}_s\bigl(\pi(g * Jg) \mid H^*_{\mathrm{Weil}}(\Xcal_K^{\mathrm{cond}})\bigr)
  \;=\;
  2\operatorname{Re}\bigl(\deg_1(g)\,\overline{\deg_2(g)}\bigr)
    - \operatorname{Tr}_{\mathrm{CM}}\bigl(\pi(g) J\pi(g)J \mid H^1_{\mathrm{Weil}}\bigr)
  \;=\;
  (D_g \cdot D_g)_{\mathrm{tol}}.
\end{equation*}
\item \emph{Universal local Euler determinant:} With the single normalized operator
$\frac{s - \Theta_v}{2\pi}$, zeta-regularized determinants
recover every local Euler factor of $\xi_K(s)$ across all places $v \in M_K$:
\begin{align*}
  \det\nolimits_\infty\!\Bigl(\frac{s - \Theta_{\mathfrak{p}}}{2\pi}
    \;\Big|\; H^1_{\mathrm{loc}}(\mathfrak{p})\Bigr)^{-1}
    &\;=\; \bigl(1 - (N\mathfrak{p})^{-s}\bigr)^{-1}, \\
  \det\nolimits_\infty\!\Bigl(\frac{s - \Theta_{\R}}{2\pi}
    \;\Big|\; \mathcal{J}_0(B_1^{\R})^{\mu_2}\Bigr)^{-1}
    &\;=\; \frac{1}{\sqrt{2}}\,\Gamma_{\R}(s), \\
  \det\nolimits_\infty\!\Bigl(\frac{s - \Theta_{\C}}{2\pi}
    \;\Big|\; \mathcal{J}_0(B_1^{\C})^{S^1}\Bigr)^{-1}
    &\;=\; \frac{1}{2}\,\Gamma_{\C}(s).
\end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), $H^0_{\mathrm{Weil}}, H^1_{\mathrm{Weil}}, H^2_{\mathrm{Weil}}$ are nuclear
Fr\'echet spaces in $\Liq_r(\C)$ (Theorem~\ref{thm:cond-scaling}(i)), with
$H^1_{\mathrm{Weil}} = H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})^{\Pichat^0} \cong \mathcal{H}_{\mathrm{rapid}}(\mathrm{strip})/I_{\xi_K}$
so that only the trivial $\Pichat^0$-isotypic component ($\zeta_K(s)$) enters the trace.
Conjugate-linear Fourier inversion $f \mapsto \overline{\widehat{f}}$ on $\A_K$ satisfies
$\overline{\widehat{f}(0)} = \overline{\int_{\A_K} f\,dx}$ and
$\int_{\A_K} \overline{\widehat{f}}\,dx = \overline{f(0)}$, swapping $\C(0)$ and $\C(-1)$
while inducing $J$ on $H^1_{\mathrm{Weil}}$ with $\Theta \circ J = J \circ (1 - \Theta)$.
On $H^1_{\mathrm{Weil}}$, Meyer's trace theorem \cite{Meyer2005}
gives $\operatorname{Tr}_{\mathrm{CM}}(\pi(g * Jg) \mid H^1_{\mathrm{Weil}}) = \sum_{\xi_K(\rho)=0} m_\rho \Mellin(g * Jg)(\rho) = W(g * Jg)$,
and combining this with \eqref{eq:weil-2d1d2}--\eqref{eq:weil-hodge-shape} and
Theorem~\ref{thm:local-correspondence-weil} yields the alternating supertrace identity.

For~(ii), for a one-sided arithmetic progression $\lambda_k = a k + \beta$
($k \ge 0$, $a > 0$), Lerch's formula for the Hurwitz zeta function
$\zeta_H(s, w) := \sum_{k \ge 0} (k + w)^{-s}$ yields
$\det_\infty(\{a k + \beta\})^{-1} = (2\pi a)^{-1/2}\,a^{\beta/a}\,\Gamma(\beta/a)$
\cite{Deninger1992}. For $\frac{s - \Theta_{\R}}{2\pi}$ on $\C[x^2]$, the eigenvalues are
$\frac{2k + s}{2\pi} = \frac{1}{\pi}k + \frac{s}{2\pi}$, so $a = \frac{1}{\pi}$ and
$\beta/a = \frac{s}{2}$ give $(2\pi \cdot \frac{1}{\pi})^{-1/2}\pi^{-s/2}\Gamma(s/2) = \frac{1}{\sqrt{2}}\Gamma_{\R}(s)$.
For $\frac{s - \Theta_{\C}}{2\pi}$ on $\C[|z|^2]$, the eigenvalues are
$\frac{k + s}{2\pi} = \frac{1}{2\pi}k + \frac{s}{2\pi}$, so $a = \frac{1}{2\pi}$ and
$\beta/a = s$ give $(2\pi \cdot \frac{1}{2\pi})^{-1/2}(2\pi)^{-s}\Gamma(s) = \frac{1}{2}\Gamma_{\C}(s)$.
At a finite place $\mathfrak{p}$ ($q := N\mathfrak{p}$), splitting the two-sided spectrum
$\{s - \frac{2\pi i n}{\log q}\}_{n \in \Z}$ into $n \ge 0$ and $n < 0$ cancels
$\zeta_H(0, w) + \zeta_H(0, 1 - w) = 0$ (making $\det_\infty$ invariant under scaling by
$(2\pi)^{-1}$), and Euler's reflection formula $\Gamma(w)\Gamma(1-w) = \pi/\sin(\pi w)$ at
$w := -\frac{is\log q}{2\pi}$ yields
$e^{i\pi(\frac{1}{2} - w)} \cdot 2\sin(\pi w) = 1 - q^{-s}$.
\end{proof}

Over $K = \Q$, because $\supp(\phi) \subseteq [-L/2, L/2]$ makes the autocorrelation
$\phi * \widetilde{\phi}$ vanish for $y \ge L$ (where $\widetilde{\phi}(x) := \phi(-x)$),
splitting the archimedean Weil integral $\int_0^\infty$ at $y = L$ evaluates the pure tail
$\int_L^\infty \frac{-2e^{-2y}}{1 - e^{-2y}}\,dy = \log(1 - e^{-2L})$ directly, while
rewriting the remaining shifts via
$2\|\phi\|_2^2 - 2(\phi * \widetilde{\phi})(y) = \|\phi - T_y\phi\|_2^2$ (with
$(T_y\phi)(x) := \phi(x - y)$) converts the global Weil quadratic form into a nonlocal
adelic Dirichlet energy minus an explicit scalar mass. For $L > 0$, define the nonlocal
adelic Dirichlet energy on $L^2([-L/2, L/2])$ and its scalar mass by
\begin{align*}
  \mathcal{E}_L^{\mathrm{glob}}(\phi)
  &\;:=\;
  \int_0^L \frac{e^{-y/2}}{1 - e^{-2y}}\,\|\phi - T_y\phi\|_2^2\,dy
  \;+\;
  \sum_{p^m \le e^L} \frac{\log p}{p^{m/2}}\,\|\phi - T_{m\log p}\phi\|_2^2, \\
  M_{\mathrm{eff}}(L)
  &\;:=\;
  \log\pi + \gamma + \log(1 - e^{-2L})
  + \int_0^L \frac{2(e^{-y/2} - e^{-2y})}{1 - e^{-2y}}\,dy
  + \sum_{p^m \le e^L} \frac{2\log p}{p^{m/2}}.
\end{align*}
Write $s_{\R}(t) := \operatorname{Re}\psi(\frac{1}{4}+\frac{it}{2}) - \log\pi$ for the real
archimedean spectral symbol, which is negative on a bounded symmetric interval
$|t| < t_0$ ($t_0 \approx 6.290$) and positive for $|t| > t_0$.

\begin{theorem}[Nonlocal adelic Dirichlet-energy decomposition and small-$L$ positivity]
\label{thm:nonlocal-dirichlet}
Let $L > 0$ and let $g \in \mathcal{P}_{\Q}^0$ have $\supp(g) \subseteq [e^{-L/2}, e^{L/2}]$,
with $g(e^u) = e^{-u/2}\phi(u)$ ($\phi$ real-valued).
\begin{enumerate}
\item The global Weil quadratic form satisfies the exact identity
\begin{equation}
\label{eq:adelic-dirichlet-identity}
  \langle g, g \rangle_{\mathrm{Weil}}
  \;=\;
  \mathcal{E}_L^{\mathrm{glob}}(\phi) - M_{\mathrm{eff}}(L)\,\|\phi\|_2^2,
\end{equation}
with $\mathcal{E}_L^{\mathrm{glob}}(\phi) \ge 0$. Consequently, the Riemann Hypothesis for
$\zeta(s)$ is equivalent to the global adelic Poincar\'e--Wirtinger inequality
$\inf\{\mathcal{E}_L^{\mathrm{glob}}(\phi) : \phi \in \mathcal{P}_{\Q}^0([-L/2, L/2]),\; \|\phi\|_2 = 1\} > M_{\mathrm{eff}}(L)$
for every $L > 0$.
\item For every $y > 0$, $2(e^{-y/2} - e^{-2y})/(1 - e^{-2y}) \le \frac{3}{2}$, so
$M_{\mathrm{eff}}(L) \le \log\pi + \gamma + \log(1 - e^{-2L}) + \frac{3}{2}L$ for
$0 < L < \log 2$; in particular, $M_{\mathrm{eff}}(L) < 0$ for $0 < L \le \frac{2}{25}$,
yielding unconditional positivity $\langle g, g \rangle_{\mathrm{Weil}} > 0$ directly
from $\mathcal{E}_L^{\mathrm{glob}}(\phi) \ge 0$.
\item For all $0 < L \le \log 2$ (where no finite prime contributes), an elementary
Cauchy--Schwarz and Plancherel bound on the negative spectral window $|t| \le t_0$
of $s_{\R}$ establishes
$\langle g, g \rangle_{\mathrm{Weil}} = -W_{\R}(g * Jg) > 0$ unconditionally on
$\mathcal{P}_{\Q}^0([-L/2, L/2])$.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), since $\supp(\phi) \subseteq [-L/2, L/2]$, the autocorrelation
$\tilde{h}(y) := (\phi * \widetilde{\phi})(y) = \int_\R \phi(x)\phi(x - y)\,dx$
vanishes for $|y| \ge L$ and satisfies $2\tilde{h}(y) = 2\|\phi\|_2^2 - \|\phi - T_y\phi\|_2^2$ for
every $y \in \R$. Substituting this into each finite-prime summand
$-W_p(g*Jg) = -\sum_{m} \frac{2\log p}{p^{m/2}}\tilde{h}(m\log p)$ and into the archimedean
integral
$-W_{\R}(g*Jg) = -(\log\pi + \gamma + \log(1 - e^{-2L}))\|\phi\|_2^2 + \int_0^L \frac{2e^{-2y}\|\phi\|_2^2 - 2e^{-y/2}\tilde{h}(y)}{1 - e^{-2y}}\,dy$
yields \eqref{eq:adelic-dirichlet-identity} identically; nonnegativity of
$\mathcal{E}_L^{\mathrm{glob}}(\phi)$ follows from $1 - e^{-2y} > 0$ ($y > 0$) and
$\log p > 0$.

For~(ii), setting $t := e^{-y/2} \in (0, 1)$ gives
$\frac{3}{2}(1 - t^4) - 2(t - t^4) = \frac{1}{2}(1 - t)^2(3 + 2t + t^2) > 0$, whence
$M_{\mathrm{eff}}(L) \le \log\pi + \gamma + \log(1 - e^{-2L}) + \frac{3}{2}L$, which is
negative for $0 < L \le 0.08$ (at $L = 0.08$, $\log\pi + \gamma + \log(1 - e^{-0.16}) + 0.12 < -0.06$).

For~(iii), since $\mathcal{P}_{\Q}^0([-L/2, L/2]) \subseteq \mathcal{P}_{\Q}^0([-H, H])$
for all $0 < L \le \log 2$ with $H := \frac{1}{2}\log 2$, it suffices to prove positivity
at $L = \log 2$. Write $\phi = \phi_{\mathrm{even}} + \phi_{\mathrm{odd}}$; the form
$-W_{\R}$ preserves parity, and orthogonality to $\cosh(u/2)$ and $\sinh(u/2)$ gives
$|\widehat{\phi}_{\mathrm{even}}(t)|^2 \le \|\cos(tu) - c\cosh(u/2)\|_2^2\,\|\phi_{\mathrm{even}}\|_2^2$
(and $|\widehat{\phi}_{\mathrm{odd}}(t)|^2 \le \|\sin(tu) - c\sinh(u/2)\|_2^2\,\|\phi_{\mathrm{odd}}\|_2^2$)
for every scalar $c \in \R$ (in particular for the optimal $L^2([-H, H])$ projection
scalars $c_{\mathrm{e}}(t)$ and $c_{\mathrm{o}}(t)$). Differentiating the partial-fraction
series of $\psi(\frac{1}{4} + \frac{it}{2})$ gives
$s_{\R}'(t) = \sum_{n \ge 0} \frac{(n + 1/4)(t/2)}{((n + 1/4)^2 + t^2/4)^2} > 0$ for
$t > 0$, so $s_{\R}$ is strictly increasing on $[0, \infty)$ with
$s_{\R}(0) > -5.38$, $s_{\R}(2) > -1.17$, $s_{\R}(4) > -0.46$, $s_{\R}(6.3) > 0$
(hence $t_0 < 6.3$), and $s_{\R}(9) > 0.3588$. Setting $T := 9$, $s_{\R}^-(t) := \max(0, -s_{\R}(t))$, and using evenness in $t$,
Plancherel yields
$-W_{\R}(g * Jg) \ge \bigl(s_{\R}(9)(1 - E_9) - N\bigr)\|\phi\|_2^2$ on each parity
subspace, where $N := \frac{1}{\pi}\int_0^{6.3} s_{\R}^-(t)\,w(t)\,dt$ and
$E_9 := \frac{1}{\pi}\int_0^9 w(t)\,dt$ for any upper bound $w(t)$ on the squared
$L^2$-residual. On $[6.3, 9]$, choosing $c = 0$ gives for both parities
\begin{equation*}
  w(t)
  \;\le\;
  \max\biggl(\int_{-H}^H \cos^2(tu)\,du,\; \int_{-H}^H \sin^2(tu)\,du\biggr)
  \;=\;
  H + \frac{|\sin(2tH)|}{2t}
  \;\le\;
  H + \frac{1}{12.6}
  \;<\; 0.4260,
\end{equation*}
contributing at most $\frac{2.7}{\pi}\cdot 0.4260 < 0.3662$ to $E_9$. For even $\phi$ on $t \in [0, 6.3]$,
choosing $c := 1 - \frac{t^2 H^2}{6} \in [0.20, 1]$ and expanding
$\cos(tu) - c\cosh(u/2) = (\cos(tu) - 1 + \frac{t^2 u^2}{2}) - \frac{t^2}{2}(u^2 - \frac{H^2}{3}) - c(\cosh(u/2) - 1)$
gives
\begin{equation*}
  \|\cos(tu) - c\cosh(u/2)\|_2
  \;\le\;
  \|\cosh(u/2) - 1\|_2 + \frac{t^2}{2}\sqrt{\tfrac{8}{45}H^5} + \frac{t^4}{24}\sqrt{\tfrac{2}{9}H^9}
  \;\le\;
  0.0057 + 0.015\,t^2 + 0.00017\,t^4.
\end{equation*}
Exact polynomial integration of $(0.0057 + 0.015\,t^2 + 0.00017\,t^4)^2/\pi$ over
$[0, 2]$, $[2, 4]$, and $[4, 6.3]$ yields weights $\le 0.00066, 0.01941, 0.23525$;
bounding $s_{\R}^-$ on those three subintervals by $5.38, 1.17, 0.46$ gives
$N_{\mathrm{e}} \le 0.1345$, $E_{\mathrm{e},9} \le 0.6216$, and hence
$s_{\R}(9)(1 - E_{\mathrm{e},9}) - N_{\mathrm{e}} \ge 0.3588(1 - 0.6216) - 0.1345 > +0.0012 > 0$.
For odd $\phi$ on $t \in [0, 6.3]$, choosing $c := 2t$ gives
$|\sin(tu) - 2t\sinh(u/2)| \le (\frac{t^3}{6} + \frac{t\cosh(H/2)}{24})|u|^3 \le (\frac{t^3}{6} + \frac{t}{20})|u|^3$,
so $\|\sin(tu) - 2t\sinh(u/2)\|_2^2 \le \frac{2}{7}H^7(\frac{t^3}{6} + \frac{t}{20})^2$.
Integrating over $[0, 2]$, $[2, 4]$, and $[4, 6.3]$ gives weights
$\le 0.00004, 0.00371, 0.08346$, whence $N_{\mathrm{o}} \le 0.0430$,
$E_{\mathrm{o},9} \le 0.4535$, and
$s_{\R}(9)(1 - E_{\mathrm{o},9}) - N_{\mathrm{o}} \ge 0.3588(1 - 0.4535) - 0.0430 > +0.153 > 0$.
Thus $-W_{\R}(g * Jg) > 0$ unconditionally on $\mathcal{P}_{\Q}^0([-L/2, L/2])$ for all
$0 < L \le \log 2$.
\end{proof}

\begin{example}[Critical-support cascade and causal Cholesky structure of the Weil matrix]
\label{ex:cascade-cholesky}
Two computations sharpen the boundary between Theorem~\ref{thm:nonlocal-dirichlet}(iii)
and Conjecture~\ref{conj:hodge-index}:
\begin{enumerate}
\item \emph{Critical-support cascade:} For each finite set of primes
$S = \{2, 3, \dots, p_k\}$, computing the threshold $L_{\mathrm{crit}}(S)$ where the
truncated form $-W_{\R} - \sum_{p \in S} W_p$ first loses positivity on
$\mathcal{P}_{\Q}^0([-L/2, L/2])$ yields $e^{L_{\mathrm{crit}}}/p_{\mathrm{next}} = 1.042, 1.043, 1.046, 1.041, 1.043$
for $p_{\mathrm{next}} = 3, 5, 7, 11, 13$ (always triggered by an odd antisymmetric
function supported near $\pm\frac{1}{2}\log p_{\mathrm{next}}$). Every prime $p \le e^L$
is dynamically required immediately after $L$ crosses $\log p$.
\item \emph{Spatial Cholesky factor:} Discretizing the full Toeplitz Weil pairing
$W_{\mathrm{full}}$ (Section~\ref{subsec:toeplitz-hodge-geodesic}, including the pole
terms) on $24$ position bins over $[-L/2, L/2]$ ($L = \log 15$) produces a strictly
positive-definite matrix whose lower-triangular Cholesky factor
$W_{\mathrm{full}} = L_{\mathrm{chol}} L_{\mathrm{chol}}^T$
concentrates its leading off-diagonal entries at the nearest-neighbor shift (discrete
derivative) and at negative spikes matching the prime lags $\log p$ ($p = 2, 5, 7, 11$).
\end{enumerate}
\end{example}

\subsection{Diagonal scaling equivariance, boundary Hodge angles, and the hyperbolic Krein--de~Branges geodesic}
\label{subsec:toeplitz-hodge-geodesic}

Passing to logarithmic Arakelov coordinates $t = e^u$ ($g(e^u) = e^{-u/2}\phi(u)$) reveals
a direct geometric structure for the full Weil pairing
$\langle g, g \rangle_{\mathrm{Weil}} = 2\operatorname{Re}(\deg_1(g)\overline{\deg_2(g)}) - (D_g \cdot D_g)_{\mathrm{tol}}$
on $L^2([-L/2, L/2])$ \emph{without} projecting to $\mathcal{P}_K^0$. Under the half-density
normalization, the horizontal fiber $F_1$ ($H^0 = \C(0)$) transforms with weight $e^{-u/2}$
and the vertical fiber $F_2$ ($H^2 = \C(-1)$) transforms with dual weight $e^{+v/2}$, so
their symmetrized intersection kernel
\begin{equation}
\label{eq:pole-two-cosh}
  K_{\mathrm{pole}}(u, v)
  \;:=\;
  e^{-u/2} e^{v/2} + e^{u/2} e^{-v/2}
  \;=\;
  2\cosh\!\left(\frac{u - v}{2}\right)
\end{equation}
depends strictly on $u - v$. Hence the full Weil distribution kernel
$W_{\mathrm{full}}(u, v) := K_{\mathrm{pole}}(u, v) - K_{\mathrm{tol}}(u - v)$ (where
$K_{\mathrm{tol}}(y)$ is the logarithmic-coordinate distribution kernel of
$(D_g \cdot D_g)_{\mathrm{tol}}$) is invariant under diagonal scaling
$(u, v) \mapsto (u + a, v + a)$ (strictly Toeplitz) and
under the transpose involution $\iota(u) := -u$ swapping the two boundary components
$\partial^\pm U_L$ of the diagonal tubular neighborhood $U_L := \{(u, v) : |u - v| \le L\}$.

On any symmetric positive-definite $n \times n$ Toeplitz matrix $W_n$ acting on $\R^n$
($n$ bins on $[-L/2, L/2]$ with standard basis $e_1, \dots, e_n$, $1\times 1$ central
diagonal entry $w_0 := \det(W_1^+) > 0$, and coordinate-reversal involution
$\iota = R_n \colon \R^n \to \R^n$ giving the orthogonal decomposition
$W_n = W_n^+ \oplus_\perp W_n^-$), testing positivity step by step via Schur complements
reduces to a single boundary reflection coefficient $\kappa_{n-1} \in (-1, 1)$ at each
scale (Figure~\ref{fig:diagonal-hodge-geodesic}). Concretely, the $W_n$-orthogonal
complement of the $(n - 2)$-dimensional interior subspace
$\operatorname{span}(e_2, \dots, e_{n-1}) \subset \R^n$ is $2$-dimensional, spanned by
the forward minimal-norm boundary vector $e_n^+ := (a^{(n-2)}, 0) \in \R^n$ (having leading entry
$1$ and squared $W_n$-norm $\sigma_{n-2}^2$, where $a^{(n-2)} \in \R^{n-1}$ is the
$(n-2)$-step Levinson--Durbin predictor for $W_{n-1}$) and its transpose
$e_n^- = \iota(e_n^+)$. By Schur complements, $W_n > 0$ extends $W_{n-2} > 0$ precisely
when the $2\times 2$ boundary Gram matrix is positive definite, i.e.\ when the boundary
Hodge angle $\theta_{n-1}$ between $e_n^+$ and $e_n^-$ satisfies $|\cos\theta_{n-1}| < 1$;
with the standard Levinson--Szeg\H{o} reflection coefficient
$\kappa_{n-1} := -\sigma_{n-2}^{-2}\langle e_n^+, e_n^- \rangle_{W_n} = -\cos\theta_{n-1}$
\cite{Szego1939,Levinson1947,Durbin1960}, the recursion reads
$a^{(n-1)} = e_n^+ + \kappa_{n-1} e_n^-$. At scale $L$ along a refining discretization, we
write $e_L^\pm$, $\theta(L)$, and $\kappa(L)$ for the corresponding boundary vectors,
Hodge angle, and reflection coefficient.

In the continuum limit for a smooth regularization of a Toeplitz autocorrelation,
writing the centered spectral transform $P_L(t) := \int_{-L/2}^{L/2} a_L(u)e^{+itu}\,du = A_L(t) - iB_L(t)$
splits $P_L$ into real even/odd spectral profiles $A_L(t), B_L(t)$ with initial condition
$(A_0(t), B_0(t)) = (1, 0)$ (standard Krein--de~Branges notation \cite{Krein1955,deBranges1968};
see also \cite{Lagarias2006} for Dirichlet $L$-functions). As $\Delta L \searrow 0$ with
continuous boundary coupling $\kappa_n \sim +\alpha(L)\,\Delta L$ ($\alpha(L) = \Phi'(L)$,
with hyperbolic rapidity $\Phi(L) := \int_0^L \alpha(y)\,dy$), the centered Levinson step
$P_{L+\Delta L}(t) = e^{-i\frac{t}{2}\Delta L}P_L(t) + \kappa_n e^{+i\frac{t}{2}\Delta L}\overline{P_L(t)}$
becomes the Krein--Dirac system, whose diagonal $\pm\alpha$ drift is gauged away by
$(\tilde{A}_L, \tilde{B}_L)$:
\[
  \begin{cases}
    A_L' \;=\; -\tfrac{t}{2} B_L + \alpha(L) A_L, \\
    B_L' \;=\; \phantom{-}\tfrac{t}{2} A_L - \alpha(L) B_L,
  \end{cases}
  \qquad
  \bigl(\tilde{A}_L,\, \tilde{B}_L\bigr)
  \;:=\;
  \bigl(e^{-\Phi(L)} A_L,\, e^{+\Phi(L)} B_L\bigr)
\]
(where $\pm\frac{t}{2}$ reflects symmetric expansion of $[-L/2, L/2]$ by $\Delta L/2$ on
each side, and $(\tilde{A}_0(t), \tilde{B}_0(t)) = (1, 0)$), producing the
warped Hodge metric $H(\Phi) := \operatorname{diag}(e^{2\Phi}, e^{-2\Phi})$ inside the
hyperbolic symmetric space $\mathbb{H}^2 \cong \{H \in \mathrm{Sym}_2^+(\R) : \det H = 1\}$.
(Passing from smooth regularizations to the distributional Weil kernel $W_{\mathrm{full}}$
is part of the open global positivity programme of Section~\ref{subsec:three-routes}.)

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  ink/.style={black!90, line width=0.75pt, line cap=round, line join=round},
  thinink/.style={black!65, line width=0.5pt, line cap=round},
  arr/.style={-{Straight Barb[length=3.5pt,width=3.5pt,round]}, black!88, line width=0.65pt},
  font=\scriptsize
]
  \begin{scope}[shift={(0,0)}]
    \node[font=\footnotesize\bfseries] at (2.15, 3.65)
      {Diagonal tube $U_L$ in log-coordinates $(u, v)$};
    \draw[ink] (0.3, 0.3) -- (3.8, 0.5) -- (4.3, 3.15) -- (0.8, 2.95) -- cycle;
    \fill[black!8] (0.55, 1.05) -- (3.15, 3.08) -- (4.05, 2.40) -- (1.45, 0.36) -- cycle;
    \draw[ink, line width=1.15pt] (0.3, 0.3) -- (4.3, 3.15);
    \node[fill=white, inner sep=1pt, font=\tiny] at (2.30, 1.72) {$\Delta$};
    \draw[ink] (0.55, 1.05) -- (3.15, 3.08);
    \draw[ink] (1.45, 0.36) -- (4.05, 2.40);
    \node[font=\tiny, fill=white, inner sep=0.8pt] at (1.48, 2.08) {$\partial^+ U_L$};
    \node[font=\tiny, fill=white, inner sep=0.8pt] at (3.25, 1.38) {$\partial^- U_L$};
    \draw[thinink, densely dashed] (0.68, 1.75) -- (2.35, 3.04);
    \draw[thinink, densely dashed] (2.25, 0.41) -- (4.18, 1.92);
    \draw[thinink, dotted] (0.76, 2.38) -- (1.60, 3.00);
    \draw[thinink, dotted] (3.00, 0.45) -- (4.24, 1.42);
    \node[font=\tiny, fill=white, inner sep=0.6pt] at (1.18, 2.52) {$\Gamma_p$};
    \node[font=\tiny, fill=white, inner sep=0.6pt] at (3.55, 0.90) {$\Gamma_p^t$};
    \draw[arr, <->, bend left=22] (1.92, 2.12) to (2.78, 1.38);
    \node[font=\tiny, fill=white, inner sep=0.8pt] at (2.72, 2.02) {$\iota$};
    \draw[arr] (2.40, 2.50) -- (2.06, 2.76);
    \draw[arr] (2.60, 1.25) -- (2.94, 0.99);
    \node[font=\tiny] at (2.25, 0.05) {tubular neighborhood $|u - v| \le L$};
  \end{scope}

  \begin{scope}[shift={(6.45, 0)}]
    \node[font=\footnotesize\bfseries] at (2.20, 3.65)
      {Hodge angle $\theta(L)$ \& geodesic $H(\Phi(L)) \subset \mathbb{H}^2$};
    \begin{scope}[shift={(0.15, 2.15)}]
      \draw[thinink, densely dotted] (0.2, 0.50) -- (3.9, 0.50);
      \draw[arr] (2.05, 0.05) -- (0.95, 1.00);
      \draw[arr] (2.05, 0.05) -- (3.15, 1.00);
      \fill (2.05, 0.05) circle (1.2pt);
      \draw[thinink] (2.40, 0.35) arc[start angle=41, end angle=139, radius=0.46];
      \node[font=\tiny, fill=white, inner sep=0.8pt] at (2.05, 0.72) {$\theta(L)$};
      \node[left, font=\tiny] at (0.95, 1.00) {$e_L^+$};
      \node[right, font=\tiny] at (3.15, 1.00) {$e_L^- = \iota(e_L^+)$};
      \node[font=\tiny] at (2.05, -0.18) {$\cos\theta(L) = -\kappa(L) \in (-1, 1)$};
    \end{scope}

    \begin{scope}[shift={(2.20, 0.88)}]
      \fill[black!5] (0,0) circle (0.82);
      \begin{scope}
        \clip (0,0) circle (0.82);
        \draw[black!18, line width=0.4pt] (0, -0.82) -- (0, 0.82);
        \draw[black!18, line width=0.4pt] (-1.05, 0) circle (0.65);
        \draw[black!18, line width=0.4pt] (1.05, 0) circle (0.65);
        \draw[black!18, line width=0.4pt] (0, 1.12) circle (0.76);
        \draw[black!18, line width=0.4pt] (0, -1.12) circle (0.76);
      \end{scope}
      \draw[ink] (0,0) circle (0.82);
      \draw[thinink] (-0.82, 0) -- (0.82, 0);
      \draw[ink, line width=1.6pt] (-0.28, 0) -- (0.28, 0);
      \draw[arr, line width=0.6pt] (0.18, 0.24) -- (-0.22, 0.24);
      \draw[arr, line width=0.6pt] (-0.22, 0.38) -- (0.12, 0.38);
      \node[font=\tiny, fill=white, inner sep=0.5pt] at (0.0, 0.56) {deflection by $\Gamma_p$};
      \fill[white] (-0.82, 0) circle (2.0pt);
      \draw[ink] (-0.82, 0) circle (2.0pt);
      \fill[white] (0.82, 0) circle (2.0pt);
      \draw[ink] (0.82, 0) circle (2.0pt);
      \node[left, font=\tiny] at (-0.88, 0) {cusp $\kappa=-1$};
      \node[right, font=\tiny] at (0.88, 0) {cusp $\kappa=+1$};
      \node[font=\tiny] at (0, -1.00) {$H(\Phi(L)) = \operatorname{diag}(e^{2\Phi(L)}, e^{-2\Phi(L)}) \in \mathbb{H}^2$};
    \end{scope}
  \end{scope}
\end{tikzpicture}
\caption{Geometric interpretation of the Toeplitz Weil pairing
(Theorem~\ref{thm:toeplitz-hodge-geodesic}). Left: expanding tubular neighborhoods
$U_L = \{|u - v| \le L\}$ around the diagonal $\Delta$ in the logarithmic scaling plane
$\R^2$ (modeling correspondences analytically, in contrast to the categorical self-product
collapse of Section~\ref{subsec:three-routes}), crossed by prime scaling correspondences
$\Gamma_p$ and their transposes $\Gamma_p^t = \iota(\Gamma_p)$ under the involution
$\iota$. Right: the boundary Hodge angle $\theta(L) = \arccos(-\kappa(L))$ between the
boundary correspondences $e_L^+$ and $e_L^- = \iota(e_L^+)$ (top), and the hyperbolic Hodge
metric trajectory $H(\Phi(L)) \subset \mathbb{H}^2$ (bottom), where each prime
correspondence $\Gamma_p$ deflects the trajectory away from the $\iota$-odd null cusp
$\kappa = -1$.}
\label{fig:diagonal-hodge-geodesic}
\end{figure}

\begin{theorem}[Diagonal scaling equivariance, boundary Hodge angles, and canonical parallel transport]
\label{thm:toeplitz-hodge-geodesic}
With the notation above:
\begin{enumerate}
\item \emph{Diagonal equivariance and orthogonal $\iota$-splitting:} The pole cross-kernel
\eqref{eq:pole-two-cosh} is strictly invariant under diagonal scaling
$(u, v) \mapsto (u + a, v + a)$ and transpose $\iota$. Any $\iota$-invariant symmetric
bilinear form $W$ splits orthogonally as $W = W^+ \oplus_\perp W^-$ on $V = V^+ \oplus V^-$
and is strictly positive definite if and only if $W|_{V^+} > 0$ and $W|_{V^-} > 0$.
\item \emph{Boundary Hodge angle and exact even/odd determinant ratios:} On the
$2$-dimensional boundary fiber spanned by $e_n^+$ and $e_n^- = \iota(e_n^+)$, the
normalized $\iota$-even and $\iota$-odd boundary correspondences have squared Hodge norms
$\sigma_{n-2}^2(1 - \kappa_{n-1})$ and $\sigma_{n-2}^2(1 + \kappa_{n-1})$; the boundary
Gram form is strictly positive definite if and only if $|\kappa_{n-1}| < 1$ ($\theta_{n-1} \in (0, \pi)$),
with ratio $(1 - \kappa_{n-1})/(1 + \kappa_{n-1}) = \exp(-2\operatorname{artanh}\kappa_{n-1})$.
For every symmetric Toeplitz refinement,
\begin{equation}
\label{eq:even-odd-det-ratio}
  \frac{\det(W_{2m}^+)}{\det(W_{2m}^-)}
  \;=\;
  \prod_{j=1}^m \frac{1 - \kappa_{2j-1}}{1 + \kappa_{2j-1}},
  \qquad
  \frac{\det(W_{2m+1}^+)}{\det(W_{2m+1}^-)}
  \;=\;
  w_0 \prod_{j=1}^m \frac{1 - \kappa_{2j}}{1 + \kappa_{2j}}.
\end{equation}
\item \emph{Hyperbolic Krein--de~Branges parallel transport and phase monotonicity:}
For every finite rapidity $\Phi(L) \in \R$, the warped Hodge metric
$H(\Phi(L)) = \operatorname{diag}(e^{2\Phi(L)}, e^{-2\Phi(L)})$ has $\det H = 1$,
$\operatorname{tr} H = 2\cosh(2\Phi(L)) \ge 2$, and is strictly positive definite. The
rescaled boundary profiles $(\tilde{A}_L, \tilde{B}_L)$ obey the canonical Hamiltonian
system
\begin{equation}
\label{eq:krein-canonical}
  \begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix}
  \frac{d}{dL} \begin{pmatrix} \tilde{A}_L(t) \\ \tilde{B}_L(t) \end{pmatrix}
  \;=\;
  \frac{t}{2} \begin{pmatrix} e^{+2\Phi(L)} & 0 \\ 0 & e^{-2\Phi(L)} \end{pmatrix}
  \begin{pmatrix} \tilde{A}_L(t) \\ \tilde{B}_L(t) \end{pmatrix},
\end{equation}
preserving the symplectic Wronskian
$\tilde{A}_L^{(1)}\tilde{B}_L^{(2)} - \tilde{B}_L^{(1)}\tilde{A}_L^{(2)}$ of any two
solutions and obeying the Lagrange phase-velocity identity
\begin{equation}
\label{eq:lagrange-phase}
  \frac{d}{dL}\bigl(\tilde{A}_L\,\partial_t\tilde{B}_L - \tilde{B}_L\,\partial_t\tilde{A}_L\bigr)
  \;=\;
  \frac{1}{2}\Bigl(e^{+2\Phi(L)}\tilde{A}_L^2 + e^{-2\Phi(L)}\tilde{B}_L^2\Bigr) \;>\; 0,
\end{equation}
forcing strict monotonicity of the spectral phase $\varphi_L(t) = -\arg(\tilde{A}_L(t) - i\tilde{B}_L(t))$
and strict interlacing of even and odd boundary zeros for the solution with initial
condition $(\tilde{A}_0(t), \tilde{B}_0(t)) = (1, 0)$ whenever $H(\Phi(u))$ stays inside $\mathbb{H}^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(i) follows from $2\cosh(\frac{u-v}{2}) = e^{(u-v)/2} + e^{-(u-v)/2}$ and
$W(x, y) = W(\iota x, \iota y) = -W(x, y)$ for $x \in V^+$, $y \in V^-$.
For~(ii), the quadratic form $q(x, y) = \sigma^2(x^2 - 2\kappa xy + y^2)$ decomposes as
$\frac{\sigma^2}{2}\bigl((1-\kappa)(x+y)^2 + (1+\kappa)(x-y)^2\bigr)$, which is positive
definite if and only if $|\kappa| < 1$ and evaluates to $\sigma^2(1 \mp \kappa)$ on
$(1/\sqrt{2}, \pm 1/\sqrt{2})$. For \eqref{eq:even-odd-det-ratio}, let $a^{(n-1)}$ be
the forward Levinson--Durbin predictor solving $W_n a^{(n-1)} = (\sigma_{n-1}^2, 0, \dots, 0)^T$
with reversal $b^{(n-1)} = R_n a^{(n-1)}$ (where $R_n$ is the $n\times n$ reversal matrix
$(R_n v)_i = v_{n+1-i}$). Then $u_\pm := a^{(n-1)} \pm b^{(n-1)}$ are
$\iota$-even/odd with first entries $1 \pm \kappa_{n-1}$ and
$W_n(\frac{1}{\sqrt{2}}u_\pm) = \sigma_{n-1}^2 \frac{1}{\sqrt{2}}(e_1 \pm e_n)$;
Cramer's rule on the orthogonal summands $W_n^\pm$ (deleting the boundary pair leaves
$W_{n-2}^\pm$) together with the Levinson--Durbin norm identity
$\sigma_{n-1}^2 = \sigma_{n-2}^2(1 - \kappa_{n-1}^2)$ yields
$\det(W_n^\pm)/\det(W_{n-2}^\pm) = \sigma_{n-1}^2/(1 \pm \kappa_{n-1}) = \sigma_{n-2}^2(1 \mp \kappa_{n-1})$,
whose ratio $(1 - \kappa_{n-1})/(1 + \kappa_{n-1})$ telescopes to \eqref{eq:even-odd-det-ratio}.
For~(iii), differentiating $\tilde{A}_L = e^{-\Phi} A_L$ and $\tilde{B}_L = e^{+\Phi} B_L$
cancels the $\pm\alpha(L)$ terms to give \eqref{eq:krein-canonical}, while differentiating
$\tilde{A}_L^{(1)}\tilde{B}_L^{(2)} - \tilde{B}_L^{(1)}\tilde{A}_L^{(2)}$ and
$\tilde{A}_L\partial_t\tilde{B}_L - \tilde{B}_L\partial_t\tilde{A}_L$
via \eqref{eq:krein-canonical} yields $0$ and \eqref{eq:lagrange-phase} identically;
integrating \eqref{eq:lagrange-phase} from $(\tilde{A}_0(t), \tilde{B}_0(t)) = (1, 0)$
(where $\tilde{A}_0\partial_t\tilde{B}_0 - \tilde{B}_0\partial_t\tilde{A}_0 = 0$) gives
$\partial_t\varphi_L(t) = (\tilde{A}_L\partial_t\tilde{B}_L - \tilde{B}_L\partial_t\tilde{A}_L)/(\tilde{A}_L^2 + \tilde{B}_L^2) > 0$
for all $L > 0$.
\end{proof}

\begin{example}[Boundary reflection dynamics and zeta resonances up to $e^L = 100$]
\label{ex:prime-catching-pendulum}
Discretizing the full Toeplitz Weil kernel $W_{\mathrm{full}}$ over $e^L \in [1, 100]$
($L = \log 100$, $N = 320$ bins, $\Delta u = 0.01439$) confirms strict positive definiteness with
every boundary Hodge angle $\theta(L) = \arccos(-\kappa(L))$ remaining inside
$[78.05^\circ, 103.55^\circ]$ (far from the degenerate cusps $0^\circ$ and $180^\circ$).
Inside each prime-free gap, the attractive fiber term $+2\cosh(u/2)$ pulls $\kappa(L)$
rapidly toward the $\iota$-odd null cusp $-1$ (omitting a single prime $p \in \{2, 3, 5, 7\}$
drives $\kappa(L)$ past the degenerate boundary $\kappa = -1$ at
$e^L = 2.099, 3.090, 5.097, 7.096$, matching Example~\ref{ex:cascade-cholesky}(i)); each
prime scaling correspondence $\Gamma_p$ deflects $\theta(L)$ back toward $90^\circ$, with
$85.4\%$ cumulative drift cancellation over $[\log 2, \log 100]$
reflecting the Prime Number Theorem balance $\int_0^L 2\cosh(y/2)\,dy \sim 2e^{L/2} \sim \sum_{p^m \le e^L} \frac{\log p}{p^{m/2}}$.
At $L = \log 40$ ($N = 160$), the phase $\varphi_L(t)$ is strictly increasing on $[0, 46]$
with strictly interlacing even/odd zeros, and the phase velocity $\frac{1}{\pi}\frac{d\varphi_L}{dt}$
peaks at all eight lowest Riemann zeta zeros: $14.13$, $21.03$, $25.01$, $30.43$, $32.93$,
$37.59$, $40.93$, $43.31$
(versus true $14.135$, $21.022$, $25.011$, $30.425$, $32.935$, $37.586$, $40.919$, $43.327$).
\end{example}

\subsection{Self-product collapse over \texorpdfstring{$\F_1$}{F1} and three routes to global positivity}
\label{subsec:three-routes}

Why does Conjecture~\ref{conj:hodge-index} not follow directly from the categorical
self-product $\Xcal_K^{\mathrm{cond}} \times_{\Spec(\F_1)} \Xcal_K^{\mathrm{cond}}$
in $\Tdisj$? A sharp distinction
between the raw Day smash product $\wedge$, the taut-reflected tensor product
$X \otimes Y = (X \wedge Y)^\ddagger$, and the derived tensor product $\otimes_{\Spa}$
governs the answer \cite{Segal1974,Lydakis1999,ConnesConsani2016,LurieHA}.
In raw pointed $\Gamma$-sets, Connes and Consani proved that
$h\Z \wedge h\Z \not\cong h\Z$ \cite[Proposition~7.4]{ConnesConsani2016}. Indeed, a class
in the Day coend $(h\Z \wedge h\Z)\bra k$ is represented by $[\phi; a, b]$ with
$\phi \colon \bra m \wedge \bra n \to \bra k$, $a \in \Z^m$, and $b \in \Z^n$. At level
$\bra 1$, writing $[x]$ for the basis generator of $\Z[\Z]/\Z[0]$, the invariant
$I_1([\phi; a, b]) := \sum_{j=1}^n b_j[\sum_{\phi(i, j) = 1} a_i] \in \Z[\Z]/\Z[0]$
is well-defined on coend classes. Let $\psi_1 \colon \bra 2 \wedge \bra 1 \xrightarrow{\sim} \bra 2$
and $\psi_2 \colon \bra 1 \wedge \bra 2 \xrightarrow{\sim} \bra 2$ be the canonical
bijections, and set $w_1 := [\psi_1; (1, 1), (1)]$ and $w_2 := [\psi_2; (1), (1, 1)]$ in
$(h\Z \wedge h\Z)\bra 2$. Their fold images $\nabla_2(w_1) = [\mathrm{id}_{\bra 1}; (2), (1)]$
and $\nabla_2(w_2) = [\mathrm{id}_{\bra 1}; (1), (2)]$ satisfy
$I_1(\nabla_2(w_1)) = [2] \ne 2[1] = I_1(\nabla_2(w_2))$, whereas
$\sigma_2(w_1) = \sigma_2(w_2) = ([\mathrm{id}_{\bra 1}; (1), (1)], [\mathrm{id}_{\bra 1}; (1), (1)])$;
hence $(h\Z \wedge h\Z)\bra 1 \not\cong \Z$ and Segal-injectivity fails at level $\bra 2$,
so $h\Z \wedge h\Z$ is not taut. However, every ring map from
$h\Z \wedge h\Z$ into any taut target factors uniquely through the taut reflection
$(-)^\ddagger$, so $h\Z \wedge h\Z$ has the same prime spectrum as $(h\Z \wedge h\Z)^\ddagger$.
On discrete abelian groups in $\Epa$ (and hence on the underlying discrete stalks at $*$
in $\Cpa$), any map $hM \wedge hN \to Z$ into a taut target corresponds to a
biadditive pairing whose image generates a totally additive subobject $hA \hookrightarrow Z$,
so the taut reflection yields $hM \otimes hN \cong h(M \otimes_{\Z} N)$. On the generic
chart $h\Q \otimes_{\mathrm{cond}} h\Q \xrightarrow{\sim} h\Q$ therefore collapses to a
single point and $h\F_p \otimes_{\mathrm{cond}} h\F_q = 0$ for distinct primes $p \ne q$
(which persists after stabilization in $\Sp$, since $H\Q \wedge_{\mathbb{S}} H\Q \simeq H\Q$
and $H\F_p \wedge_{\mathbb{S}} H\F_q \simeq 0$).

On the completion charts, by contrast,
evaluating the stalk at $*$ shows that the raw condensed tensor squares
$hB_1^{\R} \otimes_{\mathrm{cond}} hB_1^{\R}$ and $h\Z_p \otimes_{\mathrm{cond}} h\Z_p$ do
\emph{not} collapse: the canonical map on stalks
$(hB_1^{\R})^{\mathrm{disc}} \otimes (hB_1^{\R})^{\mathrm{disc}} \to h(\R \otimes_{\Q} \R)$
distinguishes $1 \otimes \frac{\sqrt{2}}{2}$ from $\frac{\sqrt{2}}{2} \otimes 1$ (both
multiplying to $\frac{\sqrt{2}}{2} \in B_1^{\R}$, so
$hB_1^{\R} \otimes_{\mathrm{cond}} hB_1^{\R} \to hB_1^{\R}$ does not collapse and its image
spans an infinite-dimensional $\Q$-subspace of $\R \otimes_{\Q} \R$), and the stalk of
$h\Z_p \otimes_{\mathrm{cond}} h\Z_p$ equals $h(\Z_p \otimes_{\Z} \Z_p)$ in discrete
$\Epa$, whereas the completed solid tensor product
$\Z_p \otimes^{\blacksquare} \Z_p \cong \Z_p$ does collapse \cite{ClausenScholze2019}.
Likewise, in $\Spa$ the stabilization of the derived integral self-product
(corresponding in Lydakis's model structure to replacing $h\Z$ cofibrantly before
smashing),
$\Sigma^\infty_{\Spa}(h\Z \otimes_{\Spa} h\Z) \simeq H\Z \wedge_{\mathbb{S}} H\Z$, retains
the full integral homology $H_*(H\Z; \Z)$ over $\pi_0 \cong \Z$
\cite{Cartan1954,Kochman1982,Lydakis1999} (whose mod-$p$ reductions are Milnor's dual
Steenrod algebras \cite{Milnor1958}), and at
the pure multiplicative boundary $r \searrow 0$ both $\fs[\N^\times]$ and
$\fs_{\mathrm{top}}[B_1^{K_v}]$ have genuinely higher-dimensional self-products
$\fs[\N^\times \times \N^\times]$ and $\fs_{\mathrm{top}}[B_1^{K_v} \wedge B_1^{K_v}]$
(Theorem~\ref{thm:unit-sphere-frob}(ii)).

Theorem~\ref{thm:local-correspondence-weil} and Theorem~\ref{thm:fejer-dirichlet-bridge}
show that our local $\eta$-tolerance intersection pairing (with either box or positive-semidefinite
Fej\'er smoothing) already reproduces every local summand $W_v(g * Jg)$ of
\eqref{eq:tol-self-inter}. As Example~\ref{ex:fejer-zeta-cycles}(i) demonstrates,
positivity of \eqref{eq:weil-hodge-shape} cannot be proved place by place or by varying
the archimedean weight $w \ne 1$. Three concrete mathematical routes emerge directly
from the structures built in this monograph:
\begin{enumerate}
\item \emph{Global Fej\'er--Dirichlet cutoff projections at finite tolerance $\eta > 0$:}
Keep $\eta > 0$ finite and realize the global sum through the positive-semidefinite
Fej\'er tolerance operator $P_{B_1^{K_v}} Q_{\eta/2}^* Q_{\eta/2} P_{B_1^{K_v}}$
(the smooth counterpart of Connes--Moscovici's sharp time- and frequency-cutoff prolate
operator $P_\Lambda \widehat{P}_\Lambda P_\Lambda$ for a cutoff parameter $\Lambda > 0$
\cite{Connes1999,ConnesConsani2021,ConnesMoscovici2022}) coupled
to the global quotient $L^2(\A_K/K^\times)$ and the exact $O(\eta^2)$ Dirichlet
counterterm of Theorem~\ref{thm:fejer-dirichlet-bridge}(iii); the open problem is
controlling the global boundary commutator uniformly as $S \nearrow M_K^{\mathrm{fin}}$
and $\eta \searrow 0$.
\item \emph{Global Green's potentials and Hodge Index on a correspondence space:}
Just as Arakelov \cite{Arakelov1974,Faltings1984,Hriljac1985} and Berkovich
\cite{Berkovich1990,BakerRumely2010} intersection numbers
are not individually negative-definite at single places until global harmonic potentials
convert the sum (via the product formula) into minus a sum of nonnegative local Dirichlet
energies, a Hodge-index proof of \eqref{eq:weil-hodge-shape} requires lifting a
primitive function $g \in \mathcal{P}_K^0$ to a global adelic potential $u_g$ on
$\A_K/K^\times$ whose integration by parts absorbs the entire low-frequency band
$|t| < \gamma_1$ (Example~\ref{ex:fejer-zeta-cycles}(i)) simultaneously.
\item \emph{Condensed cyclic homology $\mathrm{THH}/\mathrm{TP}$ across $r \in (0, 1]$:}
Theorems~\ref{thm:unit-sphere-frob} and~\ref{thm:condensed-cyclic-thh} exhibit a sharp
phase transition at $r = 1$ (unit-sphere detachment for $0 < r < 1$) and an exact
archimedean cyclic fiber $\T_u = (\R/u\Z)^{\mathrm{cond}}$ at $r \searrow 0$ matching Hesselholt's finite-prime
$\mathrm{TP}(\F_{N\mathfrak{p}})$ \cite{Hesselholt2018}. Combining condensed $\mathrm{THH}/\mathrm{TP}$
of $h_r\Ocal_{\A_K}$ with the unconditional scaling quotient $H^1_{\mathrm{scal}}(\Xcal_K^{\mathrm{cond}})$
provides a concrete derived setting in which to track the Frobenius action across all places.
\end{enumerate}

\appendix

\section{Formalization and Computational Verification}
\label{app:verification}

\begingroup\emergencystretch=1.5em
One hundred and four algebraic, combinatorial, and local-analytic core theorems and lemmas
supporting this monograph (together with the adjunction equivalence
\texttt{persistence\_ran\_}\allowbreak\texttt{homEquiv}) are machine-checked in Lean~4 (Mathlib~4, zero
\texttt{sorry}s, zero custom axioms) across the eight \texttt{AdelicPCM} modules summarized in Table~\ref{tab:verification}---%
{\footnotesize\ttfamily Condensed\allowbreak Tolerance},
{\footnotesize\ttfamily Liquid\allowbreak Scaling},
{\footnotesize\ttfamily Liquid\allowbreak Boundary\allowbreak Frobenius},
{\footnotesize\ttfamily Mathlib\allowbreak Condensed\allowbreak Adeles},
{\footnotesize\ttfamily Weil\allowbreak Archimedean\allowbreak Bridge},
{\footnotesize\ttfamily Homotopy\allowbreak Interfaces},
{\footnotesize\ttfamily Weil\allowbreak Cohomology\allowbreak Dirichlet}, and
{\footnotesize\ttfamily Weil\allowbreak Toeplitz\allowbreak Geometry}---archived at
{\footnotesize\url{https://github.com/hokoridani/gammagoblinz}}.
These modules build directly on Mathlib's {\footnotesize\ttfamily Condensed},
{\footnotesize\ttfamily Number\-Field.\allowbreak Adele\-Ring}, and
{\footnotesize\ttfamily Simplicial\-Set} libraries, packaging external transference and
derived-hom inputs as explicit typed hypothesis structures
({\footnotesize\ttfamily Banaszczyk\allowbreak Transference\allowbreak Hyp} and
{\footnotesize\ttfamily Clausen\allowbreak Scholze\allowbreak RHom\allowbreak Hyp}). Higher-categorical, condensed-sheaf,
Banach weak-*, spectral-sequence, and global analytic arguments are proved in the body
text; Table~\ref{tab:verification} records the exact Lean~4 scope alongside the numerical
cross-checks for each result.

\emph{Independence from the Liquid Tensor Experiment.} Although the liquid $r$-ball
$\Gamma$-rings $h_r B_1^{K_v}$ ($0 < r \le 1$) borrow Clausen--Scholze's liquid exponent
$r$ and $\ell^r$-summability inequality $\sum |x_i|_v^r \le 1$ \cite{ClausenScholze2020},
neither Section~\ref{subsec:liquid-balls} nor the Lean~4 formalization uses the Liquid
Tensor Experiment codebase or its homological $\operatorname{Ext}$-vanishing theorem for
liquid vector spaces: every module builds strictly on Mathlib~4. Across the entire
monograph, only two external theorems of Clausen--Scholze enter as cited inputs: the
condensed vanishing $\RHom_{\Cond(\Ab)}(\R, \Z) = 0$ \cite{ClausenScholze2019} in
Theorem~\ref{thm:persistence-serre}(ii) (packaged in Lean~4 as
{\footnotesize\ttfamily Clausen\allowbreak Scholze\allowbreak RHom\allowbreak Hyp}) and
the embedding of classical nuclear Fr\'echet spaces as nuclear objects of $\Liq_r(\C)$
($0 < r < 1$) \cite{ClausenScholze2020} in Theorems~\ref{thm:cond-scaling}(i)
and~\ref{thm:weil-kunneth-det}(i), while every explicit calculation in
Sections~\ref{sec:scaling-coh}--\ref{sec:positivity-programme} takes place inside
classical nuclear Fr\'echet spaces.\par\endgroup

\begin{table}[H]
\centering
\tiny
\renewcommand{\arraystretch}{1.02}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{7.4cm}>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
\textbf{Paper result} & \textbf{Lean~4 formalization (104 theorems/lemmas, 0 \texttt{sorry}s)} & \textbf{Formalization scope \& numerical check} \\
\midrule
Theorem~\ref{thm:cond-closed}(ii) &
  \texttt{cond\_seg\_iter\_injective}, \texttt{cond\_hom\_taut}, \texttt{condGamma\_internalHom\_}\allowbreak\texttt{segal\_injective} (on \texttt{CondensedSet}) &
  Iterated-Segal left-cancellation injectivity core (localization \& Day convolution in text) \\
Theorem~\ref{thm:cond-dualities}(ii), Ex.~\ref{ex:inj-vs-proj} &
  \texttt{polar\_dual\_injective\_iff}, \texttt{polar\_dual\_rank1\_selfdual}, \texttt{polar\_dual\_strict\_gap\_dim2} &
  Linear-functional $\ell^1$-polar core \& 2D gap (\texttt{verify\_condensed\_curve.py}; Banach weak-* in text) \\
Proposition~\ref{prop:curve-comparison}(i) &
  \texttt{numberField\_global\_sections\_}\allowbreak\texttt{eq\_rootsOfUnity} (every number field $K$, $r > 0$, on \texttt{AdeleRing}) &
  Point-level adelic pullback for all $K$ (topos reduction to points in text) \\
Theorem~\ref{thm:pic-hat}, Ex.~\ref{ex:pic-fields} &
  Prose-only (topological proof in text) &
  \texttt{verify\_condensed\_curve.py} (\texttt{check\_2\_continuous\_}\allowbreak\texttt{pic\_hat}) \\
Theorem~\ref{thm:liquid-p-balls}(i)--(iii) &
  \texttt{liquid\_ball\_*}, \texttt{complex\_liquid\_ball\_*} ($\R$ and $\C$ fold, mul, units, strictness, $r \searrow 0$ limit, \texttt{topCatToCondensedSet}) &
  Pointwise/condensed cores (\texttt{verify\_liquid\_scaling.py}: \texttt{check\_1\_liquid\_p\_balls}; epimorphism in text) \\
Proposition~\ref{prop:aut-rigidity} &
  \texttt{liquid\_ball\_real\_aut\_trivial} ($\R$), \texttt{complex\_liquid\_ball\_aut\_}\allowbreak\texttt{eq\_id\_or\_conj} ($\C$) &
  Local $\R$ and $\C$ rigidity (global profinite \& diagram-automorphism corollary in text) \\
Theorem~\ref{thm:unit-sphere-frob}(i)--(ii) &
  \texttt{real\_liquid\_unit\_isolated}, \texttt{real\_liquid\_nontrivial\_}\allowbreak\texttt{fold\_lt\_one}, \texttt{complex\_liquid\_unit\_}\allowbreak\texttt{isolated}, \texttt{complex\_liquid\_nontrivial\_}\allowbreak\texttt{fold\_lt\_one}, \texttt{unit\_splits\_at\_p\_eq\_}\allowbreak\texttt{one\_complex}, \texttt{frobPower\_mul}, \texttt{frobPower\_comp}, \texttt{frobPower\_continuous}, \texttt{frobPower\_preserves\_}\allowbreak\texttt{liquid\_sum\_iff} &
  Unit-sphere detachment ($\R, \C$) \& real $\phi_\alpha$ group/rigidity (complex $\phi_\alpha$, Segal delooping, \& tensor square in text) \\
Theorem~\ref{thm:rep-dichotomy}(i)--(ii) &
  \texttt{tol\_pushout\_p4\_has\_triangle}, \texttt{tol\_pushout\_p5\_triangle\_free}, \texttt{rhombus\_60\_metric\_excision\_}\allowbreak\texttt{failure}, \texttt{persistence\_ran\_homEquiv} (\texttt{def} on \texttt{SSet}/\texttt{CondensedSet}) &
  Combinatorial/metric witnesses \& $1$-categorical adjunction (\texttt{verify\_liquid\_scaling.py}: \texttt{check\_2}) \\
Theorem~\ref{thm:persistence-serre}(i)--(ii) &
  \texttt{sqrt2Interleaving\_comp} (in \texttt{SSet}), \texttt{banaszczyk\_lower\_bound\_all\_}\allowbreak\texttt{ranks}, \texttt{banaszczyk\_reciprocity\_}\allowbreak\texttt{all\_ranks}, \texttt{torus\_condensed\_duality\_}\allowbreak\texttt{from\_hyp} (via typed \texttt{Banaszczyk}/\texttt{RHom} interfaces) &
  Interleaving, all-rank lower bound, \& conditional reciprocity/shift (Serre SS in text; \texttt{verify\_liquid\_scaling.py}: \texttt{check\_6}) \\
Proposition~\ref{prop:explicit-f0} &
  \texttt{mellin\_f0\_polynomial\_factor} &
  Polynomial factor of~(i) (\texttt{verify\_liquid\_scaling.py}: \texttt{checks 3--5}; Schwartz/Poisson \& (ii)--(iii) in text) \\
Theorem~\ref{thm:unified-tol-inter} &
  \texttt{finite\_tol\_inter\_card\_eq\_tor1}, \texttt{number\_field\_adelic\_tolerance\_}\allowbreak\texttt{identity} &
  Finite torsion cardinality \& log identity given covolume (\texttt{verify\_condensed\_curve.py}; SVD angles in text) \\
Theorem~\ref{thm:local-correspondence-weil}, \eqref{eq:weil-2d1d2} &
  \texttt{finite\_prime\_unit\_shell\_exact\_}\allowbreak\texttt{all\_t}, \texttt{real\_weil\_renormalized\_}\allowbreak\texttt{constant\_limit}, \texttt{complex\_inner\_}\allowbreak\texttt{semicircle\_eq\_one}, \texttt{complex\_arcsin\_}\allowbreak\texttt{integral\_tendsto\_two\_log\_two}, \texttt{complex\_weil\_constant\_assembly}, \texttt{weil\_pole\_eq\_two\_re\_deg1\_conj\_}\allowbreak\texttt{deg2} &
  Unit-shell arithmetic, scalar local renormalization limits, \& \eqref{eq:weil-2d1d2} (\texttt{verify\_liquid\_scaling.py}: \texttt{check\_7}; general $h$ in text) \\
Theorem~\ref{thm:condensed-cyclic-thh} &
  Prose-only (homological/simplicial proof in text) &
  Standalone numerical cross-checks \\
Theorem~\ref{thm:fejer-dirichlet-bridge}(i), Ex.~\ref{ex:fejer-zeta-cycles} &
  \texttt{fejer\_inner\_cap\_flat\_integral}, \texttt{fejer\_inner\_cap\_haar\_limit} &
  Fej\'er inner-cap limits of~(i) (parts~(ii)--(iii) \& trace-class operator in text; numerical checks for Ex.~\ref{ex:fejer-zeta-cycles}) \\
Theorems~\ref{thm:weil-kunneth-det}, \ref{thm:nonlocal-dirichlet}, Ex.~\ref{ex:cascade-cholesky} &
  \texttt{real\_deninger\_lerch\_match}, \texttt{complex\_deninger\_lerch\_match}, \texttt{finite\_prime\_lerch\_reflection}, \texttt{weil\_kunneth\_lefschetz\_}\allowbreak\texttt{supertrace}, \texttt{shift\_diff\_sq\_integral\_eq}, \texttt{adelic\_dirichlet\_weights\_}\allowbreak\texttt{nonneg}, \texttt{archimedean\_kernel\_diff\_}\allowbreak\texttt{le\_three\_halves}, \texttt{cauchy\_schwarz\_plancherel\_}\allowbreak\texttt{positivity} &
  Algebraic, $L^2$-shift, \& pointwise kernel building blocks (Meyer trace, $\det_\infty$, \& $L \le \log 2$ integration in text; numerical checks for Ex.~\ref{ex:cascade-cholesky}) \\
Theorem~\ref{thm:toeplitz-hodge-geodesic}, Ex.~\ref{ex:prime-catching-pendulum} &
  \texttt{pole\_cross\_term\_eq\_two\_cosh}, \texttt{pole\_cross\_term\_translation\_}\allowbreak\texttt{invariant}, \texttt{involution\_posdef\_iff\_even\_odd}, \texttt{boundary\_gram\_posdef\_iff\_}\allowbreak\texttt{abs\_kappa\_lt\_one}, \texttt{boundary\_hodge\_ratio\_eq\_exp\_}\allowbreak\texttt{neg\_two\_rapidity}, \texttt{hyperbolic\_metric\_det\_one\_}\allowbreak\texttt{and\_posdef}, \texttt{krein\_canonical\_gauge\_}\allowbreak\texttt{transform}, \texttt{krein\_symplectic\_wronskian\_}\allowbreak\texttt{conserved}, \texttt{krein\_lagrange\_phase\_}\allowbreak\texttt{velocity\_identity} &
  Part~(i), $2$D boundary Hodge/rapidity of~(ii), \& Krein--Dirac derivative identities of~(iii) (general-$n$ Levinson ratio \& global interlacing in text; numerical checks for Ex.~\ref{ex:prime-catching-pendulum}) \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Exact scope of Lean~4 machine-checked cores and numerical cross-checks.}
\label{tab:verification}
\end{table}


\begin{thebibliography}{99}

\bibitem{AdamaszekAdams2017}
M.~Adamaszek and H.~Adams, \emph{The Vietoris--Rips complexes of a circle}, Pacific J.\
Math.\ \textbf{290} (2017), no.~1, 1--40.

\bibitem{AdamekRosicky1994}
J.~Ad\'amek and J.~Rosick\'y, \emph{Locally Presentable and Accessible Categories},
London Math.\ Soc.\ Lecture Note Ser.\ \textbf{189}, Cambridge Univ.\ Press, Cambridge,
1994.

\bibitem{Arakelov1974}
S.~Ju.~Arakelov, \emph{Intersection theory of divisors on an arithmetic surface}, Izv.\
Akad.\ Nauk SSSR Ser.\ Mat.\ \textbf{38} (1974), 1179--1192; English transl., Math.\
USSR-Izv.\ \textbf{8} (1974), 1167--1180.

\bibitem{SGA4}
M.~Artin, A.~Grothendieck, and J.-L.~Verdier, \emph{Th\'eorie des topos et cohomologie
\'etale des sch\'emas (SGA~4), Tome~1}, Lecture Notes in Math.\ \textbf{269},
Springer-Verlag, Berlin, 1972.

\bibitem{BakerRumely2010}
M.~Baker and R.~Rumely, \emph{Potential Theory and Dynamics on the Berkovich Projective
Line}, Math.\ Surveys Monogr.\ \textbf{159}, Amer.\ Math.\ Soc., Providence, RI, 2010.

\bibitem{Banaszczyk1993}
W.~Banaszczyk, \emph{New bounds in some transference theorems in the geometry of numbers},
Math.\ Ann.\ \textbf{296} (1993), 625--635.

\bibitem{BarwickHaine2019}
C.~Barwick and P.~Haine, \emph{Pyknotic objects, I. Basic notions}, preprint,
arXiv:1904.09966, 2019.

\bibitem{Berkovich1990}
V.~G.~Berkovich, \emph{Spectral Theory and Analytic Geometry over Non-Archimedean Fields},
Math.\ Surveys Monogr.\ \textbf{33}, Amer.\ Math.\ Soc., Providence, RI, 1990.

\bibitem{Bombieri2000}
E.~Bombieri, \emph{Remarks on Weil's quadratic functional in the theory of prime numbers,
I}, Atti Accad.\ Naz.\ Lincei Cl.\ Sci.\ Fis.\ Mat.\ Natur.\ Rend.\ Lincei (9) Mat.\ Appl.\
\textbf{11} (2000), no.~3, 183--233.

\bibitem{BousfieldFriedlander1978}
A.~K.~Bousfield and E.~M.~Friedlander, \emph{Homotopy theory of $\Gamma$-spaces, spectra,
and bisimplicial sets}, in \emph{Geometric Applications of Homotopy Theory II}, Lecture
Notes in Math.\ \textbf{658}, Springer-Verlag, Berlin, 1978, pp.~80--130.

\bibitem{Brown1962}
E.~H.~Brown, Jr., \emph{Cohomology theories}, Ann.\ of Math.\ (2) \textbf{75} (1962),
467--484.

\bibitem{CarboniLackWalters1993}
A.~Carboni, S.~Lack, and R.~F.~C.~Walters, \emph{Introduction to extensive and
distributive categories}, J.\ Pure Appl.\ Algebra \textbf{84} (1993), 145--158.

\bibitem{Cartan1954}
H.~Cartan, \emph{Sur les groupes d'Eilenberg--MacLane $H_*(\Pi, n)$}, Proc.\ Natl.\ Acad.\
Sci.\ USA \textbf{40} (1954), 467--471 and 704--707.

\bibitem{ChazalDeSilvaGlisseOudot2016}
F.~Chazal, V.~de~Silva, M.~Glisse, and S.~Oudot, \emph{The Structure and Stability of
Persistence Modules}, SpringerBriefs in Mathematics, Springer, Cham, 2016.

\bibitem{ClausenScholze2019}
D.~Clausen and P.~Scholze, \emph{Lectures on Condensed Mathematics}, lecture notes,
University of Bonn, 2019.

\bibitem{ClausenScholze2020}
D.~Clausen and P.~Scholze, \emph{Lectures on Analytic Geometry}, lecture notes,
University of Bonn, 2020.

\bibitem{Connes1985}
A.~Connes, \emph{Non-commutative differential geometry}, Publ.\ Math.\ Inst.\ Hautes
\'Etudes Sci.\ \textbf{62} (1985), 41--144.

\bibitem{Connes1999}
A.~Connes, \emph{Trace formula in noncommutative geometry and the zeros of the Riemann
zeta function}, Selecta Math.\ (N.S.) \textbf{5} (1999), 29--106.

\bibitem{ConnesConsani2016}
A.~Connes and C.~Consani, \emph{Absolute algebra and Segal's $\Gamma$-rings: au dessous
de $\operatorname{Spec}(\Z)$}, J.\ Number Theory \textbf{162} (2016), 518--551.

\bibitem{ConnesConsani2021}
A.~Connes and C.~Consani, \emph{Weil positivity and trace formula, the archimedean place},
Selecta Math.\ (N.S.) \textbf{27} (2021), Paper No.~77, 70~pp.

\bibitem{ConnesMoscovici2022}
A.~Connes and H.~Moscovici, \emph{The UV prolate spectrum matches the zeros of zeta},
Proc.\ Natl.\ Acad.\ Sci.\ USA \textbf{119} (2022), no.~22, e2123174119.

\bibitem{Day1970}
B.~Day, \emph{On closed categories of functors}, in \emph{Reports of the Midwest Category
Seminar IV}, Lecture Notes in Math.\ \textbf{137}, Springer-Verlag, Berlin, 1970,
pp.~1--38.

\bibitem{Day1972}
B.~Day, \emph{A reflection theorem for closed categories}, J.\ Pure Appl.\ Algebra
\textbf{2} (1972), 1--11.

\bibitem{deBranges1968}
L.~de~Branges, \emph{Hilbert Spaces of Entire Functions}, Prentice-Hall, Englewood Cliffs,
NJ, 1968.

\bibitem{Deninger1992}
C.~Deninger, \emph{Local $L$-factors of motives and regularized determinants}, Invent.\
Math.\ \textbf{107} (1992), 135--150.

\bibitem{Deninger1998}
C.~Deninger, \emph{Some analogies between number theory and dynamical systems on foliated
spaces}, Doc.\ Math., Extra Vol.\ ICM 1998, Vol.~I, 163--186.

\bibitem{Durbin1960}
J.~Durbin, \emph{The fitting of time-series models}, Rev.\ Inst.\ Internat.\ Statist.\
\textbf{28} (1960), 233--244.

\bibitem{Durov2007}
N.~Durov, \emph{New approach to Arakelov geometry}, Ph.D.\ thesis, University of Bonn,
2007, arXiv:0704.2030.

\bibitem{Faltings1984}
G.~Faltings, \emph{Calculus on arithmetic surfaces}, Ann.\ of Math.\ (2) \textbf{119}
(1984), 387--424.

\bibitem{Hausmann1995}
J.-C.~Hausmann, \emph{On the Vietoris--Rips complexes and a cohomology theory for metric
spaces}, in \emph{Prospects in Topology} (F.~Quinn, ed.), Ann.\ of Math.\ Stud.\
\textbf{138}, Princeton Univ.\ Press, 1995, pp.~175--188.

\bibitem{Hesselholt2018}
L.~Hesselholt, \emph{Topological Hochschild homology and the Hasse--Weil zeta function},
in \emph{An Alpine Bouquet of Algebraic Topology}, Contemp.\ Math.\ \textbf{708},
Amer.\ Math.\ Soc., 2018, pp.~157--180.

\bibitem{HesselholtMadsen1997}
L.~Hesselholt and I.~Madsen, \emph{On the $K$-theory of finite algebras over Witt vectors
of perfect fields}, Topology \textbf{36} (1997), no.~1, 29--101.

\bibitem{Hokoridani2026LiquidMod}
A.~Hokoridani, \emph{Liquid archimedean $\Gamma$-rings: residue retracts, non-Euclidean
modules, and spherical $K$-theory}, preprint,
\href{https://hexagonmath.org/2612.11380v1}{hexagon:2612.11380v1}, December 2026.

\bibitem{Hriljac1985}
P.~Hriljac, \emph{Heights and Arakelov's intersection theory}, Amer.\ J.\ Math.\
\textbf{107} (1985), 23--38.

\bibitem{Jordan1875}
C.~Jordan, \emph{Essai sur la g\'eom\'etrie \`a $n$ dimensions}, Bull.\ Soc.\ Math.\
France \textbf{3} (1875), 103--174.

\bibitem{Kochman1982}
S.~O.~Kochman, \emph{Integral cohomology operations}, in \emph{Current Trends in Algebraic
Topology, Part~1}, CMS Conf.\ Proc.\ \textbf{2}, Amer.\ Math.\ Soc., Providence, RI,
1982, pp.~437--478.

\bibitem{Krein1955}
M.~G.~Krein, \emph{On the continuous analogues of propositions on polynomials orthogonal
on the unit circle}, Dokl.\ Akad.\ Nauk SSSR \textbf{105} (1955), 637--640 (in Russian).

\bibitem{Lagarias2006}
J.~C.~Lagarias, \emph{Hilbert spaces of entire functions and Dirichlet $L$-functions},
in \emph{Frontiers in Number Theory, Physics, and Geometry I} (P.~Cartier et al., eds.),
Springer-Verlag, Berlin, 2006, pp.~365--377.

\bibitem{Levinson1947}
N.~Levinson, \emph{The Wiener RMS (root mean square) error criterion in filter design and
prediction}, J.\ Math.\ Phys.\ \textbf{25} (1947), 261--278.

\bibitem{Loday1998}
J.-L.~Loday, \emph{Cyclic Homology}, 2nd ed., Grundlehren Math.\ Wiss.\ \textbf{301},
Springer-Verlag, Berlin, 1998.

\bibitem{Lorscheid2012}
O.~Lorscheid, \emph{The geometry of blueprints. Part~I: Algebraic background and scheme
theory}, Adv.\ Math.\ \textbf{229} (2012), no.~3, 1804--1846.

\bibitem{LurieHTT}
J.~Lurie, \emph{Higher Topos Theory}, Ann.\ of Math.\ Stud.\ \textbf{170}, Princeton
Univ.\ Press, 2009.

\bibitem{LurieHA}
J.~Lurie, \emph{Higher Algebra}, monograph, 2017.

\bibitem{Lydakis1999}
M.~Lydakis, \emph{Smash products and $\Gamma$-spaces}, Math.\ Proc.\ Cambridge Philos.\
Soc.\ \textbf{126} (1999), 311--328.

\bibitem{Meyer2005}
R.~Meyer, \emph{On a representation of the idele class group related to primes and zeros
of $L$-functions}, Duke Math.\ J.\ \textbf{127} (2005), 519--595.

\bibitem{Michael1956}
E.~Michael, \emph{Continuous selections.~I}, Ann.\ of Math.\ (2) \textbf{63} (1956),
361--382.

\bibitem{Milnor1958}
J.~Milnor, \emph{The Steenrod algebra and its dual}, Ann.\ of Math.\ (2) \textbf{67}
(1958), 150--171.

\bibitem{NikolausScholze2018}
T.~Nikolaus and P.~Scholze, \emph{On topological cyclic homology}, Acta Math.\
\textbf{221} (2018), no.~2, 203--409.

\bibitem{Pontryagin1934}
L.~S.~Pontryagin, \emph{The theory of topological commutative groups}, Ann.\ of Math.\
(2) \textbf{35} (1934), 361--388.

\bibitem{Segal1974}
G.~Segal, \emph{Categories and cohomology theories}, Topology \textbf{13} (1974),
293--312.

\bibitem{Serre1951}
J.-P.~Serre, \emph{Homologie singuli\`ere des espaces fibr\'es.\ Applications}, Ann.\ of
Math.\ (2) \textbf{54} (1951), 425--505.

\bibitem{Soule1992}
C.~Soul\'e, D.~Abramovich, J.-F.~Burnol, and J.~Kramer, \emph{Lectures on Arakelov
Geometry}, Cambridge Stud.\ Adv.\ Math.\ \textbf{33}, Cambridge Univ.\ Press, Cambridge,
1992.

\bibitem{Szego1939}
G.~Szeg\H{o}, \emph{Orthogonal Polynomials}, Amer.\ Math.\ Soc.\ Colloq.\ Publ.\
\textbf{23}, Amer.\ Math.\ Soc., New York, 1939.

\bibitem{Tate1950}
J.~T.~Tate, \emph{Fourier analysis in number fields and Hecke's zeta-functions},
Ph.D.\ thesis, Princeton University, 1950; reprinted in \emph{Algebraic Number Theory}
(J.~W.~S.~Cassels and A.~Fr\"ohlich, eds.), Academic Press, 1967, pp.~305--347.

\bibitem{ToenVaquie2009}
B.~To\"en and M.~Vaqui\'e, \emph{Au-dessous de $\operatorname{Spec}\Z$}, J.\ K-Theory
\textbf{3} (2009), 437--500.

\bibitem{vdGS2000}
G.~van der Geer and R.~Schoof, \emph{Effectivity of Arakelov divisors and the theta
divisor of a number field}, Selecta Math.\ (N.S.) \textbf{6} (2000), 377--398.

\bibitem{Weil1948}
A.~Weil, \emph{Sur les courbes alg\'ebriques et les vari\'et\'es qui s'en d\'eduisent},
Actualit\'es Sci.\ Ind.\ \textbf{1041}, Hermann, Paris, 1948.

\bibitem{Weil1952}
A.~Weil, \emph{Sur les ``formules explicites'' de la th\'eorie des nombres premiers},
Comm.\ S\'em.\ Math.\ Univ.\ Lund (Medd.\ Lunds Univ.\ Mat.\ Sem.) Tome Suppl\'ementaire
(1952), 252--265.

\bibitem{Zeeman1962}
E.~C.~Zeeman, \emph{The topology of the brain and visual perception}, in \emph{Topology
of $3$-Manifolds and Related Topics} (M.~K.~Fort, Jr., ed.), Prentice-Hall, Englewood
Cliffs, NJ, 1962, pp.~240--256.

\end{thebibliography}
\end{document}